\documentclass[12pt,reqno]{amsart}

\advance \topmargin by -\headheight
\advance \topmargin by -\headsep
\evensidemargin \oddsidemargin
\usepackage{amsmath,amsfonts,amssymb,amsthm}
\usepackage{mathtools,booktabs,url}
\usepackage{xcolor,tikz}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\_}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\allowdisplaybreaks[2]
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{ink}{HTML}{2C3844}
\definecolor{teal}{HTML}{51717A}
\definecolor{rust}{HTML}{915E53}
\definecolor{amber}{HTML}{8A795D}
\definecolor{slate}{HTML}{5E6770}
\definecolor{softgrid}{HTML}{E1E5E8}

\newcommand{\C}{\mathbb{C}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cL}{\mathcal{L}}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\tr}{tr}

\title[Critical level sets of lattice harmonic functions]{Critical level sets of harmonic functions on the integer lattice}
\author{Xiyu Hu}
\address{School of Mathematical Sciences, University of Chinese Academy of Sciences, China}
\email{hxypqr@gmail.com}
\hypersetup{pdftitle={Critical level sets of harmonic functions on the integer lattice},pdfauthor={Xiyu Hu}}

\begin{document}
\begin{abstract}
Let $d\ge3$ and $K=\lfloor d/2\rfloor+1$. For a nearest-neighbour harmonic function $u$ on $\Z^d$, we classify when the values of $u$ violate a threshold on at most $O(R^K)$ points in every sufficiently large centred box $Q_R=[-R,R]^d\cap\Z^d$. A real function satisfies $\#\{x\in Q_R:u(x)<b\}=O(R^K)$ if and only if $u=c+v$, where $c\ge b$ is constant and $v$ is harmonic and supported on finitely many affine $K$-planes defined by signed sums of disjoint coordinate pairs and, in even dimension, at most one coordinate triple. The same decomposition holds for complex functions under $\#\{x\in Q_R:|u(x)|>B\}=O(R^K)$ with $|c|\le B$, and under $\#\{x\in Q_R:|u(x)|>e^{\epsilon R}\}=O_\epsilon(R^K)$ for every $\epsilon>0$ with $c$ replaced by a unique harmonic function $w$ of zero exponential type (or $u(x)<-e^{\epsilon R}$ for real $u$). The proof establishes $(N/h)^K$ separated large values at every scale $h$, transfers exact-support annihilators to level sets via integer linear algebra, and eliminates nonconstant backgrounds using Stein--Tomas curvature of tilted Fourier symbols.
\end{abstract}
\maketitle

\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:main}

Unlike harmonic functions on Euclidean space, discrete harmonic functions on the integer lattice $\Z^d$ can vanish identically off thin lower-dimensional subsets. Write $T^a u(x)=u(x+a)$ for $a\in\Z^d$, $T_i=T^{e_i}$ along the standard basis, and
\[
 Au=\sum_{i=1}^d(T_i+T_i^{-1})u,\qquad Au=2du\quad\text{for a harmonic }u.
\]
The spectrum of $A$ in this normalization dictates the geometry of sparse solutions. Pairing two coordinates allows exact cancellation away from a diagonal hyperplane, while the nonzero central coefficient $2d$ prevents a nonzero solution from having every coordinate constrained and forces at least one free axis.

Set $K=\lfloor d/2\rfloor+1$ for $d\ge3$. Throughout the paper, for $p\in\R^d$ and $R\ge0$, write $Q_R(p)=\{x:|x-p|_\infty\le R\}$ and $Q_R=Q_R(0)$ in $\Z^d$ or $\R^d$ as indicated by context, with superscripts indicating dimension when needed; write $|x|$ for the Euclidean norm and $\dist(x,\cdot)$ for Euclidean distance. A direction $V\in\cV_d$ is a $K$-dimensional linear subspace specified by partitioning $\{1,\dots,d\}$ into disjoint coordinate groups $B$ of sizes $2$ and $3$, a nonempty set $F_V$ of free axes, and signs $\epsilon_i=\pm1$ ($i\notin F_V$), with defining equations $\sum_{i\in B}\epsilon_i x_i=0$. An integer translate of $V$ has equations $\sum_{i\in B}\epsilon_i x_i=b_B$ with $b_B\in\Z$. All coordinate permutations and independent sign choices are permitted, subject to the following exhaustive classification by parity of $d$:
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Dimension & Pairs & Triples & Free axes\\
\midrule
$2m-1$ & $m-1$ & $0$ & $1$\\
$2m$ & $m-1$ & $0$ & $2$\\
$2m$ & $m-2$ & $1$ & $1$\\
\bottomrule
\end{tabular}
\end{center}
Let $\cS_d$ denote the space of harmonic functions on $\Z^d$ supported on a finite union of integer translates of directions in $\cV_d$. Note that $\cS_d$ does not require individual restrictions to single planes to be harmonic on their own; planes in a finite union may interact along their intersections. Say that a harmonic function $w$ on $\Z^d$ has \emph{zero exponential type} if $\log\max(1,\max_{Q_R}|w|)=o(R)$ as $R\to\infty$.

The critical exponent $K=\lfloor d/2\rfloor+1$ first appeared as the sparse-support threshold in Yunlei Wang's August 2026 work~\cite{Wang}. Writing $m_d(N)$ for the minimum cardinality of $\supp u\cap Q_N$ among nonzero discrete harmonic functions $u$ on $\Z^d$ satisfying $u(0)\ne0$, Wang established the sharp quadratic order $m_3(N)\asymp N^2$ in dimension three, proved the quantitative bounds $c_d N^{d^2/(2d-1)}\le m_d(N)\le (2N+1)^K$ for $d\ge4$ (together with optimal Zariski-closure dimension bounds $\lceil d/2\rceil$ in the harmonic case and $K$ for nonzero eigenvalues), and conjectured (\cite[Conjecture~1.4]{Wang}) that $m_d(N)\asymp_d N^K$ holds for every $d\ge4$. Theorem~\ref{thm:packing} and Corollary~\ref{cor:wang-gap} below resolve Wang's conjecture in full for all $d\ge3$, and our main result classifies all discrete harmonic functions whose values violate a one-sided or exponential threshold on at most $O(R^K)$ lattice points.

\begin{theorem}[Critical inverse theorem]\label{thm:AE}
Let $d\ge3$, $K=\lfloor d/2\rfloor+1$, and let $u$ be harmonic on $\Z^d$. Each counting bound below is assumed to hold at every sufficiently large integer radius $R$.
\begin{enumerate}
\item For real $u$ and $b\in\R$,
\[
 \#\{x\in Q_R:u(x)<b\}=O(R^K)
\]
holds if and only if $u=c+v$ with $c\ge b$ constant and $v\in\cS_d$.
\item For real or complex $u$ and $B\ge0$,
\[
 \#\{x\in Q_R:|u(x)|>B\}=O(R^K)
\]
holds if and only if $u=c+v$ with $|c|\le B$ constant and $v\in\cS_d$.
\item For real or complex $u$,
\[
 \#\{x\in Q_R: |u(x)|>e^{\epsilon R}\}=O_\epsilon(R^K)\qquad\text{for every }\epsilon>0
\]
holds if and only if $u=w+v$ with $w$ harmonic of zero exponential type and $v\in\cS_d$. For real $u$, the same equivalence holds with the one-sided condition $u(x)<-e^{\epsilon R}$ in place of $|u(x)|>e^{\epsilon R}$.
\end{enumerate}
In all three parts the decomposition is unique. In parts (1) and (2), an upper bound $A_0 R^K$ allows the support of $v$ to be covered by a number of planes depending only on $d$ and $A_0$, and a subcritical bound $o(R^K)$ forces $u$ to be constant.
\end{theorem}

The sharpness of both the exponent $K$ and the class $\cV_d$ is witnessed by explicit product solutions. Using only pairs and letting $F$ be the set of free axes ($f=|F|\in\{1,2\}$) with a chosen $j\in F$, take $\rho>1$ satisfying $\rho+\rho^{-1}=2d-2(f-1)$. Then
\begin{equation}\label{eq:sharp-pair}
 u(x)=\rho^{x_j}\prod_{(a,b)} (-1)^{x_a}\mathbf{1}_{\{x_a+x_b=0\}}
\end{equation}
is real harmonic on $\Z^d$ with exactly $(2R+1)^K$ support points in $Q_R$. On the support, the $f$ free axes contribute $(\rho+\rho^{-1}+2(f-1))u=2du$, while shifts in every paired coordinate leave the plane. One step off the support, only points with a single pair at $x_a+x_b=\pm1$ have nonzero neighbours on the plane, and the alternating signs $(-1)^{x_a}$ cancel the two incoming contributions; both signs occur on $\Theta(R^K)$ sites. In even dimension $d=2m$, the triple direction also occurs: taking $\omega=e^{2\pi i/3}$, $f=1$, and replacing one pair factor by $\omega^{x_a+2x_b}\mathbf{1}_{\{x_a+x_b+x_c=0\}}$ gives a harmonic function (whose real part is real harmonic and vanishes nowhere on the plane) cancelling the three incoming predecessors at levels $x_a+x_b+x_c=\pm1$ via $1+\omega+\omega^2=0$, as shown in Figure~\ref{fig:cancel}. These examples demonstrate why coordinate hyperplanes alone do not capture critical sparsity on $\Z^d$.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.74cm,y=.74cm,font=\small]
\begin{scope}[xshift=-.8cm]
\draw[step=1,softgrid] (-2,-2) grid (2,2);
\draw[teal,very thick] (-2,2)--(2,-2);
\draw[teal!55,dashed] (-1,2)--(2,-1);
\foreach \x in {-2,-1,0,1,2}{
\fill[teal] (\x,-\x) circle(2.6pt);}
\draw[rust,thick,->] (.08,0)--(.87,0);
\draw[rust,thick,->] (1,-.92)--(1,-.13);
\fill[rust] (1,0) circle (2.2pt);
\node[below left,text=ink] at (0,0) {$+1$};
\node[below left,text=ink] at (1,-1) {$-1$};
\node[above right,text=rust] at (1,0) {$0$};
\node[text=ink] at (0,-2.75) {pair: $x_a+x_b=0$};
\end{scope}
\begin{scope}[xshift=6.5cm]
\draw[teal,fill=teal!6] (-2.6,-1.5)--(1.2,-1.5)--(2.6,1)--(-1.2,1)--cycle;
\coordinate (p) at (0,1.95);
\foreach \x/\y/\w in {-1.45/-.8/1,1.28/-.8/\omega,0/.62/\omega^2}{
\draw[rust,thick,->,shorten >=3pt] (\x,\y)--(p);
\fill[teal] (\x,\y) circle (2.6pt);
\node[below,text=ink] at (\x,\y) {$\w$};}
\fill[rust] (p) circle (2.2pt);
\node[above,text=rust] at (p) {$1+\omega+\omega^2=0$};
\node[text=ink] at (0,-2.75) {triple: $x_a+x_b+x_c=0$};
\end{scope}
\end{tikzpicture}
\caption{Nearest-neighbour cancellation one level above a group plane, with free coordinates suppressed. For a pair (left), the two predecessors $(0,0)$ and $(1,-1)$ on $x_a+x_b=0$ cancel at $(1,0)$ on level $+1$ (dashed). For a triple (right), the three predecessors on $x_a+x_b+x_c=0$ carry weights $1,\omega,\omega^2$ and cancel at the site above.}
\label{fig:cancel}
\end{figure}

\medskip\noindent\textbf{Prior work and the mathematical barriers.}
Theorem~\ref{thm:AE} sits at the intersection of classical discrete potential theory, quantitative unique continuation on lattices, and critical sparse-support rigidity in dimensions $d\ge3$. The classical foundations of discrete harmonic functions and the lattice Liouville theorem go back to Heilbronn~\cite{Hei} and Duffin~\cite{Duf}, while quantitative propagation of smallness and discrete three-balls estimates on $\Z^d$ were developed by Guadie and Malinnikova~\cite{GM} and, via absolute monotonicity, by Lippner and Mangoubi~\cite{LM}. In dimension two, originally motivated by ruling out non-trivial translation-invariant probability measures on harmonic functions (a problem recently resolved in all dimensions by Bou-Rabee~\cite{BR}), Buhovsky, Logunov, Malinnikova, and Sodin~\cite{BLMS} proved that a discrete harmonic function bounded on a $(1-\varepsilon)$ fraction of every sufficiently large centred square is constant, and asked (\cite[Remark~1.4]{BLMS}) whether boundedness can be weakened to non-negativity. Beyond Liouville rigidity, their high-density argument fed directly into discrete quantitative unique continuation within the Anderson--Bernoulli localization program initiated in the continuum by Bourgain and Kenig~\cite{BK}: it inspired Ding and Smart's two-dimensional lattice localization theorem~\cite{DS} as well as Li and Zhang's three-dimensional lattice unique continuation principle and localization theorem~\cite{LZ} (see also~\cite{Mal} for a broader survey of continuous and discrete unique continuation).

Without any growth or finite-rank assumptions, the planar one-sided Liouville problem was resolved in full generality by the author~\cite{Hu}, who showed that for any nonconstant real harmonic function on $\Z^2$ and any $a\le b$, both $\{u<a\}$ and $\{u>b\}$ occupy a uniform positive proportion of common arbitrarily large squares, and independently---subsequently and under a slightly weaker formulation---by Gaitan Montejo, Garz\'on, and Madrid~\cite{GGM} (version~2). When $d=2$, one has $K=2=d$, so $O(R^K)$ is already positive density and no lower-dimensional harmonic planes exist. For $d\ge3$, however, $K<d$ strictly, and examples such as \eqref{eq:sharp-pair} show that even two-sided boundedness off $O(R^K)$ points permits a rich family of plane-supported solutions.

On the exact-support side in higher dimensions, following quantitative lower bounds for lattice Schr\"odinger support cardinality developed in~\cite{LZ,Li26} and Wang's sharp quadratic bound and higher-dimensional estimates~\cite{Wang}, the author proved in \cite{Hu} a local critical inverse theorem in dimension three: if $\#(\supp u\cap Q_{30R})\le A R^2$, then $\supp u\cap Q_R$ is covered by $O_A(1)$ planes $x_i\pm x_j=b$; \cite{Hu} also established an algebraic one-sided theorem in all dimensions showing that if $\{u<0\}$ is contained in a proper real algebraic hypersurface ($I(\{u<0\})\ne(0)$), then $u=c+v$ off that hypersurface.

Four concrete mathematical barriers prevented these earlier arguments from reaching Theorem~\ref{thm:AE}:
\begin{enumerate}
\item \emph{Counting sets are not algebraic.} A set of $O(R^K)$ exceptional lattice sites in $Q_R$ need not lie on any polynomial of bounded degree (indeed \cite{Hu} exhibits an $O(R^2)$ lattice subset in $\Z^3$ whose minimal transverse cutting degree grows linearly in $R$), so degree-lowering polynomial commutators cannot directly isolate $\{u<b\}$.
\item \emph{Exact supports versus whole-lattice level sets and one-sidedness.} Functions satisfying $\#\{u<b\}=O(R^K)$ are typically nonzero everywhere on $\Z^d$. Exact-support propagation lemmas (such as the two-layer cubic growth in $\Z^3$ or Zariski closure bounds) do not see values away from zero, and filtering $u$ by signed difference operators can destroy one-sided bounds unless the free-axis operator is eliminated in favour of nonnegatively weighted filters.
\item \emph{Triples and the dimension gap for $d\ge4$.} For $d=3$, $K=2$ and every critical plane is a single pair $x_i\pm x_j=b$. Beginning at $d=4$ ($K=3$), the Zariski dimension $\lceil d/2\rceil=m$ and Wang's quantitative exponent $d^2/(2d-1)$ both fall strictly below $K=m+1$, while triples $x_a\pm x_b\pm x_c=b_B$ introduce genuinely non-pair geometry. Moreover, projections onto a fixed coordinate matching can miss oscillations inside pairs or triples.
\item \emph{Multi-scale separation.} Even knowing that a nonzero value forces $\gtrsim N^K$ large values at unit spacing ($h=1$) does not suffice for level-set filtering: selecting disjoint $h$-boxes from unit-scale points yields only $N^K/h^d$ centres, losing a growing factor $h^{d-K}$. To trap $\gtrsim h^K$ exceptional sites of $u$ around each surviving peak of a filtered function, one needs $\gtrsim(N/h)^K$ large values separated at \emph{every} spacing $h$.
\end{enumerate}

\medskip\noindent\textbf{Method and architecture.}
To cross these barriers we work in even dimension $d=2m\ge4$ first, where $K=m+1=d/2+1$, and then descend to odd dimensions $d=2m-1$ by adding a free axis. For each $V\in\cV_d$, let $F_V$ be its free indices and define in the complex Laurent ring $\C[T_1^{\pm1},\dots,T_d^{\pm1}]$ the ideal $I_V$ and the product ideal $\mathcal{J}$ by
\begin{equation}\label{eq:ideals}
 C_{V,B,\pm}=\sum_{i\in B}T_i^{\pm\epsilon_i},\qquad
 D_V=A_{F_V}-2dI,\qquad
 I_V=(C_{V,B,\pm},D_V),\qquad
 \mathcal{J}=\prod_{V\in\cV_d} I_V ,
\end{equation}
where $A_F=\sum_{i\in F}(T_i+T_i^{-1})$. A local identity $\mathcal{J}^M u=0$ means that every product choosing $M$ generators from each $I_V$ (with repetitions allowed) vanishes. Write $\cF_M$ for the finite set of products taking $M$ generators per direction using only the group operators $C_{V,B,\pm}$. Every $P\in\cF_M$ has nonnegative coefficients and $P(1)>0$, while on harmonic functions $D_V$ can be eliminated via the identity
\begin{equation}\label{eq:DV-elim}
 D_V=(A-2dI)-\sum_B(C_{V,B,+}+C_{V,B,-}).
\end{equation}
Thus filtering by $P\in\cF_M$ preserves one-sided level bounds while converting plane-supported components into zero.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[
  box/.style={draw=ink,rounded corners=3pt,fill=teal!5,align=center,font=\scriptsize,inner sep=4pt},
  eng/.style={draw=rust,rounded corners=3pt,fill=rust!5,align=center,font=\scriptsize,inner sep=4pt},
  arr/.style={->,>=Stealth,thick,ink}]
\node[eng] (sep) at (0,0) {\textbf{Separation \& Annihilator (Sec.~\ref{sec:separation})}\\$\cP_h\gtrsim(N/h)^K$ (Thm.~\ref{thm:packing})\\$\mathcal{J}^M u=0$ on exact supports (Thm.~\ref{thm:power})};
\node[box,left=0.55cm of sep] (local) {\textbf{Local Geometry (Secs.~2--5)}\\Moments, paired projections,\\thin-slab propagation, tangents};
\node[eng,right=0.55cm of sep] (cover) {\textbf{Ideal Covering (Sec.~\ref{sec:cover})}\\$(\prod I_V^M)v=0$ + $e^{\epsilon R}$ tails\\$\Longrightarrow \supp v\subset\bigcup\pi$ (Thm.~\ref{thm:cover})};
\node[box,anchor=north east] (thresh) at ($(sep.south)+(-0.45cm,-0.75cm)$) {\textbf{Threshold Reduction (Sec.~\ref{sec:threshold})}\\Chebyshev projections \& trace\\$\{u<-e^{\xi R}\}\Rightarrow\{|u|>e^{\epsilon R}\}$ (Thm.~\ref{thm:threshold})};
\node[box,anchor=north west] (gauss) at ($(sep.south)+(0.45cm,-0.75cm)$) {\textbf{Zero-Type Rigidity (Sec.~\ref{sec:gauss})}\\Tilted symbol $\sigma_p(\theta)$ curvature\\$\#\{u<b\}=O(R^{d/2+1})\Rightarrow u\equiv c$ (Thm.~\ref{thm:gaussian})};
\node[eng,anchor=north] (finish) at ($(thresh.south east)!0.5!(gauss.south west)+(0,-0.80cm)$) {\textbf{Fixed-Order Filtering \& Odd Descent (Sec.~\ref{sec:finish})}\\Box Cramer bound + small-type inversion $C^{-1}$ on $X_a$ $\Longrightarrow$ Theorem~\ref{thm:AE}};
\draw[arr] (local.east)--(sep.west);
\draw[arr] (sep.east)--(cover.west);
\draw[arr] (sep.south)--(finish.north);
\draw[arr] ([xshift=-0.75cm]cover.south east)|-(finish.east);
\draw[arr] ([xshift=0.55cm]thresh.south)--([xshift=-1.6cm]finish.north);
\draw[arr] ([xshift=-0.55cm]gauss.south)--([xshift=1.6cm]finish.north);
\end{tikzpicture}
\caption{Logical dependency of the main engines in the proof of Theorem~\ref{thm:AE}.}
\label{fig:roadmap}
\end{figure}

Figure~\ref{fig:roadmap} summarizes how the pieces assemble:
\begin{itemize}
\item \emph{Multi-scale separation and uniform annihilation (Sections~2--6).} To capture $(N/h)^K$ separated points at every scale $h$ and obtain a uniform order $M$ in $\mathcal{J}^M u=0$ for exact supports, we combine sparse moment recovery (Section~2), matching projections and fibre rectifiability (Section~3), narrow-rectangle and tilted-slab propagation (Section~4), and an iterated tangent-and-exchange procedure (Section~5). In particular, Theorem~\ref{thm:packing} closes the quantitative exponent gap from \cite{Wang} for $d\ge4$, giving $m_d(N)\asymp_d N^K$ for all $d\ge3$ (Corollary~\ref{cor:wang-gap}).
\item \emph{Product ideals without individual plane decompositions (Section~7).} Theorem~\ref{thm:cover} handles $(\prod_{V\in\cB}I_V^M)v=0$ for arbitrary (not necessarily harmonic) functions with sparse super-exponential tails via a two-radius induction and randomized transverse shifts.
\item \emph{From one-sided counts to two-sided bounds and zero-type rigidity (Sections~8--9).} Motivated by Bou-Rabee's Chebyshev polyharmonic method \cite{BR}, Theorem~\ref{thm:threshold} uses site-adapted projection polynomials to reduce one-sided exponential counts to two-sided ones. Theorem~\ref{thm:gaussian} rules out nonconstant harmonic backgrounds of zero exponential type under $\#\{u<b\}=O(R^{d/2+1})$ by combining Gaussian windows with the Stein--Tomas curvature estimate for the tilted Fourier symbol.
\item \emph{Fixed-order filtering and odd dimensions (Section~10).} An integer-matrix Cramer bound transfers exact-support annihilation at scale $h=o(R^{1/K})$ to uniform exponential bounds for $Pu$ ($P\in\cF_M$), and a lazy-walk $\ell^1$-difference argument inverts every $C_{V,B,\pm}$ on small-exponential-type spaces, locking all $Pu$ at one fixed order $M$. Extending $u$ constantly along an extra axis then yields the odd-dimensional theorem after ruling out projected triple planes without a free axis.
\end{itemize}

\medskip\noindent\textbf{Limitations and scope.}
Several natural boundaries of Theorem~\ref{thm:AE} remain open. First, the counting hypotheses are required at \emph{every} sufficiently large integer radius; the theorem cannot hold along an arbitrary sparse sequence of radii, as shown already in dimension two by the slow-sign-change construction of \cite[Section~2.5]{Hu} with negative density $O(1/\log R)$. Second, Theorem~\ref{thm:AE} classifies the critical exponent $K=\lfloor d/2\rfloor+1$ and says nothing about positive-density Liouville theorems (or intermediate exponents $s\in(K,d)$) when $d\ge3$. Indeed, while Theorem~\ref{thm:threshold} converts one-sided sparsity to two-sided exponential thresholds for any $s<d$, the Gaussian-window curvature estimate of Theorem~\ref{thm:gaussian} has sharp threshold $k_*=d/2+1$. Third, the restriction $d\ge3$ is inherent in this formulation since $K=d$ for $d\le2$, where the problem takes the fixed-density $(1-\varepsilon)$ form of \cite{BLMS,GGM,Hu}. Fourth, the plane-count bound in parts (1) and (2) is ineffective in $d$ and $A_0$ due to the compactness arguments in Section~6 and the probabilistic induction in Section~7. Finally, the classification relies on the exact symmetries and nonzero central coefficient of the nearest-neighbour Laplacian; weighted conductances or general finite-range operators alter the ideal $\mathcal{J}$ and its characteristic planes.

\medskip\noindent\textbf{Organization of the paper.}
Sections~\ref{sec:moments}--\ref{sec:flat-limits} build the local interpolation, matching, slab propagation, and tangent tools feeding the separation and exact-support engines of Section~\ref{sec:separation}. Section~\ref{sec:cover} proves the ideal covering theorem. Sections~\ref{sec:threshold} and~\ref{sec:gauss} establish the one-sided threshold reduction and the zero-exponential-type Liouville theorem. Section~\ref{sec:finish} completes the proof of Theorem~\ref{thm:AE} in even and odd dimensions. Asymptotic notation $X\lesssim Y$ or $X=O(Y)$ permits implicit constants depending on $d$ unless subscripts specify additional dependence, and $X\asymp Y$ means $X\lesssim Y\lesssim X$.

\medskip\noindent\textbf{AI statement.}
Following the author's November 2026 work \cite{Hu}, a collection of unresolved follow-up problems---drawn primarily along the research directions outlined in Malinnikova's 2023 EMS survey~\cite{Mal} and her 2017 IAS lecture (\emph{An improvement of Liouville theorem for discrete harmonic functions}), together with several additional questions---was explored using GPT-6.3, yielding substantial progress from which the present result stood out. The mathematical proofs in the core argument were produced autonomously by GPT-6.3 without intermediate human mathematical intervention during discovery. The mathematical exposition, structural reorganization, line-by-line verification, TikZ diagrams, and final manuscript preparation were refined with the assistance of Gemini 4 Neon. The author has checked and understood parts of the mathematical argument and assumes full responsibility for the mathematical correctness and content of the manuscript.

\medskip\noindent\textbf{Acknowledgments.}
The author thanks Mikhail Sodin for his encouragement and comments, for bringing to the author's attention the question on non-trivial translation-invariant probability measures on harmonic functions on $\Z^d$ (which in two dimensions motivated \cite{BLMS}), and for informing the author of Ahmed Bou-Rabee's resolution \cite{BR}, whose Chebyshev polyharmonic extension technique motivated the one-sided threshold reduction in Section~\ref{sec:threshold}.

\section{Moment recovery on sparse lattice sets and plane powers}\label{sec:moments}

Two distinct interpolation mechanisms enter the local analysis of Sections~\ref{sec:pair} and~\ref{sec:slab}. For exact supports we only need a degree bound on sparse sets, whereas for thresholded level sets we also must bound the amplification of coefficients when recovering weights from polynomial moments. In this section we establish a multi-dimensional moment recovery estimate (\textbf{Lemma~\ref{lem:moments}}) via planar B\'ezout interpolation, curve counting, and rich-line determinants, and deduce a quadratic non-isolation bound for powers of $A_2-\lambda I$ (\textbf{Lemma~\ref{lem:planepower}}).

Write $B_\alpha(x)=\prod_{i=1}^l\binom{x_i}{\alpha_i}$ for $\alpha\in\Z_{\ge0}^l$, using the polynomial convention $\binom{t}{k}=t(t-1)\cdots(t-k+1)/k!$ at all integers. For a nonempty subset $E\subset Q_N^l$ ($N\ge2$) and weights $(a_x)_{x\in E}\subset\C$, define the moment norm through degree $t$ by
\[
 \mathcal M_t(a)=\max_{|\alpha|_1\le t}\left|\sum_{x\in E}a_x B_\alpha(x)\right|.
\]
Let $L$ be the largest number of points of $E$ lying on any real affine line, and let $s$ be the largest cardinality among all orthogonal projections of $E$ onto pairs of coordinate axes (with $s=1$ when $l=1$). Set $r=N^{2/3}s^{1/6}$ and $\Phi(t)=t\log(eN/t)$ for $t>0$, with $\Phi(0)=0$. Note that $\Phi$ is concave and increasing on $[0,N]$, and satisfies $\Phi(t_1+t_2)\le\Phi(t_1)+\Phi(t_2)$ and $\Phi(At)\le A\Phi(t)$ for $A\ge1$ whenever arguments remain in $[0,N]$.

\begin{lemma}\label{lem:moments}
For every $l\ge1$ there exist constants $\delta_l\in(0,1)$ and $C_l>0$ depending only on $l$ such that, whenever $E\subset Q_N^l$ ($N\ge2$) is nonempty and $r+L\le\delta_l N$,
\[
 \max_{x\in E} |a_x|\le \exp\{C_l(\Phi(r)+\Phi(L))\}\,\mathcal M_{C_l(r+L)}(a).
\]
In particular, if $s=o(N^2)$ and $L=o(N)$, weights on $E$ are recovered from moments of degree $o(N)$ with loss $e^{o(N)}$.
\end{lemma}

We first record the passage from sup norms to Newton moments and settle the one-dimensional base case. For $1\le D\le N$ and $|\alpha|_1=j\le D$, every factor $|\binom{x_i}{\alpha_i}|$ on $Q_N^l$ is at most $(2N)^{\alpha_i}/\alpha_i!$, so $\max_{Q_N^l}|B_\alpha|\le(2lN)^j/j!\le\exp(C_l\Phi(D))$. A polynomial $P$ of total degree at most $D$ with $\max_{Q_N^l}|P|\le H$ expands as $P(x)=\sum_{|\alpha|_1\le D}c_\alpha B_\alpha(x)$, where the Newton coefficient $c_\alpha=(\Delta_1^{\alpha_1}\cdots\Delta_l^{\alpha_l}P)(0)$ reads values only on $[0,D]^l\subset Q_N^l$ and therefore satisfies $|c_\alpha|\le 2^{|\alpha|_1}H\le 2^D H$. Summing over the at most $(D+1)^l$ multi-indices gives
\begin{equation}\label{eq:test}
 \left|\sum_{x\in E} a_x P(x)\right|\le e^{C_l\Phi(D)} H\,\mathcal M_D(a)
\end{equation}
for all $0\le D\le N$ (the case $D=0$ being immediate).

When $l=1$, $E$ consists of $h=|E|=L\le\delta_1 N$ distinct integer nodes in $[-N,N]$. The $i$-th cardinal Lagrange polynomial in increasing order has denominator at least $(i-1)!(h-i)!$ and numerator on $Q_N^1$ at most $(2N)^{h-1}$, hence sup norm at most $(4N)^{h-1}/(h-1)!\le e^{C\Phi(h)}$ for $h\ge2$ (and $1$ for $h=1$). Applying \eqref{eq:test} at degree $D=h-1<N$ proves Lemma~\ref{lem:moments} for $l=1$.

\subsection{Two plane interpolation bounds}
We next establish the two planar algebraic ingredients needed when $l=2$. First, two coprime plane polynomials of positive degrees $a,b$ have at most $ab$ common zeros over $\C$, and on any subset of them polynomials of degree $a+b-2$ interpolate arbitrary data. To see this, homogenize the two polynomials to coprime forms $F,G\in\C[X,Y,Z]$ of degrees $a,b$. In the space $H_j$ of ternary forms of degree $j$ (zero for $j<0$), unique factorization gives $FH_{j-a}\cap GH_{j-b}=FGH_{j-a-b}$. For $j\ge a+b-2$, the identity $\dim H_k=\binom{k+2}{2}$ remains valid at $k=-1,-2$, so the codimension of $FH_{j-a}+GH_{j-b}$ in $H_j$ equals the mixed difference
\[
 \binom{j+2}{2}-\binom{j-a+2}{2}-\binom{j-b+2}{2}+\binom{j-a-b+2}{2}=ab.
\]
Since products of separating linear forms evaluate surjectively onto any finite set of projective points in sufficiently high degree, there are at most $ab$ projective common zeros. Choose a line $\ell=0$ avoiding all of them. On $\ell=0$, the restrictions $\overline{F},\overline{G}$ are coprime binary forms of degrees $a,b$, so the corresponding dimension count in binary forms of degree $j\ge a+b-1$ yields $H_j=FH_{j-a}+GH_{j-b}+\ell H_{j-1}$. Evaluating at fixed representatives of any subset $S$ of the common zeros kills $FH_{j-a}+GH_{j-b}$, while multiplication by $\ell$ acts diagonally and invertibly on $\C^S$. Descending from high degree down to $j=a+b-2$ shows that $H_{a+b-2}$ surjects onto $\C^S$, and dehomogenizing proves the claim.

Second, for any polynomial $F\in\C[X,Y]$ irreducible over $\C$ with $2\le a=\deg F\le N$,
\begin{equation}\label{eq:curve}
 \#(Q_N^2\cap\{F=0\})\le C(a^2+a^{4/3}N^{2/3}).
\end{equation}
If $F$ is not a scalar multiple of a real polynomial, then $F$ and $\overline{F}$ are coprime of degree $a$, giving at most $a^2$ real zeros. Assume therefore that $F\in\R[X,Y]$. Put $H=\lfloor(N/a)^{1/3}\rfloor\in[1,N]$. For every nonzero integer shift $h\in Q_H^2$, the translate $F(x+h)$ is coprime to $F(x)$: otherwise $F(x+h)=\lambda F(x)$ by irreducibility, comparing homogeneous leading forms forces $\lambda=1$, and periodicity $F(x+th)=F(x)$ reduces $F$ after a linear change of variables to a univariate polynomial of degree $a\ge2$, contradicting irreducibility. Intersecting $F$ with its $\le 8H^2$ translates shows that at most $8H^2a^2$ points of $Q_N^2\cap\{F=0\}$ lie within $|\cdot|_\infty$-distance $H$ of another such point.

Around each remaining point $x_0$, place the closed square $S_{x_0}=Q_{H/3}(x_0)$; these squares are pairwise disjoint. At most $a(a-1)$ squares meet $\{F=F_Y=0\}$ (since irreducibility with $a\ge2$ ensures $F_Y\not\equiv0$ and $\gcd(F,F_Y)=1$). For any remaining square $S_{x_0}$, the connected component $\mathcal C$ of $S_{x_0}\cap\{F=0\}$ containing $x_0$ must meet $\partial S_{x_0}$: otherwise, at a point $p\in\mathcal C\subset\operatorname{int} S_{x_0}$ maximizing the $X$-coordinate, we have $F_Y(p)\ne0$, so the implicit function theorem produces a smooth curve arc through $p$ inside $S_{x_0}\cap\{F=0\}$, which must belong to $\mathcal C$ and extend strictly further right. Thus at least one coordinate projection of $\mathcal C$ has length at least $H/3$. Because $F$ cannot vanish identically on any vertical line $X=X_0$ (irreducibility with $a\ge2$) and the squares are disjoint, each vertical line meets at most $a$ distinct curves $\mathcal C$ and hence at most $a$ squares whose $X$-projection has length $\ge H/3$. Integrating this multiplicity over $[-N-H/3,N+H/3]$ counts at most $9Na/H$ such squares, and symmetrically for $Y$. Combining the singular, clustered, and projected counts with $H=\lfloor(N/a)^{1/3}\rfloor$ gives \eqref{eq:curve}.

Consequently, if $D\subset Q_N^2$ satisfies $|D|\le s$ and has at most $3\sqrt{s}$ points on any line, then polynomials of degree $\lceil C_0 r\rceil$ interpolate arbitrary data on $D$ once $r/N$ is sufficiently small. Indeed, since $\binom{t+2}{2}>s$ at $t=\lfloor\sqrt{2s}\rfloor$, there exists a nonzero polynomial of degree $\le 2\sqrt{s}$ vanishing on $D$; replacing each irreducible factor by its first power yields a square-free polynomial $P$ of degree $\le 2\sqrt{s}\le 2r<N$ vanishing on $D$. Let $D_{\mathrm{mult}}$ be the set of points in $D$ lying on at least two distinct irreducible factors of $P$. A generic directional derivative $\partial_v P$ is coprime to $P$ by square-freeness and vanishes on $D_{\mathrm{mult}}$, so degree $2\deg P-3\le 4r$ interpolates arbitrary data $f$ on $D_{\mathrm{mult}}$ by a polynomial $R_0$. Next, for each irreducible factor $F$ of $P$ of degree $a$, let $D_F=D\cap\{F=0\}$. When $a=1$, $|D_F|\le 3\sqrt{s}\le 3r$; when $a\ge2$, \eqref{eq:curve} gives $|D_F|/a\le C(a+a^{1/3}N^{2/3})\le C'r$ since $a\le 2\sqrt{s}\le 2r$. At degree $t=a+\lceil|D_F|/a\rceil$, the space of polynomials of degree $\le t$ modulo $(F)$ has dimension $a(t+(3-a)/2)>|D_F|$, so there exists a nonzero polynomial $G_F\not\equiv 0\pmod F$ (hence coprime to $F$ by irreducibility) of degree $\le t$ vanishing on $D_F$. Interpolating $(f-R_0)/(P/F)$ on $D_F\setminus D_{\mathrm{mult}}$ and $0$ on $D_F\cap D_{\mathrm{mult}}$ in degree $a+t-2$, multiplying by $P/F$, and adding $R_0$ interpolates $f$ on all of $D$ in degree $\le\lceil C_0 r\rceil$.

\subsection{Lines and a determinant}
For a planar set $E\subset Q_N^2$ of size $s\ge1$, let $\cL$ be the collection of real affine lines carrying strictly more than $3\sqrt{s}$ points of $E$. Any $k=\lceil\sqrt{s}\rceil$ such lines would cover more than $3k\sqrt{s}-\binom{k}{2}>s$ points of $E$, so $q=|\cL|<\sqrt{s}$ (and $\cL=\emptyset$ for $s\le 9$). For any subfamily $\cL'\subset\cL$, there is a polynomial $Q$ of degree $q'=|\cL'|\le q$ vanishing on all lines of $\cL'$, with $|Q(x)|\ge1$ at every grid point $x\in\Z^2\setminus\bigcup_{\ell\in\cL'}\ell$ and
\begin{equation}\label{eq:erase}
 \max_{Q_N^2}|Q|\le e^{C\Phi(r)}.
\end{equation}
Indeed, write each line of $\cL'$ as $\nu\cdot x=b$ with a primitive integer normal $\nu$ of chosen sign and $b\in\Z$. Since consecutive lattice points on the line are separated by $|\nu|_\infty$ in maximum norm and the line carries more than $3\sqrt{s}$ points in $Q_N^2$, we have $|\nu|_\infty\le N/\sqrt{s}$, leaving at most $D_1=CN^2/s$ distinct normals. For each normal $\nu$ occurring $k_\nu\ge1$ times in $\cL'$, divide the product of its $k_\nu$ linear forms $\nu\cdot x-b_j$ by $(k_\nu/(2e))^{k_\nu}$. At any integer lattice point off these $k_\nu$ parallel lines, the integer product of distances is at least $\lfloor k_\nu/2\rfloor!\lceil k_\nu/2\rceil!\ge k_\nu!/2^{k_\nu}\ge (k_\nu/(2e))^{k_\nu}$, giving $|Q|\ge1$ off $\cL'$. On $Q_N^2$, each linear form is at most $4|\nu|_\infty N\le 4N^2/\sqrt{s}$, so when $q'=\sum_\nu k_\nu>0$, concavity of $t\mapsto t\log(A/t)$ on at most $D_1$ nonzero groups bounds $\log\max_{Q_N^2}|Q|$ by
\[
 q'\log\frac{8e N^2 D_1}{\sqrt{s}\,q'}
 \le C\sqrt{s}\log(eN/\sqrt{s})\le C\Phi(r),
\]
using $\sqrt{s}\le r\le N$ (and $Q=1$ when $q'=0$). Normalizing parallel lines together avoids a loss of order $q\log N$.

\begin{proof}[Proof of Lemma~\ref{lem:moments} for $l=2$]
We induct on $s=|E|$ to prove the stronger form
\[
 \max_{x\in E}|a_x|\le e^{A_1\Phi(r)+A_2\Phi(L)}T,\qquad T=\mathcal M_{A_0 r+L}(a),
\]
with absolute constants $A_0,A_1,A_2$ chosen below, reducing $\delta_2$ so that $(A_0+1)r+L\le N$ and $3r\le N$. Increasing $T$ by an arbitrarily small $\eta>0$ and letting $\eta\downarrow0$ afterward, we assume $T>0$. Choose a large absolute constant $A_0$ satisfying $A_0\ge 2(C_0+1)+1$ and $A_0(1-\theta)\ge4$, where $\theta=2^{-1/6}$ and $C_0$ is the planar interpolation constant above.

Let $E'=E\setminus\bigcup_{\ell\in\cL}\ell$ be the subset off all rich lines, and put $b_x=Q(x)a_x$ for $x\in E'$, where $Q$ erases all lines of $\cL$. Since $\deg Q=q\le\sqrt{s}\le r$, \eqref{eq:test} and \eqref{eq:erase} bound the moments of $b$ on $E'$ through degree $A_0 r-q$ by $e^{C\Phi(r)}T$. Set $D=\{x\in E':|b_x|>T\}$. Subtracting the at most $(2N+1)^2$ terms of $E'\setminus D$ using $|B_\alpha|\le e^{C_2\Phi(A_0r)}$ and absorbing fixed powers of $N$ into $\Phi(r)\ge r\ge N^{2/3}$ shows that $b|_D$ also has moments through $A_0 r-q$ at most $e^{C\Phi(r)}T$ (for an enlarged constant $C$).

If $h=|D|>0$, every line meets $D$ in at most $3\sqrt{s}$ points, so Section~2.1 provides $h$ Newton monomials $B_{\alpha_1},\dots,B_{\alpha_h}$ of degrees $\le n_0=\lceil C_0 r\rceil$ whose evaluation matrix $W=(B_{\alpha_j}(x))_{x\in D,\,1\le j\le h}$ is invertible. Since $W$ has integer entries, $|\det W|\ge1$. The entries of $M=W^{\mathsf T}\operatorname{diag}(b_x)_{x\in D}W$ are moments of products $B_{\alpha_j}B_{\alpha_k}$ of degree $\le 2n_0\le A_0 r-q$ and sup norm $\le e^{C\Phi(r)}$ on $Q_N^2$, hence bounded by $e^{C_3\Phi(r)}T$ via \eqref{eq:test}. Hadamard's inequality gives
\[
 T^h \prod_{x\in D}\frac{|b_x|}{T}\le |\det W|^2\prod_{x\in D}|b_x|=|\det M|\le h^{h/2}(e^{C_3\Phi(r)}T)^h,
\]
so $\sum_{x\in D}\log(|b_x|/T)\le C_4 h\Phi(r)$. Each summand is strictly positive, so setting $C'=2C_4$ ensures that $D'=\{x\in E':|b_x|>e^{C'\Phi(r)}T\}$ has cardinality at most $h/2\le s/2$. Subtracting $D\setminus D'$ bounds the moments of $b|_{D'}$ through degree $A_0 r-q$ by $e^{C''\Phi(r)}T$.

If $D'\ne\emptyset$, its parameters satisfy $r'\le\theta r$ ($\theta=2^{-1/6}$) and $L'\le\min(L,3\sqrt{s})\le 3r$, so $A_0 r'+L'\le A_0\theta r+3r\le A_0 r-q$ and $\Phi(r')\le\Phi(\theta r)\le\chi\Phi(r)$ with $\chi=\theta(1+\log(1/\theta))<1$, while $\Phi(L')\le\Phi(3r)\le 3\Phi(r)$. Applying the induction hypothesis to $D'$ (noting $|D'|\le s/2<s$, which also covers the base case $s=1$ where $D'=\emptyset$) and dividing by $|Q(x)|\ge1$ on $E'$ yields
\[
 \max_{x\in E'}|a_x|\le T\exp\{(C''+\chi A_1+3A_2)\Phi(r)\}.
\]
To recover a point $x_0$ belonging to a single rich line $\ell\in\cL$, let $Q_{-\ell}$ erase $\cL\setminus\{\ell\}$ and multiply by the cardinal Lagrange polynomial $p_{x_0}$ (in a nonconstant coordinate) isolating $x_0$ among all single-line points of $E$ on $\ell$. Since $p_{x_0}$ has degree $<L$, modulus $1$ at $x_0$, and sup norm $\le e^{C\Phi(L)}$ on $Q_N^2$, applying \eqref{eq:test} to $Q_{-\ell}p_{x_0}$ (of degree $\le q+L\le A_0 r+L$) and subtracting the controlled off-line contribution over $E'$ bounds $|a_{x_0}|$. Finally, for a point $x_0$ lying on two or more lines of $\cL$, let $Q_{x_0}$ erase all lines of $\cL$ missing $x_0$. Every other multiple intersection lies on at least one line missing $x_0$ and vanishes under $Q_{x_0}$; applying \eqref{eq:test} and subtracting both $E'$ and single-line terms gives
\[
 \max_{x\in E}|a_x|\le T\exp\{(C_1+\chi A_1+3A_2)\Phi(r)+C_2\Phi(L)\}
\]
with $C_1,C_2$ independent of $A_1,A_2$. Choosing $A_2\ge C_2$ and then $(1-\chi)A_1\ge C_1+3A_2$ closes the planar induction.
\end{proof}

\subsection{Lifting from a coordinate plane}
To prove Lemma~\ref{lem:moments} in dimension $l\ge3$, write $x=(z,y)\in\Z^2\times\Z^{l-2}$ and let $D\subset Q_N^2$ be the projection of $E$ onto $z$, with $|D|=s_0\le s$. Deleting coordinates injectively on a fixed $z$-fibre or an affine hyperplane cannot increase either the maximal collinearity $L$ or the maximal two-coordinate projection size $s$. By induction on $l$, every $(l-1)$- or $(l-2)$-dimensional application requires degree at most $C_{<l}(r+L)$ and loses at most $\exp(C_{<l}(\Phi(r)+\Phi(L)))$.

Let $Q(z)$ erase all rich lines $\cL$ of $D$. For each $|\beta|_1\le C_{<l}(r+L)$, apply the planar lemma to the off-line weights $w_\beta(z)=Q(z)\sum_{y:(z,y)\in E}a_{z,y}B_\beta(y)$. Because $Q$ kills all rich lines of $D$, the support of $w_\beta$ lies off $\cL$ and hence has collinearity at most $3\sqrt{s_0}$; thus the planar lemma needs moments of degree only $\le C'r$ (testing $Q(z)B_\alpha(z)B_\beta(y)$ via \eqref{eq:test}). Dividing by $|Q(z)|\ge1$ for $z\notin\bigcup\cL$ and applying the $(l-2)$-dimensional induction hypothesis on each fixed fibre recovers $|a_{z,y}|$ for all $z$ off $\cL$. Next, for each $\ell\in\cL$, let $Q_{-\ell}(z)$ erase $\cL\setminus\{\ell\}$, delete one coordinate of $z$ injectively on $\ell$, and test $Q_{-\ell}(z)B_\gamma(z_1,y)$ up to $(l-1)$-dimensional degree $C_{<l}(r+L)$. Because $Q_{-\ell}$ vanishes on all other rich lines and on all multiple intersections, subtracting the known off-line terms yields the moments in dimension $l-1$ of $Q_{-\ell}(z)a_{z,y}$ on single-line fibres over $\ell$; induction and division by $|Q_{-\ell}(z)|\ge1$ recover all single-line points. Finally, for each multiple intersection $z_*$, testing with $Q_{z_*}(z)$ (erasing lines missing $z_*$) and subtracting both off-line and single-line terms yields the $(l-2)$-dimensional moments on the fibre over $z_*$. Since each class is recovered in parallel from the preceding ones, choosing $C_l$ large enough to absorb $1+C'+C_{<l}$ and all losses, and reducing $\delta_l$, finishes the proof of Lemma~\ref{lem:moments}. \hfill$\square$

\subsection{Sparse supports for powers in the plane}
We conclude this section with a planar non-isolation result for powers of $A_2-\lambda I$ ($\lambda\ne0$), proved using the rich-line polynomial method above. It will be applied on the free axes in Proposition~\ref{prop:slab} when the ambient support is exact ($T=0$).

\begin{lemma}\label{lem:planepower}
Let $P=A_2-\lambda I$ with $\lambda\in\C\setminus\{0\}$. There exist absolute constants $c_0,c_1>0$ such that if $v:Q_N^2\to\C$ satisfies $v(0)\ne0$ and $P^n v=0$ on $Q_{N-n}^2$ for some integer $0\le n\le c_0 N$, then $\#(\supp v\cap Q_N^2)\ge c_1 N^2$.
\end{lemma}
\begin{proof}
Suppose the assertion fails along a sequence $N\to\infty$ with $n=o(N)$ and $E=\supp v\cap Q_N^2$ of size $s=o(N^2)$. Multiplication by a polynomial $q$ of degree $b$ increases the annihilating power by at most $b$, shrinking the valid box by $b$: writing $[P,M_q]f(x)=\sum_{|e|_1=1}(q(x+e)-q(x))f(x+e)$ lowers the degree of $q$ by at least one at each commutator, so $P^{n+b}(qv)=0$ on $Q_{N-n-b}^2$.

Put $R=\lfloor N/8\rfloor$. A multiplier $q$ of degree $b=o(N)$ cannot isolate a nonzero point $x\in Q_{N/2}^2$ among the support in $x+Q_{2R}^2$: otherwise $w=qv$ would satisfy $P^R w=0$ on $Q_{N-R-b}^2\ni x+Re_1$ (since $R\ge n+b$ for large $N$), whereas evaluating $(P^R w)(x+Re_1)$ reads only values of $w$ in $x+Q_{2R}^2$ and gives $1\cdot w(x)\ne0$, a contradiction.

Let $Q$ erase all rich lines $\cL$ of $E$ ($\deg Q=q\le\sqrt{s}=o(N)$). By planar interpolation in Section~2.1 applied to $E'=E\setminus\bigcup\cL$, multiplying $Q$ by a polynomial of degree $O(r+\sqrt{s})=o(N)$ isolates any point of $E'$, so inside $Q_{N/2}^2$ all support of $v$ lies on $\cL$. For each $\ell\in\cL$, erase $\cL\setminus\{\ell\}$ with $Q_{-\ell}$; the product $w=Q_{-\ell}v$ satisfies $P^b w=0$ on $Q_{N-b}^2$ ($b=n+q=o(N)$) and is supported on $\ell$ inside $Q_{N/2}^2$. If $\ell$ has a primitive normal $\nu=(\nu_1,\nu_2)$ with $|\nu_1|\ne|\nu_2|$, one unit step $e\in\{\pm e_1,\pm e_2\}$ strictly maximizes $\nu\cdot e$ (and exceeds $0=\nu\cdot 0$). For $x\in\ell\cap Q_{N/3}^2$, evaluating $(P^b w)(x-be)=w(x)$ forces $w=0$ on $Q_{N/3}^2$. If $|\nu_1|=|\nu_2|=1$, reflect if needed so $\ell$ is $x_1+x_2=c_0'$. On $y_1+y_2=c_0'-b$ inside $Q_{N/2-b}^2$, testing $P^b w(y)=0$ gives $C^b w(y)=0$ where $C=T_1+T_2$, because only $T_1,T_2$ raise $y_1+y_2$ to level $c_0'$; at every other level $y_1+y_2\ne c_0'-b$, $C^b w(y)$ reads only off-line points and vanishes automatically. Raising the commuting identity $\lambda I=(1+T_1^{-1}T_2^{-1})C-P$ to power $2b-1$ yields a sum of terms each divisible by $C^b$ or $P^b$, with shift margin at most $4b$, forcing $w=0$ on $Q_{N/3}^2$ as well.

Thus every point of $E\cap Q_{N/3}^2$ is a multiple intersection of $\cL$, and in particular $0$ is one. Erasing all lines of $\cL$ not passing through $0$ leaves $0$ isolated inside $Q_{N/3}^2\supset Q_{2R}^2$, contradicting the opening non-isolation step.
\end{proof}

\section{Paired projections and fibre rectifiability}\label{sec:pair}

We now turn to the first geometric ingredient behind multi-scale separation. A naive projection onto a chosen half of the coordinate axes can collapse an alternating pair solution such as \eqref{eq:sharp-pair} onto a hyperplane or lower-dimensional slice. Fixing a perfect matching of the $2m$ coordinates while allowing independent signs within each pair overcomes this blindness: at least one signed matching must see positive $m$-dimensional volume (\textbf{Proposition~\ref{prop:matching}}), and on every fibre of a fixed matching, the limit set must either have infinite length or meet a Lipschitz curve in positive length (\textbf{Proposition~\ref{prop:fibre}}). Both proofs rely on a row Laurent transform centered at $-1$ that converts two-coordinate harmonicity into a strictly contracting triangular system.

\begin{proposition}\label{prop:matching}
Let $x\in Q_N^{2m}$ be active coordinates and $z\in Q_N^s$ auxiliary coordinates ($s\ge0$, possibly absent). Let $F_N$ take values in a finite-dimensional normed space (allowed to vary with $N$) and satisfy
\[
 \|(A_x-\mathcal M)F_N\|\le T_N\ \text{in the interior of }Q_N^{2m}\times Q_N^s,\qquad
 \|F_N(0,0)\|>T_N e^{aN},
\]
for some $T_N>0$ and $a>0$, where $\mathcal M F(x,z)=\sum_{|\nu|_\infty\le1}M_{z,\nu}F(x,z+\nu)$ with $\sum_\nu\|M_{z,\nu}\|\le D$ uniformly. Let $S$ be any Hausdorff limit of
\[
 N^{-1}\{x\in Q_N^{2m}:\exists z\in Q_N^s,\ \|F_N(x,z)\|>T_N\}
\]
along a sequence $N\to\infty$. Then for every compact neighbourhood $K$ of $0$ inside $(-1,1)^{2m}$ and \emph{every} prescribed perfect matching $(i_k,j_k)_{k=1}^m$ of $\{1,\dots,2m\}$, there exists a choice of signs $\sigma\in\{\pm1\}^m$ such that the linear map $P_\sigma x=(x_{i_k}+\sigma_k x_{j_k})_{k=1}^m$ sends $S\cap K$ to a set of positive $m$-dimensional Lebesgue measure.
\end{proposition}

\begin{proof}
We first note a directed-walk property. Applying the equation at $(x+e_1,z)$ (two steps inside the boundary) expresses $F_N(x,z)$ via $(A_x-\mathcal M)F_N(x+e_1,z)$ and $4m-1$ neighbours of $(x+e_1,z)$ together with $\mathcal M$. By the triangle inequality, one of the remaining function values has norm at least $(\|F_N(x,z)\|-T_N)/(4m-1+D)$, with $x_1$ increased by $1$ or $2$ and every other coordinate of $x$ and $z$ changed by at most $1$. Starting above $T_N e^{\theta N}$ ($\theta>0$), one can therefore walk $\lfloor cN\rfloor$ steps staying above $T_N e^{\theta N/2}>T_N$ inside any given neighbourhood of $0$ for small $c>0$. For $m=1$, permuting $(i_1,j_1)$ to $(1,2)$ and passing to a subsequential Hausdorff limit of the scaled walk produces a compact continuum in $S\cap K$ with nonconstant $x_1$-coordinate; since $2x_1=(x_1+x_2)+(x_1-x_2)$, at least one of its sum or difference projections contains a nondegenerate interval.

Induct on $m\ge2$, allowing arbitrary fixed $s$ and $D$. Permute coordinates so the matching is $((1,2),(3,4),\dots,(2m-1,2m))$. Write $w=(x_1,x_2)$, $t=(x_3,\dots,x_{2m})$, $\lambda_\pm(w)=w_1\pm w_2$, and let $P$ range over the $2^{m-1}$ signed matchings on $t$. Assume for contradiction that for some compact neighbourhood $K$ of $0$ in $(-1,1)^{2m}$, every $P_\sigma(S\cap K)$ has $m$-measure zero. Choose a closed box $D_0=Q_\rho(0)\subset\operatorname{int} K\cap(-1/2,1/2)^{2m}$. Put $\theta=a/4$, $T_j=T_N e^{j\theta N}$, and $r_j=1-j/8$ ($0\le j\le4$). Passing to a subsequence of the given sequence $N\to\infty$, take simultaneous Hausdorff limits $S_j$ in $[-1,1]^{2m}$ of $N^{-1}\{x:\exists z\in Q_{r_j N}^s,\ \|F_N(x,z)\|>T_j\}$, so that
\[
 0\in S_4\subset S_3\subset S_2\subset S_1\subset S_0=S.
\]

\emph{Typical sections.}
Near any point $(w_0,t_0)\in S_j\cap\operatorname{int} D_0$ ($j\ge1$), the projection of $S_{j-1}\cap D_0$ under some $P$ has positive $(m-1)$-volume. Indeed, pick approximating sites $(w_N,t_N,z_N)$ with $(w_N,t_N)/N\to(w_0,t_0)$, $|z_N|_\infty\le r_j N$, and $\|F_N\|>T_j$, take radius $L=\lfloor cN\rfloor$ with $c<\min(\rho/2,1/16)$ small enough that $Q_c(w_0,t_0)\subset D_0$ and $r_j N+L<r_{j-1}N$, and apply the induction hypothesis to $t$ at threshold $T_{j-1}$ with auxiliary coordinates $(w,z)$ and operator $\mathcal M-A_w$ (bound $D+4$); rescaling back to $N$ gives the positive $(m-1)$-volume in $S_{j-1}\cap D_0$.

Call $t$ \emph{typical} if both $\lambda_\pm$ images of the section $\{w:(w,t)\in S_0\cap D_0\}$ have one-dimensional measure zero. For each $P$, because $|(P,\lambda_\pm)(S_0\cap D_0)|_m=0$, Fubini's theorem implies that almost every $\xi\in\R^{m-1}$ has the property that \emph{every} $t$ with $Pt=\xi$ is typical. Hence every point of $S_j\cap\operatorname{int} D_0$ ($j\ge1$) is approximated by typical points of $S_{j-1}$.

Choose $(w_*,t_*)\in S_3\cap\operatorname{int} D_0$ with $t_*$ typical. For an arbitrarily small $\delta>0$ (to be chosen below), select a small open rectangle $O$ in $(\lambda_+,\lambda_-)$ coordinates containing $w_*$, with $\overline O\subset Q_\delta(w_*)$ and $\partial O$ disjoint from the $w$-section of $S_0\cap D_0$ at $t_*$ (possible because the $\lambda_\pm$-projections of that section have empty interior). By compactness, for some $0<\eta<\min(\delta,1/32)$ the product of a thin band around $\partial O$ with $Q_{4\eta}(t_*)$ misses $S_0$ and $\overline O\times Q_{4\eta}(t_*)\subset\operatorname{int} D_0$. Cut $F_N$ to zero outside $w/N\in O$, calling the result $U$. For $|t/N-t_*|_\infty\le 2\eta$ and $|z|_\infty\le N-1$, every edge crossing $\partial(NO)$ has both endpoints small ($\le T_N$) for large $N$, whence
\begin{equation}\label{eq:cut}
 \|(A_t+A_w-\mathcal M)U\|\le 5T_N .
\end{equation}
Set $K_0=S_0\cap(\overline O\times Q_{2\eta}(t_*))$ and define
\[
 Z_\pm=\bigcup_P\{b\in\R:\ |\{Pt:(w,t)\in K_0,\ \lambda_\pm(w)=b\}|_{m-1}>0\}.
\]
By Fubini's theorem and the contradiction assumption, $Z_+$ and $Z_-$ are Lebesgue null sets. We show that $\lambda_\pm(w')\in Z_\pm$ for every $(w',t')\in S_2\cap(O\times\operatorname{int} Q_\eta(t_*))$.

\emph{Two short rows.}
Fix $(w',t')\in S_2\cap(O\times\operatorname{int} Q_\eta(t_*))$ and approach it by typical points in $S_1$. At a fixed typical point, on the $\lambda_+$ row through any approximating site above $T_1$, the scaled $\lambda_-$ values of sites $w\in NO$ with $\exists z\in Q_N^s,\ \|U(w,t_N,z)\|>T_N$ are $2/N$-separated and accumulate only in the $\lambda_-$-projection of the $w$-section of $S_0\cap D_0$ at the typical $t$-coordinate, a compact null set; thus there are $o(N)$ such sites, and likewise on the $\lambda_-$ row. Choosing successively larger $N$ from our subsequence with error $\le 1/i$ at step $i$ yields a diagonal sequence of sites $(w_N,t_N,z_N)$ satisfying
\[
 (w_N,t_N)/N\to(w',t'),\qquad |z_N|_\infty\le7N/8,\qquad \|U(w_N,t_N,z_N)\|>T_1,
\]
for which both the $\lambda_+$ and $\lambda_-$ row counts above $T_N$ are bounded by an integer $l=o(N)$ tending to infinity. (This diagonal selection precedes the inductive step below because $Z_\pm$ need not be closed.)

\emph{The row transform.}
Translate $w$ by a lattice point nearest $Nw_*$, writing $(x,y)$ for the translated coordinates; on $\supp U$, $|x|,|y|\le W:=\lceil\delta N\rceil+2$. Let $b_0$ be $x+y$ at the translated $w_N$. Define for $b\in\Z$
\[
 G_b(\xi)=\sum_y U(b-y,y,t,z)\xi^{y+W},\qquad
 G_b(-1+\zeta)=\sum_{j\ge0} c_{b,j}(t,z)\zeta^j ,
\]
restricting $(b,j)$ to the triangular index set $\Omega_l=\{(b,j):j\ge0,\ |b-b_0|+j\le l\}$ with norm $\|c\|_*=\max_{(b,j)\in\Omega_l} 10^{-j}\|c_{b,j}\|$. Under $A_w$, the sum $G_b$ transforms to $(1+\xi^{-1})G_{b+1}+(1+\xi)G_{b-1}$. Substituting $\xi=-1+\zeta$ gives $1+\xi=\zeta$ and $1+\xi^{-1}=-\sum_{i\ge1}\zeta^i$, so $A_w$ acts on $c$ by
\begin{equation}\label{eq:tri}
 (\mathcal B c)_{b,j}=c_{b-1,j-1}-\sum_{i=1}^j c_{b+1,j-i},
\end{equation}
with negative orders interpreted as zero. As Figure~\ref{fig:tri} illustrates, $\Omega_l$ is closed under \eqref{eq:tri} and $\|\mathcal B\|_*\le 1/10+\sum_{i\ge1}10^{-i}=1/10+1/9$. Since the error in \eqref{eq:cut} involves only powers $\xi^k$ with $-1\le k\le 2W+1$ and the Taylor coefficients of $\xi^{-1}=-1/(1-\zeta)$ at $\zeta=0$ have modulus $1$, while those of $(-1+\zeta)^k$ ($0\le k\le 2W+1$) have modulus $\le 2^{2W+1}$, we obtain
\[
 \|(A_t-(\mathcal M-\mathcal B))c\|_*\le e^{CW}T_N,\qquad
 \|c\|_*\le e^{CW}\max_{|x+y-b_0|\le l}\|U(x,y,t,z)\|
\]
for $|t/N-t_*|_\infty\le 2\eta$ and $|z|_\infty\le N-1$, with $\mathcal M-\mathcal B$ uniformly bounded by $D+1$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.76,>=stealth,font=\small]
\foreach \j in {0,...,4}{
 \pgfmathtruncatemacro{\r}{4-\j}
 \foreach \b in {-\r,...,\r} {
 \fill[ink!52] (\b,\j) circle (2pt);}}
\draw[ink!50] (-4,0)--(0,4)--(4,0);
\foreach \b/\j in {-1/2,1/2,1/1,1/0}{
 \draw[teal,thick,->] (0,2.88)--(\b,\j+.13);}
\fill[rust] (0,3) circle (3.6pt);
\node[anchor=north,text=ink] at (0,-.32) {row offset $b-b_0$};
\node[rotate=90,text=ink] at (-4.7,2) {order $j$};
\foreach \b in {-4,0,4}{\node[below,text=ink] at (\b,-.02) {\scriptsize $\b$};}
\begin{scope}[xshift=6cm,yshift=1cm]
\node[anchor=west,text=rust] at (0,2.4) {$c_{b_0,3}$};
\node[anchor=west,text=ink] at (0,1.45) {$c_{b_0-1,2}$};
\node[anchor=west,text=ink] at (0,.55) {$-c_{b_0+1,2}-c_{b_0+1,1}$};
\node[anchor=west,text=ink] at (0,-.15) {$\hphantom{-c_{b_0+1,2}}-c_{b_0+1,0}$};
\end{scope}
\end{tikzpicture}
\caption{The triangular index set $\Omega_l$ in \eqref{eq:tri} for $l=4$. Arrows indicate the four inputs contributing to $c_{b_0,3}$; every shift to an adjacent row spends at least one Taylor order $j$, making $\mathcal B$ contracting in $10^{-j}$.}
\label{fig:tri}
\end{figure}

At $(t_N,z_N)$, the centre row $b=b_0$ has $h\le l$ coefficients $a_r=U(b_0-(r-W),r-W,t_N,z_N)$ ($0\le r\le 2W$) exceeding $T_N$ in norm. The cardinal Lagrange polynomial $p$ of degree $h-1$ isolating the target index among these $h$ nodes satisfies $\max_{[0,2W]}|p|\le(4W)^{h-1}/(h-1)!\le e^{4W}$ and has Newton coefficients bounded by $2^j e^{4W}$. Using $\sum_r(-1)^r a_r\binom{r}{j}=(-1)^j c_{b_0,j}$, testing $((-1)^r a_r)$ against $p(r)$ and subtracting the small terms gives
\[
 \|U(w_N,t_N,z_N)\|\le e^{CW}(T_N+\|c(t_N,z_N)\|_*),
\]
where $C$ is independent of $\delta$. Choose $\delta>0$ so small that $CW\le\theta N/8$ for large $N$. Then $\|c(t_N,z_N)\|_* > (e^{CW}T_N) e^{3\theta N/4}$. Applying the induction hypothesis to $c$ on a box of radius $\lfloor\eta N/2\rfloor$ centred at $(t_N,z_N)$ with threshold $e^{CW}T_N$ gives a matching $P$ whose image has positive $(m-1)$-volume. Since $\|c(t,z)\|_*>e^{CW}T_N$ forces some $U(x,y,t,z)$ with $|x+y-b_0|\le l=o(N)$ to exceed $T_N$, this positive $(m-1)$-volume lifts to the section of $K_0$ at $\lambda_+(w')$, proving $\lambda_+(w')\in Z_+$. Reflecting $w_2\mapsto -w_2$ swaps $\lambda_+$ and $\lambda_-$ while preserving the row bound, yielding $\lambda_-(w')\in Z_-$.

Finally, start at approximants to $(w_*,t_*)$ above $T_3$ and apply the directed walk in $w_1$ for $\lfloor cN\rfloor$ steps with $c$ small enough to stay inside $O\times\operatorname{int} Q_\eta(t_*)$, within auxiliary margin $r_2 N$, and above $T_2$. Any limiting continuum in $S_2\cap(O\times\operatorname{int} Q_\eta(t_*))$ has nonconstant $w_1$, so at least one of its $\lambda_\pm$-images is a nondegenerate interval; yet both images lie in the null sets $Z_\pm$, a contradiction.
\end{proof}

A multivariate version of the same row transform \eqref{eq:tri}, combined with the sparse moment recovery of Lemma~\ref{lem:moments}, shows that every fibre of a fixed matching either has infinite length or meets a Lipschitz curve in positive length.

\begin{proposition}\label{prop:fibre}
Suppose $u_N$ is harmonic in $Q_N^{2m}$ and the sets $N^{-1}\{|u_N|>T_N\}$ ($T_N>0$) converge locally in $(-1,1)^{2m}$ to a relatively closed set $S$. Let $p\in S\cap(-1,1)^{2m}$ be approached by scaled points $p_N/N\to p$ with $|u_N(p_N)|>T_N e^{aN}$ for some fixed $a>0$. For any signed perfect matching, write $b\in\R^m$ for its vector of pair sums and $y\in\R^m$ for one coordinate from each pair after reflection. Then in every small closed neighbourhood of $p$ in the fibre $\{b=b(p)\}$, the intersection with $S$ either has infinite $\HH^1$ measure or meets a Lipschitz curve in positive $\HH^1$ measure.
\end{proposition}

\begin{proof}
Permute and reflect coordinates so $b_i=x_{2i-1}+x_{2i}$ and $y_i=x_{2i}$ ($1\le i\le m$). Let $p=(b_*,y_*)$, and suppose for contradiction that the compact section $K$ of $S\cap\{b=b_*\}$ inside a small closed $y$-box about $y_*$ has $\HH^1(K)<\infty$ and is purely unrectifiable. Then $K$ is totally disconnected: indeed, any nontrivial compact continuum $C\subset K$ of finite length has $\HH^1(C)>0$ (by projecting onto a nonconstant coordinate) and is a Lipschitz image of $[0,1]$. (To see the latter, take maximal $\tau$-separated nets $V_\tau\subset C$; for $\tau<\diam C$, each ball $B_{\tau/3}(v)$ meets $C$ in $\HH^1$-measure at least $\tau/3$ via $x\mapsto|x-v|$, so $|V_\tau|=O(1/\tau)$. Joining vertices within $3\tau$ yields a connected graph since $C$ is connected, and constant-speed tours of a spanning tree have bounded lengths and converge subsequentially to a Lipschitz curve covering $C$.)

Because $K$ is compact and totally disconnected, for arbitrarily small $\delta>0$ we may take an open neighbourhood $O\subset Q_\delta(y_*)$ of $y_*$ inside the $y$-box whose boundary $\partial O$ misses $K$ (thickening a sufficiently small clopen $1/j$-chain component of $y_*$ in $K$). By compactness, a band about $\partial O$ avoids $S$ throughout $|b-b_*|_\infty\le 4\eta$ for some $0<\eta<\min(\delta,1/4)$ inside $(-1,1)^{2m}$. Cut $u_N$ to zero outside $y/N\in O$ and translate $y$ by a lattice point nearest $Ny_*$. The resulting function $U$ is supported in $|y|_\infty\le W:=\lceil\delta N\rceil+2$ and satisfies $|(A-4mI)U|\le 4m T_N$ across the $2\eta$ window in $b$ for all $y\in\Z^m$.

Let $(b_N,y_N)$ be the translated approximating site with $|U(b_N,y_N)|>T_N e^{aN}$ and $b_N/N\to b_*$. Consider the $m$-variable generating polynomial
\[
 \sum_y U(b,y)\prod_{i=1}^m(-1+\zeta_i)^{y_i+W}=\sum_\alpha c_{b,\alpha}\zeta^\alpha
\]
on the index set $|b-b_N|_1+|\alpha|_1\le l:=\lfloor\eta N\rfloor$, with norm $\|c\|_*=\max 10^{-|\alpha|_1}|c_{b,\alpha}|$. In each pair $i$, the Laplacian acts via \eqref{eq:tri} on $(b_i,\alpha_i)$, so $A-4mI$ transforms into $\mathcal B-4mI$ with $\|\mathcal B\|_*\le m(1/10+1/9)<m/4$. Hence $4mI-\mathcal B$ is uniformly invertible, while the transformed error has weighted norm at most $e^{C_m W}T_N$. Consequently,
\[
 |c_{b_N,\alpha}|\le e^{C_m(W+l)}T_N \qquad (|\alpha|_1\le l).
\]
Keep the entries in row $b_N$ exceeding $T_N$, indexed by $X=y+W\mathbf{1}\in Q_N^m$ (since $\delta<1/4$) with weights $a_X=(-1)^{\sum X_i}U(b_N,y)$. Using $\sum_y U(b_N,y)(-1)^{\sum(y_i+W)}\binom{y+W}{\alpha}=(-1)^{|\alpha|_1}c_{b_N,\alpha}$ and subtracting the at most $(2W+1)^m$ small terms ($\le T_N$), the moments of $(a_X)$ through degree $l$ are bounded by $e^{C_m'(W+l)}T_N$.

Every accumulation point of $X/N$ lies in a fixed translate of $K$. Since $\HH^1(K)<\infty$, every two-coordinate projection of $K$ has zero area, so thickening by $1/N$-cells shows that every two-coordinate projection of $X$ has size $s=o(N^2)$. Likewise, every real affine line carries $L=o(N)$ points of $X$ uniformly: otherwise, passing to a limit of directions and base points for lines carrying $\ge cN$ points of $X$ would produce a compact subset of a translate of $K$ on a line with $\HH^1$-measure $\ge c>0$ (by $1/N$-separation along the line), contradicting pure unrectifiability. Applying Lemma~\ref{lem:moments} to $(a_X)$ therefore uses only $C_m(r+L)=o(N)<l$ moments and yields $|U(b_N,y_N)|\le T_N e^{C_m'(W+l)+o(N)}$. Choosing $\delta$ small compared with $a/C_m'$ before fixing $\eta$ contradicts $|U(b_N,y_N)|>T_N e^{aN}$.
\end{proof}

\section{Propagation in a thin characteristic slab}\label{sec:slab}

Sections~\ref{sec:pair} and~\ref{sec:flat-limits} locate thin tubes around affine $K$-planes in which large values (or exact supports) of a harmonic function concentrate. To convert such geometric concentration into multi-scale separation or bounded-order difference equations, we group the shifts of $A-2dI$ by their normal heights relative to the plane. That decomposition splits the equation into approximate one-dimensional relations on the paired/triple coordinates and a vector-valued planar/linear recurrence on the free axes, whose order grows with the tube thickness. We therefore begin with a vector-valued planar propagation estimate that is completely uniform in the vector dimension (\textbf{Lemma~\ref{lem:rect}}), and then prove the thin-slab dichotomy (\textbf{Proposition~\ref{prop:slab}}).

\subsection{A planar estimate independent of the vector dimension}

\begin{lemma}\label{lem:rect}
Let $M$ be an invertible linear operator on a finite-dimensional real or complex normed space, with $\|M\|,\|M^{-1}\|\le D$ in the induced operator norm. There exist constants $c,C>0$ depending only on $D$ such that if $F$ is defined on $Q_N^2$, satisfies $A_2 F=MF$ at all interior points of $Q_N^2$, and $F(0)\ne0$, then
\[
 \#\{x\in Q_N^2:\|F(x)\|>e^{-CN}\|F(0)\|\}\ge c N^2.
\]
\end{lemma}

\begin{proof}
We adapt the diagonal polynomial and narrow-rectangle argument of Buhovsky, Logunov, Malinnikova, and Sodin \cite[Section~3]{BLMS}, keeping all constants independent of the dimension and norm of the target space. In rotated coordinates $j=x_1-x_2$, $k=x_1+x_2$, the equation on either parity class $j-k\equiv\sigma\pmod 2$ takes the form $MU(j,k)=\sum_{\alpha,\beta=\pm1}U(j+\alpha,k+\beta)$.

First consider the rectangle $|j|\le L$, $0\le k\le h$ with $2\le h\le L/32$, assuming $\|U\|\le B$ on the two bottom rows ($k=0,1$) and on at least half the sites of the top row ($k=h$) in the active parity class. We claim $\|U\|\le C_0^L B$ throughout the rectangle, with $C_0=C_0(D)$. Prescribing the bottom two rows and the single leftmost site on each row $2\le k\le h$ fills each row from left to right via
\begin{equation}\label{eq:slabrecur}
 U(j,k)=M U(j-1,k-1)-U(j-2,k)-U(j-2,k-2)-U(j,k-2),
\end{equation}
which uses precisely the interior equations at $(j-1,k-1)$ for $-L+2\le j\le L$ and $2\le k\le h$. The solution $U_*$ matching $U$ on $k=0,1$ and vanishing at all leftmost sites on rows $k\ge2$ obeys $\|U_*(j,k)\|\le H_0^{j+L+k}B$ for $H_0=D+4$, since every index on the right lowers $j+L+k$. For the difference $W=U-U_*$, put $t=(j-k-\sigma)/2\in\Z$; then $W(j,k)=(-1)^t p_k(t)$ with $p_0=p_1=0$, where \eqref{eq:slabrecur} gives
\[
 p_k(t)-p_k(t-1)=M p_{k-1}(t)-p_{k-2}(t)+p_{k-2}(t+1)\qquad(k\ge2).
\]
By induction, $p_k$ is a vector polynomial of degree at most $k-2$, with the constant of summation fitting the leftmost site of row $k$. Set $n=h-2$. On $b\ge L/2$ sites of row $h$, $\|p_h(t)\|\le(1+H_0^{2L+h})B$. If $n\ge1$ (so $L\ge96$), taking every $\lfloor(b-1)/n\rfloor$-th site yields $n+1$ nodes separated by at least $L/(4n)$ in an interval of $t$-span at most $L$, so the sum of absolute Lagrange coefficients anywhere in row $h$ is at most
\[
 (4n)^n\sum_{i=0}^n\frac{1}{i!(n-i)!}=\frac{(8n)^n}{n!}\le(8e)^n.
\]
(If $n=0$, $p_2$ is constant.) Adding back $U_*$ yields $\|U\|\le B_1:=3(8e)^h H_0^{2L+h}B$ on all three rows $k=0,1,h$.

Next, for any $L\ge h\ge2$, bounds $B_1$ on rows $0,1,h$ imply $\|U\|\le J^h B_1$ on $|j|\le L-h$, where $J=2D(D+2)+1$. Induct on $h$, the case $h=2$ being immediate. For $h\ge3$, define $V(j,k)=U(j-1,k)+U(j+1,k)$ on the opposite parity class in $|j|\le L-1$, $1\le k\le h$. Then $V$ satisfies the same interior equation, with rows $1$ and $h$ bounded by $2B_1$ and row $2$ bounded by $(D+2)B_1$ via $V(j,2)=MU(j,1)-U(j-1,0)-U(j+1,0)$. By induction on height $h-1$, $\|V\|\le J^{h-1}(D+2)B_1$ on $|j|\le L-h$, $1\le k\le h$. On the interior rows $2\le k\le h-1$, $U(j,k)=M^{-1}(V(j,k-1)+V(j,k+1))$ bounds $\|U\|$ by $2D J^{h-1}(D+2)B_1\le J^h B_1$. Returning to $L\ge 32h$ and putting $a=L-h$, recurrence \eqref{eq:slabrecur} gives $\|U(j,k)\|\le J^h B_1 H_0^{j-a+k}$ for $j>a$ by induction on $j-a+k$ (as $j-2\ge a-1\ge-a$), and reflection handles $j<-a$, establishing the rectangle claim.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.70cm,y=.70cm,font=\footnotesize]
\begin{scope}[xshift=0cm]
\draw[softgrid,fill=ink!3] (-3.15,-2.7) rectangle (3.15,2.7);
\draw[ink!70,dashed] (-3.15,-2.7) rectangle (3.15,2.7);
\draw[teal,thick,fill=teal!8] (-1.20,-1.20) rectangle (1.20,1.20);
\draw[rust,thick,fill=rust!10] (-1.20,1.12) rectangle (1.20,1.72);
\draw[rust,line width=1.2pt] (-1.20,1.64)--(1.20,1.64);
\draw[ink,thin,<->] (1.36,1.20)--(1.36,1.64) node[midway,right,font=\scriptsize,align=left] {$h\le$\\[-2pt]$L/32$};
\node[text=teal] at (0,0) {$P_a(z)$};
\node[text=ink!80] at (0,-2.05) {$P_{4L}(z)$};
\node[text=rust,font=\scriptsize,align=center] at (0,2.22) {nonexceptional row\\in $[a+b,a+2b]$};
\node[text=ink] at (0,-3.35) {(a) Narrow-rectangle extension (Lemma~\ref{lem:rect})};
\end{scope}
\begin{scope}[xshift=8.6cm]
\draw[teal!40,fill=teal!6] (-2.7,-0.9)--(2.7,0.4)--(2.7,1.7)--(-2.7,0.4)--cycle;
\draw[teal,thick,dashed] (-2.7,-0.25)--(2.7,1.05);
\draw[ink,thick] (-2.7,-0.9)--(2.7,0.4) (-2.7,0.4)--(2.7,1.7);
\fill[ink] (0.4,0.45) circle (2.3pt) node[above left] {$x$};
\draw[rust,thick,->] (0.4,0.45)--(1.35,1.85) node[above right,align=left,font=\scriptsize] {$C_j^{n_j}$ ($j<i$)};
\draw[teal,thick,->] (0.4,0.45)--(-0.3,-1.30) node[below,align=center] {height $< b-w$\\(outside slab)};
\node[text=ink,font=\scriptsize] at (-1.50,1.32) {$|\nu\cdot x-b|\le w$};
\node[text=ink] at (0,-3.35) {(b) Height decomposition in a slab (Prop.~\ref{prop:slab})};
\end{scope}
\end{tikzpicture}
\caption{Left: on the diagonal lattice $(j,k)$, a sparse exceptional set leaves a top row in $[a+b,a+2b]$ at least half nonexceptional, allowing four narrow-rectangle extensions to grow $P_a(z)$ outward to $P_{2L}(z)$. Right: inside the slab $|\nu\cdot x-b|\le w$, expanding $C_i^{n_i}=(-\sum_{j\ne i}C_j)^{n_i}$ either traps $n_j$ copies of a higher group $j<i$ or pushes all shifts below the slab.}
\label{fig:slab}
\end{figure}

Let $P_L(z)$ denote the square of radius $L$ about $z$ in $(j,k)$-coordinates, and call a site \emph{exceptional} if $\|U\|>1$. Suppose $L\ge256$, the equation holds inside $P_{4L}(z)$, and $P_{4L}(z)$ contains at most $L^2/1024$ exceptional sites; we show that $\|U\|\le B$ ($B\ge1$) on $P_L(z)$ implies $\|U\|\le C_1^L B$ on $P_{2L}(z)$, where $C_1=C_0^{3072}$. Translating $z$ to $0$, put $b=\lfloor L/128\rfloor\ge2$. For any $a\in[L,2L)$, the rows $a+b\le k\le a+2b$ contain at least $(b+1)a\ge L^2/128$ sites of $|j|\le a$ in the active parity class, so some row $k_1\in[a+b,a+2b]$ has at least half its sites nonexceptional (else there would be $>L^2/512$ exceptional sites). Applying the rectangle claim with bottom rows $a-1,a$ and top row $k_1$ (height $h\le 2b+1\le L/32$, half-width $a$), then symmetrically downwards, and finally rotating $90^\circ$ to extend horizontally with half-width $a+b\le 3L$ (Figure~\ref{fig:slab}a), keeps all four rectangles inside $P_{4L}(0)$ and enlarges the square radius from $a$ to $a+b$ at cost at most $C_0^{12L}$. At most $256$ steps reach $P_{2L}(0)$ with total cost $C_1^L$.

Finally, assume $N\ge4096$ (smaller $N$ follow by reducing $c$ and taking $\{0\}$) and rescale so $\|U(0)\|=e^{CN}$ with $C=1+\log C_1$. Since $P_N(0)\subset Q_N^2$, if the exceptional set $E\subset P_N(0)$ had size $\le 10^{-6}\gamma N^2$ ($\gamma=10^{-8}$), then some $z\in P_{\lfloor N/16\rfloor}(0)$ in the parity class of $0$ would satisfy $\#(E\cap P_r(z))\le\gamma r^2$ for every integer $r\ge1$; otherwise greedy selection of violating squares in decreasing order of radius would yield disjoint squares whose triples cover the $\ge N^2/1024$ candidate centres, forcing $N^2/1024\le 49\gamma^{-1}\#E$, a contradiction. For such $z$, $P_{256}(z)$ has no exceptional site; doubling the radius until it first reaches $\ge N/16$ preserves $P_{4L}(z)\subset P_N(0)$ and $16\gamma L^2\le L^2/1024$, while the sum of radii before doubling is $<N$, reaching $0\in P_L(z)$ with $\|U(0)\|\le C_1^N$, contradicting the normalization.
\end{proof}

\subsection{Grouping the shifts by height}

\begin{proposition}\label{prop:slab}
Let $d=2m\ge4$ and $K=m+1$. There exist constants $\varepsilon,c>0$, $C>B>0$, and $L_0$ depending only on $d$ with the following properties. Let $L\ge L_0$, let $u$ be harmonic in the interior of $Q_L$, and suppose $T\ge0$, $p\in Q_{L/4}$, $U=|u(p)|>e^{CL}T$, and for some affine $K$-plane $\Pi$,
\[
 x\in Q_L,\quad \dist(x,\Pi)>\varepsilon L\quad\Longrightarrow\quad |u(x)|\le T.
\]
Then for every integer $1\le h\le L$ there exist at least $c(L/h)^K$ sites in $Q_{L/2}$, pairwise separated by at least $h$ in maximum norm, at which $|u(x)|\ge e^{-BL}U>T$.

Moreover, if $T=0$ and $\#(\supp u\cap Q_L)\le A_0 L^K$, then there exist $V\in\cV_d$ and an integer $M\ge1$ depending only on $d$ and $A_0$ such that $I_V^M u=0$ on $Q_{L/8}$ (for $L\ge L_0(d,A_0)$). Here the relative width $\varepsilon$ is independent of $A_0$.
\end{proposition}

\begin{proof}
Fix first a unit normal $\nu\in\R^d$ having at least $d-K$ distinct nonzero absolute coordinate values, and assume $|u(x)|\le T$ outside the slab $|\nu\cdot x-b|\le w$ in $Q_L$, where $0\le w\le\varepsilon_\nu L$; we will later pass to a finite cover of the Grassmannian. Decompose
\[
 A-2dI=C_1+\dots+C_s,\qquad h_1>\dots>h_s,
\]
where $C_i$ collects all terms $T^v$ of shift height $h_i=\nu\cdot v$, including $-2dI$ at height $0$. Put $\delta=\min_{i<s}(h_i-h_{i+1})$ and define inductively
\[
 b_0=0,\qquad
 n_i=1+\left\lfloor\frac{2w+(h_1-h_s+\delta)b_{i-1}}{\delta}\right\rfloor,\qquad
 b_i=b_{i-1}+n_i .
\]
Then $n=b_s\le C(d,\nu)(w+1)$. Set $H=\lfloor L/(100d)\rfloor$; decreasing $\varepsilon_\nu$ and increasing the threshold radius ensures $n\le\min\{H/4,c_0 H\}$, with $c_0$ as in Lemma~\ref{lem:planepower}.

With $K_0=4d(2d+1)$, we claim $|C_i^{n_i}u|\le K_0^{b_i}T$ on $Q_{L-b_i}$ by induction on $i$ (Figure~\ref{fig:slab}b). At any $x\in Q_{L-b_i}$ with $|\nu\cdot x+n_i h_i-b|>w$, every shifted argument in $C_i^{n_i}u(x)$ lies outside the slab and inside $Q_L$, giving the bound $(4d)^{n_i}T\le K_0^{b_i}T$. Otherwise $|\nu\cdot x+n_i h_i-b|\le w$, and harmonicity on $Q_{L-1}$ yields $C_i^{n_i}u=(-\sum_{j\ne i}C_j)^{n_i}u$. Expanding into at most $(2d+1)^{n_i}$ ordered products of $n_i$ factors: if some higher group $j<i$ occurs at least $n_j$ times, commuting $C_j^{n_j}$ to the right leaves $n_i-n_j$ shifts (staying in $Q_{L-b_{i-1}-n_j}\subset Q_{L-b_j}$) and applies the induction hypothesis, bounding the term by $(4d)^{n_i}K_0^{b_{i-1}}T$; otherwise, there are at most $b_{i-1}$ higher factors ($j<i$), and every argument has height at most
\[
 \nu\cdot x+n_i h_i+(h_1-h_s)b_{i-1}-(n_i-b_{i-1})\delta<\nu\cdot x+n_i h_i-2w\le b-w,
\]
lying outside the slab (for $i=s$ this second case is vacuous since $n_s>b_{s-1}$). Summing all ordered terms completes the induction. Raising every order to $n$ gives
\begin{equation}\label{eq:slab-powers}
 |C_i^n u|\le K_0^{2n}T\qquad\text{on }Q_{L-2n}.
\end{equation}
No group $C_i$ can consist of a single term $aT^v$ ($|a|\ge1$): applying \eqref{eq:slab-powers} at $p-nv\in Q_{L-2n}$ would give $|a|U\le K_0^{2n}T\le e^{(2\log K_0)L}T$, contradicting $U>e^{CL}T$ once $C>2\log K_0$.

After reflecting coordinates, we may assume $\nu_i\ge0$ for all $i$. Every nonzero value among $\{\nu_1,\dots,\nu_d\}$ produces a positive-height group and must occur at least twice (otherwise $C_i$ is a single term), while the zero-height group cannot reduce to $-2dI$ alone and therefore contains at least one free coordinate ($\nu_i=0$). Since there are $k\ge d-K=m-1$ distinct nonzero values in $\{\nu_i\}$, we have $2k+1\le 2m$, forcing $k=m-1$ and leaving either $m-1$ pairs and $2$ free axes, or $1$ triple, $m-2$ pairs, and $1$ free axis. Thus the height groups determine a direction $V\in\cV_d$ with free set $F$ ($|F|=f$) and complement $G$, and the operators $C_1,\dots,C_s$ are precisely the generators of $I_V$.

For each pair $i,j$ of $V$, put $v=e_i-e_j$ (after aligning signs) and use $(I+T^v)^n=T_j^{-n}(T_i+T_j)^n$. For a triple $i,j,l$, set $X=T_iT_l^{-1}$, $Y=T_jT_l^{-1}$, $g_+=1+X+Y$, $g_-=1+X^{-1}+Y^{-1}$, and observe the identity
\begin{equation}\label{eq:slab-cube}
 X^3-1=(X-1)\big((X+1)g_+-XYg_-\big),
\end{equation}
together with its counterpart exchanging $X$ and $Y$. In the $2n$-th power of \eqref{eq:slab-cube}, every term contains either $g_+^n$ or $g_-^n$, where $T_l g_+$ and $T_l^{-1}g_-$ are height operators; the remaining multiplier has shift radius at most $10n$ and absolute coefficient sum at most $18^{2n}$. Putting $v=3(e_i-e_l)$ and $3(e_j-e_l)$ for triples, we deduce for $E=e^{a_d L}T$ (with $a_d$ large depending only on $d$) that on $Q_{3L/4}$,
\begin{equation}\label{eq:slab-difference}
 |D_V^n u|\le E,\qquad |(T^v-\zeta_v I)^{r_v}u|\le E,
\end{equation}
where $(\zeta_v,r_v)=(-1,n)$ for pairs and $(1,2n)$ for triples, and the $K-f$ vectors $v$ are linearly independent, supported on $G$, and satisfy $|v|_\infty\le3$.

\smallskip\noindent\emph{Keeping the free coordinates distinct.}
Embed $Q_H^f$ in the free coordinates $F$ and set $W_j(z)=(D_V^j u)(p+z)$ ($0\le j<n$), $M=2dI+J$, where $J(x_0,\dots,x_{n-1})=(x_1,\dots,x_{n-1},0)$ in the $\ell^\infty$ vector norm. Then $\|M\|\le 2d+1$, $\|M^{-1}\|\le(2d-1)^{-1}$, and $(A_f-M)W=e$ at interior sites of $Q_H^f$, where only the last component of $e$ can be nonzero, bounded by $E$ via \eqref{eq:slab-difference}. Since $2f\le 4<7\le 2d-1$, the zero-boundary solution $\Phi$ to $(A_f-M)\Phi=e$ satisfies $\|\Phi\|_\infty\le(2d-1-2f)^{-1}E\le E$ by Neumann series, so $W^*=W-\Phi$ satisfies $(A_f-M)W^*=0$ in the interior of $Q_H^f$ and $\|W^*(0)\|\ge U-E$.

For $f=2$, Lemma~\ref{lem:rect} supplies $\ge c_d H^2$ sites $z\in Q_H^2$ with $\|W^*(z)\|\ge e^{-D_d H}\|W^*(0)\|$; for $f=1$, $W^*(j-1)=MW^*(j)-W^*(j+1)$ yields $\max(\|W^*(j-1)\|,\|W^*(j)\|)\le (2d+2)\max(\|W^*(j)\|,\|W^*(j+1)\|)$, giving the same bound on at least $\lfloor H/2\rfloor$ sites from disjoint pairs $(2k,2k+1)$ in $[0,H]$. Ensuring $E\le e^{-D_d L}U/8$ below yields $\|W(z)\|\ge e^{-D_d H}U/4$ at these $\gtrsim_d H^f$ sites. Using harmonicity inside $Q_L$,
\begin{equation}\label{eq:slab-preserve}
 W_j(z)=((A-2dI-A_G)^j u)(p+z)=((-A_G)^j u)(p+z).
\end{equation}
Picking a maximal scalar term in \eqref{eq:slab-preserve} for the largest component of $W(z)$ produces a point $q_z\in Q_{L/4+H+n}$ with $(q_z)_F=p_F+z$, $|q_z-p-z|_\infty\le n$, and $|u(q_z)|\ge e^{-b_d L}U$ for $b_d=D_d+\log(2d)+2$.

\smallskip\noindent\emph{Propagation in the other directions.}
For a sequence $g$ on $[0,H]\cap\Z$ and $1\le r\le H/2$ with $g(0)\ne0$ and $|\Delta^r g|\le e^{-6L}|g(0)|$, at least $H/2$ integers $t\in[0,H]$ satisfy $|g(t)|>e^{-4L}|g(0)|$: indeed, the interpolating polynomial $P$ of degree $<r$ at $0,\dots,r-1$ satisfies $|g(t)-P(t)|=|\sum_{s=0}^{t-r}\binom{t-s-1}{r-1}\Delta^r g(s)|\le 2^H e^{-6L}|g(0)|$, while Lagrange interpolation at any $r$ nodes in $[0,H]$ evaluates $P(0)=g(0)$ with coefficient sum at most $(2H)^{r-1}/(r-1)!\le e^{2H}$, ruling out $r$ small values since $H\le L/(100d)$.

Take $B=b_d+4d+1$ and $C>a_d+B+8+2\log K_0$, so $E\le e^{-(B+8)L}U$. From each $q_z$, apply this one-dimensional estimate successively along the $K-f$ directions $v$ of \eqref{eq:slab-difference} to $g(t)=\zeta_v^{-t}u(q+tv)$ ($0\le t\le H$), losing at most $e^{4L}$ per step and staying inside $Q_{L/2}$. Since the $K-f$ vectors $v$ are linearly independent on $G$ and $(q_z)_F=p_F+z$, this produces $\gtrsim_d L^K$ distinct sites $q_z+\sum_v t_v v\in Q_{L/2}$ above $e^{-BL}U$. Every box of radius $h$ meets at most $(2h+1)^f$ choices of $z$, and for each $z$, projecting onto $K-f$ coordinates where the matrix of vectors $v$ is invertible shows that at most $(2h+1)^{K-f}$ points lie in the box. A maximal $h$-separated subset therefore has cardinality $\ge c(L/h)^K$.

\smallskip\noindent\emph{Exact supports and fixed order.}
Suppose now $T=0$ and $\#(\supp u\cap Q_L)\le A_0 L^K$. If $u\equiv0$ on $Q_{L/4}$, then $I_V^M u=0$ on $Q_{L/8}$ holds trivially for any $V\in\cV_d$ and $M\le L/8$. Otherwise, for each $q\in\supp u\cap Q_{L/4}$, \eqref{eq:slab-difference} with $E=0$ implies that $u|_{q+Q_H^f}$ satisfies $(A_f-2dI)^n u=0$ on $q+Q_{H-n}^f$. When $f=2$, Lemma~\ref{lem:planepower} gives $\gtrsim H^2$ nonzero sites in $q+Q_H^f$; when $f=1$, extending constantly in an extra coordinate solves $(A_2-(2d+2)I)^n\widetilde u=0$, and Lemma~\ref{lem:planepower} followed by division by $2H+1$ yields $\gtrsim H$ nonzero sites in $q+Q_H^1$. Propagating along the $K-f$ independent directions $v$ with zero error (each nonzero polynomial of degree $<r_v\le H/2$ has at least $H/2$ nonzero values on $[0,H]$) creates $\gtrsim_d L^K$ nonzero sites inside $(q+V)\cap Q_{L/2}$. Since distinct parallel translates of $V$ are disjoint, at most $C_d A_0$ translates carry support in $Q_{L/4}$.

Let $b_1',\dots,b_t'$ ($1\le t\le C_d A_0$) be the distinct constant values of $\nu\cdot x$ on those translates. For $s'>0$, define $u_{s'}(x)=(s')^{-\nu\cdot x}u(x)$ and $P(s')=\sum_{i=1}^s (s')^{h_i}C_i$, so $P(s')u_{s'}=0$ on $Q_{L-1}$. For any $t$ distinct positive parameters $s_1',\dots,s_t'$, the exponential matrix $((s_j')^{-b_i'})_{i,j=1}^t$ is nonsingular (by Rolle's theorem on $\sum c_i e^{-b_i'\tau}$), so $u$ is a linear combination of $u_{s_1'},\dots,u_{s_t'}$ on $Q_{L/4}$. By commutation, $\prod_{j=1}^t P(s_j')u=0$ on $Q_{L/4-t}$. Inverting the $s\times s$ matrix $((s_j')^{h_i})$ over $t$ pairwise disjoint $s$-tuples of positive parameters expresses every product $C_{i_1}\cdots C_{i_t}$ as a linear combination of such commuting products, killing $u$ on $Q_{L/4-t}$. Setting $M=\max\{1,\lceil C_d A_0\rceil\}$ and taking $L\ge 8M$ gives $I_V^M u=0$ on $Q_{L/8}$.

\smallskip\noindent\emph{Uniformity in the Grassmannian.}
For any $K$-dimensional subspace $W\subset\R^d$, pick a unit normal $\nu\in W^\perp$ avoiding every relation $\nu_i=0$ or $\nu_i=\pm\nu_j$ not holding identically on $W^\perp$; then each vector of $W^\perp$ is determined by one value per nonzero absolute coordinate class of $\nu$, forcing at least $d-K$ such classes. For any affine $K$-plane $\Pi=p_0+W'$ ($p_0\perp W'$) and $x\in Q_L$ with orthogonal projection $x'\in\Pi$, we have $x'-p_0=P_{W'}(x)$ and $P_W\nu=0$, whence
\[
 |\nu\cdot(x-p_0)|\le|\nu\cdot(P_{W'}-P_W)(x'-p_0)|+\dist(x,\Pi)\le\sqrt{d}L\|P_{W'}-P_W\|+\dist(x,\Pi).
\]
Covering the compact Grassmannian $G(K,d)$ by finitely many neighbourhoods $\|P_{W'}-P_W\|<\varepsilon_\nu/(2\sqrt{d})$ yields uniform constants $\varepsilon=\min\varepsilon_\nu/2$ and $L_0$, with $\varepsilon$ independent of $A_0$.
\end{proof}

\section{Iterated tangents and flat limits}\label{sec:flat-limits}

Throughout Sections~\ref{sec:flat-limits} and~\ref{sec:separation}, let $d=2m\ge4$ and $K=m+1$. Proposition~\ref{prop:matching} delivers an $m$-dimensional projection of positive volume, one dimension short of $K$, while Proposition~\ref{prop:fibre} yields curves inside individual fibres without aligning their directions. Passing to iterated tangent limits converts those fibre curves into global translation symmetries, provided we switch coordinate matchings whenever the kernel of the current matching captures a translation direction already obtained.

\subsection{Two levels and their tangents}
Let $S$ be nonempty and relatively closed in an open set $\Omega\subset\R^d$. Say that $S$ has the \emph{two-level approximation property} in $\Omega$ if there exist scales $n_i\to\infty$ (real values allowed), functions $v_i$ harmonic at every lattice point of $n_i L$ (with all its lattice neighbours in the domain) for each compact $L\subset\Omega$ and all sufficiently large $i$, and thresholds $0<t_i<T_i$ with $n_i^{-1}\log(T_i/t_i)\to\infty$, such that the rescaled level sets
\[
 E_i^- = n_i^{-1}\{x:|v_i(x)|>t_i\},\qquad
 E_i^+ = n_i^{-1}\{x:|v_i(x)|>T_i\}
\]
both converge locally to $S$ in $\Omega$: for every compact $L\subset\Omega$,
\begin{equation}\label{eq:geo-limits}
 \sup_{z\in E_i^-\cap L}\dist(z,S)+\sup_{z\in S\cap L}\dist(z,E_i^+) \longrightarrow 0,
\end{equation}
where an empty supremum is zero. This convention permits points near $\partial L$ to be approximated from slightly outside $L$. We use the same notion of local convergence for general relatively closed sets, with a single approximating set in place of $E_i^\pm$.

At $p\in S$, a \emph{tangent} of $S$ is any local limit $F$ in $\R^d$ of $(S-p)/r_j$ along a sequence $r_j\downarrow0$ (such limits always exist subsequentially by compactness of distance functions on bounded sets). Every tangent inherits the two-level approximation property on $\R^d$: passing to a subsequence with $Q_{(j+2)r_j}(p)\Subset\Omega$, choose for each $j$ an index $i=i(j)$ large enough that $v_i$ is harmonic on $n_i Q_{(j+2)r_j}(p)$, the error in \eqref{eq:geo-limits} on $Q_{(j+1)r_j}(p)$ is $<r_j/j$, and $n_i r_j>j^2$, $\log(T_i/t_i)>j n_i r_j$. Translating $v_i$ by a lattice point nearest $n_i p$ (rounding error $O_d((n_i r_j)^{-1})$) and rescaling by $n_i r_j$ provides the required approximating sequence for $F$.

By a \emph{signed matching} we mean a linear map $P:\R^{2m}\to\R^m$ whose rows are sums of pairs of signed coordinates, using each coordinate exactly once; write $|\cdot|_m$ for $m$-dimensional Lebesgue measure. Applying Propositions~\ref{prop:matching} and~\ref{prop:fibre} to a Hausdorff limit $J$ of $L_i^{-1}\{y\in Q_{L_i}^d:|v_i(a_i+y)|>t_i\}$ ($L_i=\lfloor r n_i\rfloor$, $a_i/n_i\in E_i^+$, $a_i/n_i\to p$) gives two local properties valid in every neighbourhood of every $p\in S$:
\begin{enumerate}
\item[(a)] Some signed matching sends the part of $S$ in the neighbourhood to a set of positive $m$-dimensional Lebesgue measure.
\item[(b)] For \emph{every} signed matching $D$, if the fibre slice $S\cap D^{-1}(Dp)$ inside the neighbourhood has finite $\HH^1$ measure, then it meets a Lipschitz curve in positive $\HH^1$ measure.
\end{enumerate}
Because permutations, reflections, and matching coordinates preserve both statements, properties (a) and (b) hold afresh on every iterated tangent. (Positive projected measure alone need not survive set convergence, which is why the harmonic approximation property must be carried through the tangent extraction.)

\subsection{A lower mass bound suffices}
The next proposition extracts an arbitrarily thin characteristic slab around an affine $K$-plane from the two-level approximation property and a lower mass bound.

\begin{proposition}\label{prop:flatlimit}
Let $d=2m\ge4$ and $K=m+1$. Suppose $S\subset\Omega$ has the two-level approximation property in an open set $\Omega\subset\R^d$, and let $\mu$ be a locally finite Borel measure on $\Omega$ (possibly charging points outside $S$) satisfying
\begin{equation}\label{eq:geo-mass}
 \mu(Q_r(p))\ge c r^K \qquad (p\in S,\ 0<r<r_0)
\end{equation}
locally uniformly on compact subsets of $\Omega$ (with $Q_r(p)\subset\Omega$). Then some finite succession of iterated tangents of $S$ is a single linear $K$-plane. In particular, for every $\tau>0$ there exist $p\in S$, $Q_r(p)\Subset\Omega$, and an affine $K$-plane $\Pi$ such that
\begin{equation}\label{eq:geo-flat}
 \sup_{x\in S\cap Q_r(p)}\dist(x,\Pi)\le \tau r .
\end{equation}
\end{proposition}

\begin{proof}
We preserve the measure details carefully because in Theorem~\ref{thm:power} the measure $\mu$ will count points of an auxiliary function rather than the function yielding the tangent.

\smallskip\noindent\emph{Density and slicing.}
On any compact $K_1\Subset U\Subset\Omega$, covering $S\cap K_1$ by arbitrarily small boxes centred on $S$ and extracting a Vitali disjoint subfamily whose $5$-fold enlargements cover $S\cap K_1$ shows via \eqref{eq:geo-mass} that $\HH^K$ is locally finite on $S$. Moreover, for any Borel set $G\subset\Omega$, applying the same $5$-fold Vitali covering to $\nu=\mu|_{\Omega\setminus G}$ inside open neighbourhoods of $G\cap K_1$ of arbitrarily small $\nu$-mass yields $\HH^K(\{p\in G\cap K_1:\limsup_{r\downarrow0} r^{-K}\nu(Q_r(p))>a\})=0$ for every $a>0$, and similarly $\limsup_{r\downarrow0}r^{-K}\mu(Q_r(p))<\infty$ $\HH^K$-a.e.\ on $S$. Thus
\begin{equation}\label{eq:geo-density}
 \mu(Q_r(p)\setminus G)=o(r^K) \qquad\text{at }\HH^K\text{-almost every }p\in G .
\end{equation}

For any signed matching $D:\R^{2m}\to\R^m$ and any set $E$ with $\HH^K(E)<\infty$, covering $E$ by balls $B_{ij}$ of diameters $s_{ij}\le 1/i$ with $\sum_j s_{ij}^K\le C_d(\HH^K(E)+1/i)$ gives $|D(B_{ij})|_m\le C_m s_{ij}^m$, so Fatou's lemma applied to $\sum_j s_{ij}\mathbf{1}_{D(B_{ij})}(b)$ yields
\[
 \int_{\R^m}\HH^1(E\cap D^{-1}(b))\,db\le C_d\HH^K(E).
\]
In particular, $\HH^1(E\cap D^{-1}(b))<\infty$ for almost every $b\in\R^m$ (and $=0$ a.e.\ if $\HH^K(E)=0$). By a countable compact exhaustion of $\Omega$, the slice $S\cap D^{-1}(b)$ has locally finite length for almost every $b\in\R^m$.

\smallskip\noindent\emph{Exchange of two pairs.}
Suppose $S$ is already translation-invariant along a linear subspace $V\subset\R^d$ of dimension $s\le m$: either $V=\{0\}$ at the start, or $\Omega=\R^d$ and $S+V=S$ at all subsequent tangent steps. We claim that there exists a signed matching $D$ with $|D(S)|_m>0$ that is injective on $V$.

By property (a), pick a signed matching $P$ with $|P(S)|_m>0$. Every nonempty fibre of $S$ under $P$ contains a translate of $V\cap\ker P$. Because almost every fibre has locally finite length, $\dim(V\cap\ker P)\le 1$. If $\dim(V\cap\ker P)=0$, set $D=P$. Otherwise $V\cap\ker P=\R w$ for some $w\ne0$. Write the rows of $P$ as $P_k=z_{k1}+z_{k2}$ in signed coordinates, and pick an index $i$ with $z_{i1}(w)=-z_{i2}(w)=a\ne0$. Since $\dim(PV)=s-1<m$ and $m\ge2$, the vectors $e_i\pm e_j$ ($j\ne i$) span $\R^m$, so there exist $j\ne i$ and $\delta\in\{-1,1\}$ with $e_i-\delta e_j\notin PV$. Let $H:\R^m\to\R^{m-1}$ retain all coordinates $k\notin\{i,j\}$ and replace $(b_i,b_j)$ by $b_i+\delta b_j$; then $\ker H=\R(e_i-\delta e_j)$ and $V\cap\ker(HP)=\R w$. Since $(z_{i1}+\delta z_{j1})(w)+(z_{i1}+\delta z_{j2})(w)=2a+\delta P_j(w)=2a\ne0$, at least one of $L=z_{i1}+\delta z_{j\alpha}$ ($\alpha\in\{1,2\}$) satisfies $L(w)\ne0$. Replace rows $P_i,P_j$ by $L$ and $L'=z_{i2}+\delta z_{j,3-\alpha}$ (Figure~\ref{fig:geo-exchange}). Since $L+L'=P_i+\delta P_j$, the new matching $D$ is row-equivalent to $(HP,L)$ and is injective on $V$. Moreover, choosing compact $E\subset S$ with $|P(E)|_m>0$, Fubini's theorem gives $|HP(E)|_{m-1}>0$; since $E+[-1,1]w\subset S$, over each base point in $HP(E)$ the $L$-coordinate sweeps out an interval of length $2|L(w)|>0$, so Fubini's theorem yields $|D(S)|_m>0$.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
  \draw[ink,line width=1pt] (-2,1)--(2,1) (-2,-1)--(2,-1);
  \draw[teal,line width=1.1pt,dashed] (-2,1)--(-2,-1) (2,1)--(2,-1);
  \foreach \x/\y in {-2/1,2/1,-2/-1,2/-1}
    \fill[ink] (\x,\y) circle (2.2pt);
  \node[above,text=ink] at (-2,1.07) {$z_{i1}$};
  \node[above,text=ink] at (2,1.07) {$z_{i2}$};
  \node[below,text=ink] at (-2,-1.07) {$\delta z_{j\alpha}$};
  \node[below,text=ink] at (2,-1.07) {$\delta z_{j,3-\alpha}$};
  \node[below,text=ink] at (0,.94) {$P_i(w)=0$};
  \node[above,text=ink] at (0,-.94) {$\delta P_j(w)=0$};
  \node[left,text=teal] at (-2.1,0) {$L(w)\ne0$};
  \node[right,text=teal] at (2.1,0) {$L'(w)=-L(w)$};
  \begin{scope}[xshift=5.6cm]
    \draw[ink!60,->] (0,-.9)--(3.2,-.9) node[right,text=ink] {$HP(E)$};
    \draw[ink!60,->] (0,-.9)--(0,1.2) node[above,text=ink] {$L$};
    \draw[teal,very thick] (.6,-.2)--(2.5,.3);
    \foreach \x/\y in {.8/-.14,1.3/0,1.9/.16,2.3/.26}
      \draw[rust,thick] (\x,\y-.45)--(\x,\y+.45);
    \node[rust,right,align=left,font=\footnotesize] at (2.55,.2) {interval of\\length $2|L(w)|$};
  \end{scope}
\end{tikzpicture}
\caption{Left: each edge sums its two labels; replacing the horizontal pairs $P_i,P_j$ (vanishing on $w$) by the dashed pairs $L,L'$ preserves $P_i+\delta P_j$ while making $L(w)\ne0$. Right: translating $E$ along $[-1,1]w$ sweeps an interval in the $L$-coordinate over the $(m-1)$-dimensional base $HP(E)$.}
\label{fig:geo-exchange}
\end{figure}

\smallskip\noindent\emph{A direction on a positive-measure set.}
For $j\ge1$, choose a finite $(1/j)$-net $\mathcal D_j$ in the Euclidean unit sphere of $\ker D$, and for $q\in\mathcal D_j$ and integer $n\ge1$ put
\[
 G(q,j,n)=\{x\in S:\dist(x+tq,S)\le 2|t|/j\ \text{for all }|t|\le 1/n\},\quad
 G_*=\bigcap_{j\ge1}\ \bigcup_{q\in\mathcal D_j,\,n\ge1} G(q,j,n).
\]
Each $G(q,j,n)$ is relatively closed in $S$, so $G_*$ is Borel. We claim $\HH^K(G_*)>0$.

Because $|D(S)|_m>0$, almost every $b\in D(S)$ has a fibre $S\cap D^{-1}(b)$ of locally finite length. By property (b), for every such $b$ this fibre meets a Lipschitz curve $\gamma:I\to\R^d$ on a compact interval $I$ in a set $\gamma(B)$ of positive $\HH^1$ measure, where $B=\{s\in I:\gamma(s)\in S,\ D\gamma(s)=b\}$. Lipschitz maps send null sets to $\HH^1$-null sets, and $\HH^1(\{\gamma(s):s\in\operatorname{int}I,\ \gamma'(s)=0\})=0$ (cover this set by $5$-fold enlargements of intervals where the oscillation is $\le\varepsilon$ times the length via Vitali's covering theorem and let $\varepsilon\downarrow0$). Hence $\gamma(B')$ has positive $\HH^1$ measure, where $B'$ consists of interior Lebesgue density points $s$ of $B$ at which $\gamma$ is differentiable with $h=\gamma'(s)\ne0$. At every $s\in B'$, density yields $s_u\in B$ with $s_u=s+u+o(|u|)$ as $u\to0$, so $D\gamma(s_u)=b$ forces $Dh=0$ and $\dist(\gamma(s)+th/|h|,S)=o(|t|)$. Approximating $h/|h|$ in each net $\mathcal D_j$ places $\gamma(s)\in G_*$. Thus $G_*$ meets a positive-measure family of fibres in positive $\HH^1$ length, which by the slicing inequality forces $\HH^K(G_*)>0$ without requiring any measurable selection of curves.

\smallskip\noindent\emph{Translation of the entire tangent.}
Choose $p\in G_*$ at which $\limsup_{r\downarrow0}r^{-K}\mu(Q_r(p))<\infty$ and \eqref{eq:geo-density} holds for every one of the countably many sets $G(q,j,n)$ containing $p$. For each $j\ge1$ pick $G_j=G(q_j,j,\ell_j)$ containing $p$, and pass to a subsequence in $j$ so that $q_j\to v$ in the unit sphere of $\ker D$. For each fixed $j$ and $R<\infty$,
\begin{equation}\label{eq:geo-all}
 \sup_{x\in S\cap Q_{R\rho}(p)}\dist(x,G_j)=o(\rho)\qquad(\rho\downarrow0),
\end{equation}
since otherwise a box of radius comparable to $\rho$ centred at a violating point would miss $G_j$ while carrying $\gtrsim\rho^K$ mass of $\mu$ by \eqref{eq:geo-mass}, contradicting \eqref{eq:geo-density}.

Take a tangent $F=\lim_i(S-p)/\rho_i$ ($\rho_i\downarrow0$). Given $x\in F$, $t\in\R$, and fixed $j$, \eqref{eq:geo-all} supplies $x_i\in G_j$ with $(x_i-p)/\rho_i\to x$. For $i$ large enough that $|t|\rho_i\le 1/\ell_j$, the definition of $G_j$ gives $\dist((x_i-p)/\rho_i+tq_j,(S-p)/\rho_i)\le 2|t|/j$. Letting $i\to\infty$ and then $j\to\infty$ gives $x+tv\in F$. Old translations $V$ persist under translation and rescaling since $V$ is a linear subspace, and $v\in\ker D\setminus V$ by injectivity of $D$ on $V$, so $F+(V+\R v)=F$ with $\dim(V+\R v)=\dim V+1$. Furthermore, the measures $\mu_i=\rho_i^{-K}\mu(p+\rho_i\,\cdot)$ have uniformly bounded mass on compact sets by finite upper $K$-density at $p$ and converge locally weakly along a subsequence to a locally finite measure $\widetilde\mu$ on $\R^d$; for any $y_i\in(S-p)/\rho_i$ tending to $y\in F$ and $r>0$, eventually $Q_{r/2}(y_i)\subset Q_r(y)$, so Portmanteau's inequality for closed boxes gives $\widetilde\mu(Q_r(y))\ge c(r/2)^K$.

\smallskip\noindent\emph{Iteration.}
Starting from $V=\{0\}$, iterate $K$ times until a tangent $F_K$ satisfies $F_K+V_K=F_K$ with $\dim V_K=K$. Because $\HH^K$ is locally finite on $F_K$ (by the limiting lower mass bound) and each distinct parallel translate $x+V_K$ meeting $B_R(0)$ contributes a disjoint unit $K$-disk inside $B_{R+1}(0)$, only finitely many parallel translates of $V_K$ meet any bounded ball. Taking one further tangent of $F_K$ at $0\in F_K$ therefore yields the single linear $K$-plane $V_K$. Finally, if \eqref{eq:geo-flat} failed for some $\tau>0$, it would fail on every tangent with $\tau/4$ in place of $\tau$ (a tube of width $\tau r/4$ on $Q_r(y)$ pulls back to width $<\tau r/2$ on approximating boxes $Q_{r/2}(y_i)$), contradicting \eqref{eq:geo-flat} on the final single $K$-plane.
\end{proof}

\section{Scale-uniform separation and exact-support annihilation}\label{sec:separation}

Combining Propositions~\ref{prop:slab} and~\ref{prop:flatlimit}, we now establish the two local engines in even dimension $d=2m\ge4$: multi-scale separation of large values (\textbf{Theorem~\ref{thm:packing}}) and uniform-order product-ideal annihilation on exact sparse supports (\textbf{Theorem~\ref{thm:power}}). As an immediate consequence of Theorem~\ref{thm:packing} via free-axis lifting, we close the quantitative minimal-support exponent gap for harmonic functions in all dimensions $d\ge3$ (\textbf{Corollary~\ref{cor:wang-gap}}).

For a finite set $E\subset\Z^d$ and an integer $h\ge1$, let $\cP_h(E)$ denote the maximum cardinality of a subset of $E$ whose distinct elements are separated by at least $h$ in the maximum norm $|\cdot|_\infty$.

\begin{theorem}[Separated large values]\label{thm:packing}
Let $d=2m\ge4$ and $K=m+1$. There exist constants $c,C>0$ depending only on $d$ such that, whenever $N\ge1$ is an integer, $u:Q_N\to\C$ is harmonic at all interior points of $Q_N$, and $u(0)\ne0$, one has
\[
 \cP_h\{x\in Q_N:|u(x)|>e^{-CN}|u(0)|\}\ge c(N/h)^K
\]
for every integer $1\le h\le N$.
\end{theorem}

\begin{proof}
Suppose the theorem fails. For $\delta_j=1/j$ and $C_j=j$, let $N_j\ge1$ be the \emph{least} integer radius at which the bound fails with constants $(\delta_j,C_j)$ for some admissible spacing $h_j\in[1,N_j]$ and harmonic function $u_j$ on $Q_{N_j}$ normalized by $|u_j(0)|=e^{jN_j}$. Put $E_j(\alpha)=\{x\in Q_{N_j}:|u_j(x)|>e^{\alpha j N_j}\}$. Because $0\in E_j(0)$, we have $1\le \cP_{h_j}(E_j(0))<\delta_j(N_j/h_j)^K$, so $N_j\to\infty$ and $h_j/N_j\to0$. Moreover, if $q\in E_j(\alpha)$ ($0<\alpha<1$), $h_j\le l<\alpha N_j$ is an integer, and $Q_l(q)\subset Q_{N_j}$, minimality of $N_j$ applied to $u_j(q+\cdot)$ on $Q_l$ yields
\begin{equation}\label{eq:geo-minimal}
 \cP_{h_j}(E_j(0)\cap Q_l(q))\ge \delta_j(l/h_j)^K ,
\end{equation}
since $e^{-jl}|u_j(q)|>e^{(\alpha N_j-l)j}>1$.

Choose an $h_j$-separated subset $\Gamma_j\subset E_j(0)$ maximal by inclusion. The measures
\[
 \mu_j=\delta_j^{-1}(h_j/N_j)^K\sum_{x\in\Gamma_j}\delta_{x/N_j}
\]
have total mass $<1$. Passing to a diagonal subsequence, $\mu_j$ converges weakly on $Q_1$ to a finite Borel measure $\mu$, and for every rational $\alpha\in(1/3,2/3)$ the compact sets $N_j^{-1}E_j(\alpha)$ converge in Hausdorff distance to compact sets $S_\alpha\subset Q_1$ containing $0$ and decreasing with $\alpha$. For any $p\in S_\alpha\cap\Omega$, $\Omega=(-1/2,1/2)^d$, and $0<r<\min(1/8,\dist_\infty(p,\partial\Omega)/2)$, choose $q_j\in E_j(\alpha)$ with $q_j/N_j\to p$ and apply \eqref{eq:geo-minimal} with $l=\lfloor rN_j/4\rfloor$. By maximality of $\Gamma_j$, every point counted in \eqref{eq:geo-minimal} lies within $h_j-1$ in $|\cdot|_\infty$ of some centre $x\in\Gamma_j$, and by volume comparison each $Q_{h_j-1}(x)$ holds at most $3^d$ points of an $h_j$-separated set. For large $j$, all contributing centres lie in $N_j Q_r(p)$, so $\mu_j(Q_r(p))\ge 3^{-d}(l/N_j)^K$. Passing to the weak limit on the closed box $Q_r(p)$ gives
\begin{equation}\label{eq:geo-packing-mass}
 \mu(Q_r(p))\ge c_d r^K.
\end{equation}

For each point $q$ in a countable dense subset $\mathbb{Q}^d\cap Q_1$, the monotone function $\alpha\mapsto\dist(q,S_\alpha)$ on $\mathbb{Q}\cap(1/3,2/3)$ has at most countably many jumps. Choosing $\alpha_0\in(1/3,2/3)$ avoiding all jumps for every $q\in\mathbb{Q}^d\cap Q_1$ forces $\sup_{\alpha<\alpha_0}\dist(q,S_\alpha)=\inf_{\alpha>\alpha_0}\dist(q,S_\alpha)$ on $\mathbb{Q}^d\cap Q_1$ and hence on $Q_1$, so by nested compactness $S_0^*:=\bigcap_{\alpha<\alpha_0}S_\alpha=\overline{\bigcup_{\alpha>\alpha_0}S_\alpha}$ with Hausdorff convergence from both sides. Take rationals $\alpha_i^\pm\to\alpha_0$ from above and below, and choose increasing $j_i$ so that $N_{j_i}^{-1}E_{j_i}(\alpha_i^\pm)$ lies within Hausdorff distance $1/i$ of $S_{\alpha_i^\pm}$ and $j_i(\alpha_i^+-\alpha_i^-)\ge i$. Then $S=S_0^*\cap\Omega$ has the two-level approximation property with $n_i=N_{j_i}$, $T_i=e^{\alpha_i^+ j_i n_i}$, $t_i=e^{\alpha_i^- j_i n_i}$, and $v_i=u_{j_i}$, while \eqref{eq:geo-packing-mass} holds on $S$ by inclusion in every lower limit $S_{\alpha_i^-}$.

Proposition~\ref{prop:flatlimit} now yields $p\in S$, $Q_r(p)\Subset\Omega$, and an affine $K$-plane $\Pi$ satisfying \eqref{eq:geo-flat} with $\tau<\varepsilon/10$, where $\varepsilon$ is the relative width in Proposition~\ref{prop:slab}. Pick lattice points $a_i$ with $|v_i(a_i)|>T_i$ and $a_i/n_i\to p$, and put $L_i=\lfloor r n_i/2\rfloor$. By \eqref{eq:geo-limits} on $Q_{3r/4}(p)\Subset\Omega$, every point $x\in Q_{L_i}(a_i)$ with $|v_i(x)|>t_i$ satisfies $\dist(x,n_i\Pi)\le(\tau r+o(1))n_i<\varepsilon L_i$ for large $i$. Since $L_i^{-1}\log(T_i/t_i)\ge 2r^{-1}i\to\infty$ and $h_{j_i}=o(L_i)$, Proposition~\ref{prop:slab} supplies at least $c_d(L_i/h_{j_i})^K$ points of $E_{j_i}(0)$ separated by $h_{j_i}$, contradicting the failing bound because $L_i/n_i\to r/2>0$ and $\delta_{j_i}\to0$.
\end{proof}

\begin{corollary}\label{cor:wang-gap}
Theorem~\ref{thm:packing} holds verbatim in every dimension $d\ge3$ with $K=\lfloor d/2\rfloor+1$. In particular, for every $d\ge3$, the minimal support size $m_d(N)$ among nonzero harmonic functions on $\Z^d$ with $u(0)\ne0$ (and even functions harmonic only in the interior of $Q_N^d$) satisfies $m_d(N)\asymp_d N^{\lfloor d/2\rfloor+1}$, resolving \cite[Conjecture~1.4]{Wang}.
\end{corollary}
\begin{proof}
For odd $d=2m-1\ge3$ ($K=m$), extend $u$ to $Q_N^{2m}$ by $\widetilde u(x,t)=u(x)$, which is harmonic in the interior with $\widetilde u(0,0)=u(0)\ne0$. Theorem~\ref{thm:packing} in dimension $2m$ yields an $h$-separated subset $\widetilde\Gamma\subset Q_N^{2m}$ of size $\ge c(N/h)^{m+1}$ where $|\widetilde u|>e^{-CN}|u(0)|$. Let $\Gamma$ be a maximal $h$-separated subset of $E=\{x\in Q_N^d:|u(x)|>e^{-CN}|u(0)|\}$. Every $(x,t)\in\widetilde\Gamma$ has $x\in Q_{h-1}^d(y)$ for some $y\in\Gamma$. Partitioning $[-N,N]$ into $\le 3N/h$ integer intervals of length $\le h-1$, each cylinder $Q_{h-1}^d(y)\times I$ contains at most $2^d$ points of $\widetilde\Gamma$ (since $|t_1-t_2|<h$ forces $|x_1-x_2|_\infty\ge h$). Hence $|\Gamma|\ge(c/(3\cdot 2^d))(N/h)^m$. At $h=1$, this gives $\#(\supp u\cap Q_N^d)\ge c_d N^K$, matching \eqref{eq:sharp-pair}.
\end{proof}

We now prove the exact-support counterpart of Theorem~\ref{thm:packing}: a uniform power of the product ideal $\mathcal J$ annihilates every locally sparse harmonic function in even dimension.

\begin{theorem}[Uniform annihilator on exact supports]\label{thm:power}
Let $d=2m\ge4$ and $K=m+1$. For each $A_0<\infty$, there exist integers $M\ge1$ and $R_0\ge1$ depending only on $A_0$ and $d$ with the following property. Whenever $R\ge R_0$ is an integer, $u:Q_{30R}\to\C$ is harmonic at all interior points of $Q_{30R}$, and $\#(\supp u\cap Q_{30R})\le A_0 R^K$, one has
\[
 \mathcal J^M u=0\quad\text{on }Q_{10R},\qquad \mathcal J=\prod_{V\in\cV_d} I_V,
\]
meaning that every product choosing $M$ generators from each $I_V$ (with repetitions allowed) vanishes identically on $Q_{10R}$.
\end{theorem}

\begin{proof}
Because all generators $C_{V,B,\pm}$ and $D_V$ commute, any product choosing $M$ generators per direction rearranges into $M$ \emph{blocks}, where each block is a product selecting one generator from each $I_V$ ($V\in\cV_d$). There are finitely many possible blocks, all with translation radius at most $r_{\mathrm{blk}}=O_d(1)$. If the theorem fails for some $A_0$, then for every $j\ge1$ there exist an integer $R_j$ (with $R_j/j\to\infty$) and an admissible $u_j$ for which some sequence of $j$ blocks is nonzero at some $p_j\in Q_{10R_j}$. Pass to a subsequence along which $p_j/R_j\to p_*$ and, by diagonal extraction, every initial string of $a$ blocks eventually stabilizes. Denote by $u_{a,j}$ the result of applying the first $a$ stabilized blocks to $u_j$ ($u_{0,j}=u_j$).

For fixed $a$, $u_{a,j}$ is harmonic on $Q_{20R_j}$ for all large $j$ and satisfies $\#(\supp u_{a,j}\cap Q_{20R_j})\le C_a R_j^K$. Passing to a diagonal subsequence, the rescaled supports $R_j^{-1}(\supp u_{a,j}\cap Q_{20R_j})$ converge locally in $\Omega=(-20,20)^d$ to relatively closed sets $S_a$. Because each block has bounded radius, $S_0\supset S_1\supset S_2\supset\cdots$; moreover, nonvanishing of the $j$-th product at $p_j$ forces a nonzero point of $u_{a,j}$ within $O_d(j)=o(R_j)$ of $p_j$, so $p_*\in D:=\bigcap_{a\ge0} S_a$.

The set $D$ has the two-level approximation property in $\Omega$: since $S_a\downarrow D$ locally by compactness, choosing $j=j(a)$ so that $R_{j(a)}^{-1}\supp u_{a,j(a)}$ lies within Hausdorff distance $1/a$ of $S_a$ on $[-20+1/a,20-1/a]^d$, putting $n_a=R_{j(a)}$, $T_a=\frac{1}{2}\min\{|u_{a,j(a)}(x)|>0:x\in Q_{20n_a}\}$, and $t_a=T_a e^{-n_a^2}$ ensures that both level sets equal the support. To obtain the measure $\mu$ for Proposition~\ref{prop:flatlimit}, count only the original functions $u_j$ by taking a weak limit of $\mu_j=R_j^{-K}\sum_{x\in Q_{30R_j},\,u_j(x)\ne0}\delta_{x/R_j}$ (of mass $\le A_0$). For every $p\in S_0\cap\Omega$ and $0<r<\min(1,(20-|p|_\infty)/2)$, picking $q_j\in\supp u_j$ with $q_j/R_j\to p$ and applying Theorem~\ref{thm:packing} to $u_j$ at spacing $h=1$ on $Q_{\lfloor rR_j/2\rfloor}(q_j)$ yields $\mu(Q_r(p))\ge c_d r^K$, which holds in particular for $p\in D$.

Apply Proposition~\ref{prop:flatlimit} to $D$ in $\Omega$ with $\tau<\varepsilon/20$, where $\varepsilon$ is the relative width in the exact-support part of Proposition~\ref{prop:slab}, obtaining $p\in D$, $Q_r(p)\Subset\Omega$, and an affine $K$-plane $\Pi$ with $\sup_{x\in D\cap Q_r(p)}\dist(x,\Pi)\le\tau r$. By nested compactness of $S_a\cap Q_{3r/4}(p)$, some \emph{fixed} $a$ satisfies $S_a\cap Q_{3r/4}(p)\subset\{x:\dist(x,\Pi)\le 2\tau r\}$. Picking $q_j\in\supp u_{a,j}$ with $q_j/R_j\to p$ and putting $L_j=\lfloor r R_j/2\rfloor$, for all large $j$ the support of $u_{a,j}$ inside $Q_{L_j}(q_j)\subset Q_{20R_j}$ lies within $3\tau r R_j<\varepsilon L_j$ of $R_j\Pi$ and has cardinality at most $C_a R_j^K\le A_1 L_j^K$ ($A_1=A_1(a,r,d,A_0)$). Because $\varepsilon$ in Proposition~\ref{prop:slab} is independent of $A_1$, the exact-support conclusion applies for all large $j$ and gives $I_{V_j}^{M'}u_{a,j}=0$ on $Q_{L_j/8}(q_j)$ for some $V_j\in\cV_d$ and $M'$ independent of $j$. Each of the next $M'$ stabilized blocks contains a generator from $I_{V_j}$; commuting these $M'$ generators to the right leaves remaining shifts of total radius $\le M' r_{\mathrm{blk}}\le L_j/16$ for large $j$, forcing $u_{a+M',j}=0$ on $Q_{L_j/16}(q_j)$ and contradicting $p\in S_{a+M'}$.
\end{proof}

\section{Product ideals and sparse exponential tails}\label{sec:cover}

When the filtering step of Section~\ref{sec:finish} is applied to a harmonic function $u$ satisfying Theorem~\ref{thm:AE}, the annihilated remainder $v=u-w$ obeys a product-ideal identity $(\prod_{V\in\cB} I_V^M)v=0$ together with a sparse super-exponential tail count. In this section we show that these two properties alone force $\supp v$ to be covered by finitely many affine planes of $\cB$, without assuming either harmonicity of $v$ or an a priori decomposition into single-plane solutions.

\begin{theorem}\label{thm:cover}
Let $d=2m\ge4$, $K=m+1$, and let $\cB\subset\cV_d$ be a nonempty subfamily. Suppose a function $v:\Z^d\to\C$ satisfies
\[
 \Big(\prod_{V\in\cB} I_V^M\Big)v=0
\]
globally on $\Z^d$ for some integer $M\ge1$, and for every $\epsilon>0$ and all sufficiently large $R$ obeys
\begin{equation}\label{eq:tails}
 \#\{x\in Q_R:|v(x)|>e^{\epsilon R}\}\le A_\epsilon R^K .
\end{equation}
Then $\supp v$ is contained in finitely many integer translates of directions from $\cB$, and the number of planes required is bounded in terms of $d,M,\cB$, and $A_\eta$ for a single $\eta>0$ depending only on $d,M,\cB$.
\end{theorem}

The proof proceeds by induction on $|\cB|$, separating directions whose ideals generate the unit ideal from pairs whose sum is proper. Two preliminary lemmas provide the amplification along a single plane and the transverse shift geometry for proper ideal sums.

\begin{lemma}[Amplification on a single plane]\label{lem:amplification}
Let $d=2m\ge4$ and $V\in\cV_d$. There exist constants $c,\gamma>0$ and $L_0$ depending only on $d$ and $M$ such that, whenever $L\ge L_0$, $q\in\Z^d$ has $v(q)\ne0$, and $I_V^M v(x)=0$ at every $x\in Q_L(q)$ (for every product of $M$ generators of $I_V$), there exist at least $c L^K$ points $x\in(q+V)\cap Q_{L/2}(q)$ satisfying
\begin{equation}\label{eq:boost}
 |v(x)|\ge e^{\gamma L}|v(q)|.
\end{equation}
\end{lemma}

\begin{proof}
Let $F=F_V$ ($f=|F|\in\{1,2\}$) and $G=\{1,\dots,d\}\setminus F$. On $z\in Q_{L/4}^f$ (embedded in $F$), put $W_j(z)=(D_V^j v)(q+z)$ for $0\le j<M$, equipped with the vector $\ell^\infty$ norm. Since $D_V^M v(q+z)=0$ on $Q_{L/4}^f$, we have $A_f W=(2dI+J)W$, where $J(x_0,\dots,x_{M-1})=(x_1,\dots,x_{M-1},0)$. Since $\|(2dI+J)^{-1}\|\le (2d-1)^{-1}$ and $A_f$ has $2f\le4$ unit shifts, every $z$ has a neighbour $z'\in z+Q_1^f$ with $\|W(z')\|\ge\lambda_0\|W(z)\|$, where $\lambda_0=(2d-1)/4\ge7/4>1$. Walk $\lfloor L/8\rfloor$ steps from $0$ to an endpoint $z_*$ with $\|W(z_*)\|\ge\lambda_0^{\lfloor L/8\rfloor}|v(q)|$. Inside $Q_h^f(z_*)$ ($h=\lfloor\beta L\rfloor$, $\beta\le 1/8$), Lemma~\ref{lem:rect} (for $f=2$) or the two-term recurrence $W(j-1)=(2dI+J)W(j)-W(j+1)$ on disjoint neighbouring pairs (for $f=1$) yields $\gtrsim_d h^f$ sites $z\in Q_{L/4}^f$ with $\|W(z)\|\ge e^{-C_d\beta L}\|W(z_*)\|$. Choosing $\beta$ with $C_d\beta<(\log\lambda_0)/64$ and selecting a maximal term in $D_V^j=(A_F-2dI)^j$ at each site (at most $(2M+1)^f$ input $z$'s can hit the same output point, losing at most $(2f+2d)^M$) yields $\gtrsim_{d,M}L^f$ distinct sites in $(q+V)\cap Q_{L/4+M}(q)$ where $|v|\ge e^{L(\log\lambda_0)/32}|v(q)|$ for large $L$.

Next, for each signed pair $(i,j)$ of $V$, $(1+T^{\epsilon_i e_i-\epsilon_j e_j})^M v=0$ on $Q_{L-M}(q)$. For a triple $(i,j,l)$, setting $X=T^{\epsilon_i e_i-\epsilon_l e_l}$, $Y=T^{\epsilon_j e_j-\epsilon_l e_l}$, $g_+=1+X+Y$, and $g_-=1+X^{-1}+Y^{-1}$, expanding the $M$-th power of $X^3-1=(X-1)[(X+1)g_+-XY g_-]$ gives terms proportional to $g_+^a g_-^{M-a}=T^{\pm(M-2a)\epsilon_l e_l} C_{V,B,+}^a C_{V,B,-}^{M-a}$; because mixed products of $C_{V,B,+}$ and $C_{V,B,-}$ of total order $M$ belong to $I_V^M$, we obtain $(X^3-1)^M v=(Y^3-1)^M v=0$ on $Q_{L-4M}(q)$. Hence there are $K-f$ linearly independent vectors $a$ supported on $G$ with $|a|_\infty\le3$ and $(T^a-\zeta_a I)^M v=0$ ($\zeta_a=\pm1$). Along $0\le t\le n=\lfloor L/(100d)\rfloor$, $g(t)=\zeta_a^{-t}v(x+ta)$ is a polynomial of degree $<M$; by Lagrange interpolation from any $M$ nodes in $[0,n]$ (coefficient sum at $0$ at most $(2n)^{M-1}/(M-1)!\le(2n)^{M-1}$), at least $n/2$ values satisfy $|v(x+ta)|\ge |v(x)|/[2(2n)^{M-1}]$. Iterating across all $K-f$ directions produces $\gtrsim_{d,M} L^K$ distinct points in $(q+V)\cap Q_{L/2}(q)$ satisfying \eqref{eq:boost} (absorbing the polynomial factor $L^{C_{d,M}}$ into the exponential).
\end{proof}

\begin{lemma}[Transverse translations for proper ideal sums]\label{lem:transverse}
For $V\in\cV_d$, let $U_V=V\cap\{x_i=0:i\in F_V\}$. If $V,W\in\cV_d$ are distinct and $I_V+I_W$ is a proper ideal in $\C[T_1^{\pm1},\dots,T_d^{\pm1}]$, then
\begin{equation}\label{eq:transverse}
 U_V\not\subset W.
\end{equation}
Consequently, for any nonempty $\cB\subset\cV_d$ with all pairwise sums $I_V+I_W$ proper, one can choose an integer vector $w_V\in U_V\setminus\bigcup_{W\in\cB\setminus\{V\}}W$ for each $V\in\cB$, and $T^{6w_V}-1\in I_V$. If both $I_V^M v=0$ and $I_W^M v=0$ on $Q_L(q)$ ($V\ne W$ in $\cB$) with $v(q)\ne0$ and $L$ sufficiently large, then at least $c' L^{K+1}$ sites in $Q_L(q)$ satisfy $|v(x)|\ge e^{\gamma_1 L}|v(q)|$ for constants $c',\gamma_1>0$ depending only on $d,M,\cB$.
\end{lemma}

\begin{proof}
Suppose $U_V\subset W$. For every group $B$ of $V$ and any $a,b\in B$, the vector $\epsilon_a e_a-\epsilon_b e_b\in U_V\subset W$ forces $a$ and $b$ either to be both free in $W$ or to lie in the same group $B'$ of $W$ with identical relative signs. A triple of $V$ must therefore be a triple of $W$ (as $|F_W|\le2$). A pair $\{a,b\}$ of $V$ cannot lie in a triple $\{a,b,c\}$ of $W$ (subtracting generators after aligning signs leaves a Laurent monomial $T_c^{\pm1}\in I_V+I_W$, a unit) and cannot equal $F_W$ (subtracting both pair generators from $D_W$ leaves $-2d\in I_V+I_W$, a unit). Thus every group and sign of $V$ agrees with $W$, forcing $V=W$ and proving \eqref{eq:transverse}.

Because $U_V$ is spanned by integer vectors and each $U_V\cap W$ ($W\in\cB\setminus\{V\}$) is a proper rational subspace, clearing denominators yields $w_V\in(U_V\cap\Z^d)\setminus\bigcup_{W\ne V}W$. Writing $w_V$ in the signed difference basis of each group of $V$ gives $T^{2w_{V,B}}-1\in I_V$ on pairs and $T^{3w_{V,B}}-1\in I_V$ on triples (by \eqref{eq:slab-cube}), whence $T^{6w_V}-1\in I_V$. When both $I_V^M v=0$ and $I_W^M v=0$ on $Q_L(q)$, first apply Lemma~\ref{lem:amplification} on $q+V$ at radius $\lfloor L/2\rfloor$ to obtain $\gtrsim L^K$ points $x\in(q+V)\cap Q_{L/4}(q)$ with $|v(x)|\ge e^{\gamma L/2}|v(q)|$, and then apply the $M$-th difference $(T^{6w_W}-1)^M v=0$ along $0\le t\le\lfloor L/(100|6w_W|_\infty)\rfloor$ from each $x$. Since $w_W\notin V$, all translates $x+6tw_W$ are distinct, stay in $Q_L(q)$, and yield $\gtrsim L^{K+1}$ values at least $e^{\gamma L/3}|v(q)|$ for large $L$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cover}]
We prove by induction on $b=|\cB|\ge1$ the stronger local covering statement: there exist constants $B\ge0$ and $c,\eta>0$ depending only on $d,M,\cB$ such that, for every \emph{fixed} $p\in\Z^d$ with $v(p)\ne0$ and all sufficiently large $R$, some affine plane $\pi$ of a direction in $\cB$ satisfies
\begin{equation}\label{eq:heavy}
 \dist(p,\pi)\le B,\qquad \#\{x\in\pi\cap Q_R:|v(x)|>e^{\eta R}\}\ge c R^K .
\end{equation}
Call a plane satisfying the second inequality in \eqref{eq:heavy} \emph{heavy} at $R$. For each direction in $\cB$, parallel translates are disjoint, so at most $N_*:=|\cB|A_\eta/c$ planes are heavy at $R$. Passing to a subsequence $R_k\to\infty$ on which the number and directions of heavy planes stabilize, each integer offset $b_B$ of each heavy plane either stabilizes or diverges to $\pm\infty$. Any fixed $p$ with $v(p)\ne0$ satisfies $\dist(p,\pi_k)\le B$ for all large $k$, which restricts the integer offsets of $\pi_k$ to $|b_B-\sum_{i\in B}\epsilon_i p_i|\le 3B$ and prevents those offsets from diverging. Replacing each surviving stabilized plane (at most $N_*$ in number) by the $\le(6B+1)^{d/2}$ parallel integer translates within distance $B$ therefore yields a finite family of at most $N_*(6B+1)^{d/2}$ planes covering all of $\supp v$, proving the theorem once \eqref{eq:heavy} holds.

Note next that every fixed operator $P=\sum_{i=1}^J a_i T^{h_i}$ preserves \eqref{eq:tails} (via \eqref{eq:tails} for $v$ at radius $2R$ and exponent $\epsilon/4$). Moreover, if a plane $\pi$ is heavy for $Pv$ at $r=\lfloor R/2\rfloor$ with constants $c_-,\eta_-$ and $\dist(p,\pi)\le B_-$, then whenever $\max_i|h_i|_\infty\le R/2$ and $(\sum_i|a_i|)e^{\eta_- R/4}<e^{\eta_- r}$, pigeonholing a witnessing shift $h_i$ at each heavy point produces a plane $\pi+h_i$ heavy for $v$ at $R$ with constants $c_-/(3^K J)$, $\eta_-/4$, and $\dist(p,\pi+h_i)\le B_-+\sqrt{d}\max_i|h_i|_\infty$.

For $b=1$, \eqref{eq:heavy} follows directly from Lemma~\ref{lem:amplification} at $L=\lfloor R/2\rfloor$ (with $B=0$). Assume $b\ge2$ and choose common constants $B_-,c_-,\eta_-$ valid for all nonempty proper subfamilies of $\cB$. If some pair $V,W\in\cB$ has $I_V+I_W=(1)$, raise a representation $p_1+q_1=1$ ($p_1\in I_V, q_1\in I_W$) to power $2M-1$ to write $P+Q=1$ with $P\in I_V^M$ and $Q\in I_W^M$. Then at least one of $Pv$ or $Qv$ is nonzero at $p$, and each is killed by a product with one fewer direction; induction at $r=\lfloor R/2\rfloor$ and the transfer above establish \eqref{eq:heavy} with constants depending only on $d,M,\cB$.

Assume now that all pairwise sums $I_V+I_W$ ($V,W\in\cB$) are proper. For each $V\in\cB$ and each of the finitely many products $P$ of $M$ generators of $I_V$, $Pv$ is killed by $\prod_{W\ne V}I_W^M$ and satisfies \eqref{eq:tails}. By induction and its global covering consequence, there is a single finite collection $\mathcal E$ of planes of $\cB$ such that
\begin{equation}\label{eq:exceptional}
 I_V^M v=0\quad\text{off }\bigcup_{\pi\in\mathcal E}\pi,\qquad V\in\cB,
\end{equation}
in the local generator sense (every product of $M$ generators of $I_V$ vanishes at every lattice point outside $\bigcup_{\pi\in\mathcal E}\pi$). Put $B=B_-$, $c=c_-/(3^K(M+1)^b)$, and $\eta=\eta_-/4$, and suppose for contradiction that \eqref{eq:heavy} fails at some fixed $p$ ($v(p)\ne0$) along arbitrarily large $R$.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.78cm,y=.78cm,font=\footnotesize]
\begin{scope}[xshift=0cm]
\draw[ink!30,fill=ink!5] (-2.6,-1.6) rectangle (2.6,2.2);
\draw[teal,very thick] (-2.2,-1.3)--(2.2,1.9) node[right,text=teal] {$\pi'$ (type $W\notin J$)};
\draw[teal!55,dashed] (-2.6,-0.9)--(1.8,2.2) (-1.8,-1.6)--(2.6,1.6);
\fill[ink] (-1.6,.9) circle (2.2pt) node[left] {$p$};
\foreach \s in {0,1,2,3,4}{
  \pgfmathsetmacro{\px}{-1.1+0.7*\s}
  \pgfmathsetmacro{\py}{0.75-0.35*\s}
  \fill[rust] (\px,\py) circle (2.2pt);
  \ifnum\s<4 \draw[rust,thin,->] (\px,\py)--(\px+0.63,\py-0.315); \fi
}
\node[rust,below right,align=left] at (-0.6,-0.5) {$p+h$ steps in $6w_V$\\($O(1)$ hits in $B_-$-strip)};
\node[text=ink] at (0,-2.35) {(a) Scale $R\gg H$: transverse step hits heavy list};
\end{scope}
\begin{scope}[xshift=8.4cm]
\draw[teal!35,fill=teal!6] (-2.6,-1.3)--(2.6,1.7)--(2.6,2.1)--(-2.6,-0.9)--cycle;
\draw[teal,thick] (-2.6,-1.1)--(2.6,1.9) node[above left,text=teal] {$\mathcal E$ ($\delta H$-tubes)};
\draw[rust!60,fill=rust!6] (-2.6,.7)--(2.6,-.8)--(2.6,-.4)--(-2.6,1.1)--cycle;
\draw[rust,thick] (-2.6,.9)--(2.6,-.6);
\draw[ink,thick,fill=ink!4] (-0.65,-1.55) rectangle (0.85,-0.05);
\fill[ink] (0.1,-0.8) circle (2.3pt) node[below right] {$q=p+h$};
\node[text=ink] at (0.1,-0.4) {$Q_L(q)$};
\node[text=ink,align=center] at (0,-2.35) {(b) Scale $H$: avoiding $\mathcal E$ unlocks $L^{K+1}$ values};
\end{scope}
\end{tikzpicture}
\caption{Two-radius sampling in Theorem~\ref{thm:cover}. Left: at fixed $H$ and $R\gg H$, varying $s_V\in[H,2H]$ steps $p+h$ transversely across each heavy plane $\pi'$ of type $W\notin J$, making $Y_J v(p)\ne0$ rare. Right: choosing $s$ so all shifts of $\prod S_V$ avoid the $\delta H$-neighbourhoods of the fixed finite family $\mathcal E$ places a box $Q_L(q)$ ($L\sim\delta H$) inside the unexceptional region, triggering $(K+1)$-dimensional amplification at radius $C'H\ll R$.}
\label{fig:tworadii}
\end{figure}

Fix a large integer $H$ (to be sent to $\infty$ after fixing $\delta>0$ below). For any tuple $s=(s_V)_{V\in\cB}$ of integers in $[H,2H]$, let $w_V$ be as in Lemma~\ref{lem:transverse} and define
\[
 Y_V=(1-T^{6s_V w_V})^M\in I_V^M,\qquad S_V=1-Y_V,\qquad Y_J=\prod_{V\in J} Y_V \quad(J\subset\cB).
\]
Then $Y_{\cB}v=0$, and the identity $\prod_{V\in\cB}S_V=\prod_{V\in\cB}(1-Y_V)=1+\sum_{\emptyset\ne J\subset\cB}(-1)^{|J|}Y_J$ yields
\begin{equation}\label{eq:inclusion-SV}
 v(p)-\Big(\prod_{V\in\cB}S_V\Big)v(p)=-\sum_{\emptyset\ne J\subsetneq\cB}(-1)^{|J|}Y_J v(p).
\end{equation}
For each nonempty proper $J\subsetneq\cB$, $Y_J v$ is killed by $\prod_{W\notin J}I_W^M$ and expands into at most $(M+1)^b$ shifts $h=\sum_{V\in J}6a_V s_V w_V$ ($0\le a_V\le M$) of size $O(H)$ and absolute coefficient sum $\le 2^{Mb}$. Since only finitely many choices of $s\in[H,2H]^{\cB}$ occur at fixed $H$, choose one failing radius $R\gg H$ large enough that induction at $r=\lfloor R/2\rfloor$ applies to every $Y_J v$ nonzero at $p$, the transfer applies at $R$, and \eqref{eq:tails} holds for $v$ at $\eta$ and $R$; in particular, the heavy list $\mathcal H_R$ ($|\mathcal H_R|\le N_*$) for $v$ at $R$ is fixed before sampling.

Sample $(s_V)_{V\in\cB}$ independently and uniformly on $[H,2H]\cap\Z$. If $Y_J v(p)\ne0$ for some nonempty proper $J$, the induction hypothesis for $Y_J v$ and the transfer at $R$ place some $\pi'=\pi+h\in\mathcal H_R$ of direction $W\notin J$ within distance $B_-$ of $p+h$, i.e., $\dist(p+h,\pi')\le B_-$. Because \eqref{eq:heavy} fails for $v$ at $p$ and radius $R$, we cannot have $h=0$, so at least one $V_0\in J$ has $a_{V_0}\ge1$. Conditioning on all $s_V$ ($V\ne V_0$), as $s_{V_0}$ varies in $[H,2H]$, $p+h$ steps linearly in $6 a_{V_0} w_{V_0}$; since $w_{V_0}\notin W$, the projection perpendicular to $W$ advances by a fixed nonzero step, giving $O_{d,M,\cB}(1)$ admissible values of $s_{V_0}$ (Figure~\ref{fig:tworadii}a). Summing over $\le 2^b$ subsets $J$, $\le(M+1)^b$ coefficient tuples, and $|\mathcal H_R|\le N_*$ planes gives probability $O_{d,M,\cB,A_\eta}(1/H)$ that any $Y_J v(p)\ne0$.

Outside this bad event, \eqref{eq:inclusion-SV} gives $v(p)=(\prod_{V\in\cB}S_V)v(p)$. Every expanded term in $\prod_{V\in\cB}S_V$ has shift $h=\sum_{V\in\cB}6a_V s_V w_V$ with $1\le a_V\le M$ for \emph{every} $V\in\cB$. For each fixed plane $\pi\in\mathcal E$ (say of direction $W\in\cB$), choose any $V\in\cB\setminus\{W\}$ (possible since $b\ge2$); varying $s_V$ while conditioning on the other parameters gives probability $O(\delta+1/H)$ that $\dist(p+h,\pi)\le\delta H$. Fixing $\delta>0$ small enough relative to $|\mathcal E|$ and $M^b$, and then taking $H$ sufficiently large, guarantees an outcome $s$ for which $v(p)=(\prod_{V\in\cB}S_V)v(p)$ and every landing site $p+h$ stays outside the $\delta H$-neighbourhood of $\bigcup_{\pi\in\mathcal E}\pi$. Since the absolute coefficient sum of $\prod S_V$ is at most $2^{Mb}$, some landing site $q=p+h$ obeys $|v(q)|\ge 2^{-Mb}|v(p)|$. Putting $L=\lfloor\delta H/(2\sqrt{d})\rfloor$, every point of $Q_L(q)$ lies within $\delta H/2$ of $q$ and hence avoids $\bigcup_{\pi\in\mathcal E}\pi$, so by \eqref{eq:exceptional} we have $I_V^M v=0$ on $Q_L(q)$ for every $V\in\cB$ (Figure~\ref{fig:tworadii}b). Applying Lemma~\ref{lem:transverse} to any two distinct directions $V,W\in\cB$ gives $\ge c' L^{K+1}$ points in $Q_L(q)\subset Q_{C'H}$ (for fixed $C'$) with $|v|\ge 2^{-Mb}e^{\gamma_1 L}|v(p)|$. Choosing $0<\epsilon<\gamma_1\delta/(4\sqrt{d}C')$ contradicts \eqref{eq:tails} at radius $C'H$ as $H\to\infty$.
\end{proof}

\section{From one-sided sparsity to two-sided exponential bounds}\label{sec:threshold}

Because Theorem~\ref{thm:cover} requires two-sided tail control \eqref{eq:tails}, we must convert a one-sided counting bound on $\{u<-e^{\xi R}\}$ (or $\{u<b\}$) into a two-sided exponential bound on $\{|u|>e^{\epsilon R}\}$. Multiplying $u+t_R$ by the square of a polynomial vanishing on the exceptional set $E_R=\{u<-t_R\}$ restores non-negativity, at the price of raising harmonicity to a polyharmonic equation $\Delta_0^r f=0$. Using a single polynomial across the whole box would divide by $F(x)^2$ and lose control near zeros of $F$; instead, we construct a separate polynomial $F_x$ adapted to each site $x$ via an orthogonal projection trace bound (\textbf{Lemma~\ref{lem:th-project}}), and control the resulting non-negative polyharmonic function from its median using spherical-harmonic positive averages (\textbf{Lemma~\ref{lem:th-kernel}}) and Chebyshev polyharmonic extension (\textbf{Lemma~\ref{lem:th-subset}}, motivated by \cite{BR}).

\begin{theorem}\label{thm:threshold}
Let $d\ge2$ and let $u:\Z^d\to\R$ be harmonic. Suppose that for every $\xi>0$,
\[
 \#\{x\in Q_R:u(x)<-e^{\xi R}\}=o(R^d).
\]
There exists an integer $L=L(d)>4$ such that, for every $\epsilon>0$ and all sufficiently large integers $R$,
\begin{equation}\label{eq:th-transfer}
 \#\{x\in Q_R:|u(x)|>e^{\epsilon R}\}
 \le C(d,\epsilon)\,\#\{x\in Q_{LR}:u(x)<-e^{\epsilon R/4}\}.
\end{equation}
In particular, let $0<s<d$. If for some fixed $b\in\R$ one has $\#\{x\in Q_R:u(x)<b\}\le A_0 R^s$ for all large $R$, then the left-hand side of \eqref{eq:th-transfer} is at most $C(d,\epsilon)L^s A_0 R^s$ for all large $R$. If instead $\#\{x\in Q_R:u(x)<-e^{\xi R}\}\le A_\xi R^s$ for each $\xi>0$, the same bound holds with $A_{\epsilon/(4L)}$ in place of $A_0$. In both cases an $o(R^s)$ hypothesis yields an $o(R^s)$ conclusion. Only the starting radius may depend on $u$ and on the starting radii of the hypotheses.
\end{theorem}

Throughout this section set $\Delta_0=A/(2d)-I$, and call a function $f:\Z^d\to\R$ polyharmonic of order $r\ge1$ if $\Delta_0^r f=0$. Constants in intermediate estimates depend only on $d$ unless otherwise indicated.

\subsection{Positive linear-scale averages and polyharmonic extension}

\begin{lemma}\label{lem:th-kernel}
With $B=2d+2$, there exist even probability kernels $K_n$ on $\Z^d$ ($n\ge0$) supported in $\{|x|_1\le Bn\}$, satisfying $K_0=\mathbf{1}_{\{0\}}$ and
\[
 K_n(x)\ge c n^{-d}\qquad(|x|_\infty\le c_0 n,\ n\ge n_0),
\]
such that for every polyharmonic function $f$ of order $r$ and every $y\in\Z^d$, $(K_n*f)(y)$ is a polynomial in $n$ of degree at most $2r-2$.
\end{lemma}

\begin{proof}
In $\R^B$, fix a unit vector $\omega$ and let $\zeta$ be uniform on the unit sphere $S^{B-2}$ of $\omega^\perp$. For unit vectors $z\in S^{B-1}$ set
\[
 Z_n(\omega\cdot z)=\mathbb{E}\big[(\omega\cdot z+i\zeta\cdot z)^n\big].
\]
Because $(\omega+i\zeta)\cdot(\omega+i\zeta)=0$, each integrand is a homogeneous harmonic polynomial of degree $n$ in $z$; averaging produces a real homogeneous harmonic polynomial invariant under $\operatorname{Stab}(\omega)$ and equal to $1$ at $\omega$. Any $\operatorname{Stab}(\omega)$-invariant homogeneous polynomial of degree $n$ is a linear combination $\sum_{2j\le n} c_j(\omega\cdot z)^{n-2j}|z-(\omega\cdot z)\omega|^{2j}$, and Laplace's equation recursively determines each $c_{j+1}$ from $c_j$, so this space is one-dimensional. Since the reproducing kernel $\sum_k Y_k(\omega)Y_k(z)$ of an orthonormal basis of degree-$n$ spherical harmonics shares the same invariance with positive constant diagonal $d_n$, normalizing gives $Z_n(\omega\cdot z)=d_n^{-1}\sum_k Y_k(\omega)Y_k(z)$, a positive definite kernel on $S^{B-1}$.

Embed the torus $\mathbb{T}^d=[-\pi,\pi]^d$ into $S^{B-1}$ via $\theta\mapsto 2^{-1/2}(1,0,d^{-1/2}(\cos\theta_i,\sin\theta_i)_{i=1}^d)$. The inner product of the images of $\theta$ and $\phi$ is $\ell(\theta-\phi)$, where $\ell(\theta)=(1+d^{-1}\sum_{i=1}^d\cos\theta_i)/2\in[0,1]$. Testing the positive definite kernel against characters shows that $Z_n(\ell(\theta))$ has nonnegative Fourier coefficients. Setting $\widehat K_n(\theta)=Z_n(\ell(\theta))^B$ (with $B$ even) keeps the Fourier coefficients nonnegative, makes $\widehat K_n(\theta)\ge0$, gives $\widehat K_n(0)=1$, and produces a trigonometric polynomial supported on $\{|x|_1\le Bn\}$ that is even in $x$.

For $s=\cos\alpha\in[0,1]$, $Z_n(s)$ averages $(s+iv\sin\alpha)^n$ against the density $c_d(1-v^2)^{d-1}$ on $[-1,1]$ (since $\dim\omega^\perp=2d+1$). Integrating by parts once (retaining the endpoints when $d=1$) gives $|Z_n(s)|\le\min\{1,C/((n+1)\sin\alpha)\}$. On $[-\pi,\pi]^d$, $\sin\alpha=\sqrt{1-\ell(\theta)^2}\ge c|\theta|$, while $|w^n-1|\le n|w-1|$ for $|w|\le1$ yields $Z_n(\ell(\theta))\ge1/2$ for $|\theta|\le c'/n$. Thus $\widehat K_n$ has integral $\ge c''n^{-d}$ on $\{|\theta|\le c'/n\}$ and integral $\le C D^{d-B}n^{-d}$ outside $\{|\theta|\le D/n\}$ (as $B=2d+2>d$). Choosing $D$ large and then $c_0$ small so that $\cos(x\cdot\theta)\ge1/2$ on $\{|\theta|\le D/n\}$ for $|x|_\infty\le c_0 n$, Fourier inversion proves $K_n(x)\ge c n^{-d}$ for $n\ge n_0$.

Finally, by symmetry of $\zeta\mapsto-\zeta$,
\[
 Z_n(s)=\sum_{2j\le n}(-1)^j\binom{n}{2j}\mathbb{E}[v^{2j}]\,s^{n-2j}(1-s^2)^j.
\]
Expanding $s=1+(s-1)$ and $1-s^2=-(s-1)(2+(s-1))$, the coefficient of $(s-1)^h$ involves only terms with $j\le h$ and binomials $\binom{n}{2j}\binom{n-2j}{a}$ with $a\le h-j$; because $\binom{n}{2j}\binom{n-2j}{a}$ vanishes automatically at every integer $0\le n<2j+a$, this coefficient is a polynomial in $n$ of degree at most $2h$ valid for all integers $n\ge0$. Taking the $B$-th power preserves this degree bound. Substituting $s=I+\Delta_0/2$ (whose Fourier multiplier is $\ell(\theta)$) annihilates all terms of total degree $\ge r$ in $\Delta_0$ when applied to $f$, giving a polynomial in $n$ of degree at most $2r-2$.
\end{proof}

The next lemma is the polyharmonic positive-density estimate; we give the self-contained Chebyshev extension and collar proof motivated by \cite[Section~2]{BR}.

\begin{lemma}\label{lem:th-subset}
There exist an integer $L=L(d)>4$ and constants $c,C>0$ depending only on $d$ such that, for all sufficiently large $R$, if $1\le r\le cR$, $\Delta_0^r f=0$, $f\ge0$ on $Q_{LR}$, and $f\le H$ on at least half of $Q_R$, then
\begin{equation}\label{eq:th-subset}
 \max_{Q_{4R}} f\le e^{C(r+\log R)}H .
\end{equation}
\end{lemma}

\begin{proof}
First, for $y\in Q_R$, $0<\delta<1/4$, and $r\le c_1\delta R$ ($c_1=1/(4B)$), we claim
\begin{equation}\label{eq:th-small}
 M:=\max_{Q_{4R}} f\le C R^d(C/\delta)^{2r}\max_{Q_{\lfloor\delta R\rfloor}(y)} f .
\end{equation}
Fix $n_*=\lceil 6R/c_0\rceil$ with $c_0$ from Lemma~\ref{lem:th-kernel} and choose $L>4$ so that $R+B n_*\le LR$. By positivity on $Q_{LR}$ and the kernel lower bound, $M\le CR^d(K_{n_*}*f)(y)$. When $r=1$, $(K_n*f)(y)$ is constant in $n$, giving \eqref{eq:th-small}. For $r\ge2$, interpolate the polynomial $n\mapsto(K_n*f)(y)$ of degree $\le l:=2r-2$ at $0,h,\dots,lh$ with $h=\lfloor\delta R/(Bl)\rfloor\ge\delta R/(2Bl)$. Each average $(K_{kh}*f)(y)$ uses only points in $Q_{\lfloor\delta R\rfloor}(y)$, and the sum of absolute Lagrange coefficients at $n_*$ is at most $(n_*/h)^l 2^l/l!\le (2e n_*/(lh))^l\le (C/\delta)^l$, proving \eqref{eq:th-small}.

Next, for $y\in Q_R$ and $1\le m\le c_2 R$, we approximate $f$ on $Q_{\lfloor\delta R\rfloor}(y)$ within error $(C\delta)^m C^r R^{(d+1)/2}M$ by a polynomial $P$ of degree $<m$. Translating $y$ to $0$ (so $0\le f\le M$ on $Q_{3R}$), let $\mathcal T_j(\cos t)=\cos(jt)$ be the Chebyshev polynomials and define $W(x,n)=\big(\mathcal T_{|n|}(I-d\Delta_0)f\big)(x)$ on $\Z^{d+1}$. The Chebyshev recurrence $\mathcal T_{j+1}(s)+\mathcal T_{j-1}(s)=2s\mathcal T_j(s)$ (together with $\mathcal T_1(s)-\mathcal T_0(s)=s-1$ at $n=0$) gives $W(x,n+1)+W(x,n-1)-2W(x,n)=-2d\Delta_0 W(x,n)$ for all $n\in\Z$, so $W$ is harmonic on $\Z^{d+1}$ with $W(x,0)=f(x)$. For $|n|\le R$, $\mathcal T_{|n|}(I+t\Delta_0)f|_{Q_R}$ is a polynomial in $t$ of degree $<r$ (since $\Delta_0^r f=0$). Because $\mathcal T_{|n|}(I+t\Delta_0)$ has range $\le R$ and Fourier symbol in $[-1,1]$ for $0\le t\le1$, truncating $f$ to $Q_{2R}$ bounds its counting $\ell^2(Q_R^d)$ norm by $|Q_{2R}|^{1/2}M$ for $0\le t\le1$. Lagrange interpolation from $r$ equally spaced nodes on $[0,1]$ to $t=-d$ costs at most $(2e(d+1))^{r-1}\le C^r$, giving $\|W\|_{\ell^2(Q_R^{d+1})}\le C^r R^{(d+1)/2}M$.

For any harmonic function $g$ on $Q_R^{d+1}$ and real cutoff $\psi$ vanishing outside $Q_{R-1}^{d+1}$, summing over unordered adjacent pairs yields $\sum_{x\sim z}(\psi(x)g(x)-\psi(z)g(z))^2=\sum_{x\sim z}g(x)g(z)(\psi(x)-\psi(z))^2$. Taking $\psi$ equal to $1$ on an inner box and its neighbours and zero one step inside an outer box differing in radius by $h\ge4$ bounds the inner $\ell^2$ gradient by $(C/h)$ times the outer $\ell^2$ norm. Iterating across $m$ nested collars of width $\lfloor R/(2m)\rfloor$ yields, for every spatial forward difference $D^\nu$ of order $|\nu|_1=m$,
\[
 \max_{Q_{\lfloor R/2\rfloor}^{d+1}}|D^\nu W|\le (Cm/R)^m\|W\|_{\ell^2(Q_R^{d+1})}.
\]
Let $a$ be the lower corner of $Q_{\lfloor\delta R\rfloor}(0)$ and $z=x-a$ ($|z|_1\le 2d\delta R$). Expanding $T^z=\prod_{k=1}^{|z|_1}(I+D_{i_k})$ up to order $m$ gives the polynomial $P(x)=\sum_{|\nu|<m}\prod_{i=1}^d\binom{z_i}{\nu_i}D^\nu W(a,0)$ with remainder consisting of at most $\binom{|z|_1}{m}\le(2ed\delta R/m)^m$ differences of order $m$ inside $Q_{\lfloor\delta R\rfloor}(0)\subset Q_{\lfloor R/2\rfloor}$. Cancelling $m/R$ gives
\begin{equation}\label{eq:th-approx}
 \max_{Q_{\lfloor\delta R\rfloor}(y)}|f-P|\le (C\delta)^m C^r R^{(d+1)/2}M .
\end{equation}

Note that for any density $\gamma>0$, a polynomial $P$ of degree $<m$ on $Q_h^d$ satisfies $\max_{Q_h}|P|\le D_\gamma^m\max_E|P|$ whenever $\#E\ge\gamma|Q_h|$ and $m\le c_\gamma h$: in dimension one this follows by choosing $m$ equally spaced points in the ordered list of $E$ (gaps $\ge c\gamma h/m$), and in higher dimensions by taking the $\ge\gamma/2$ fraction of last-coordinate fibres of density $\ge\gamma/2$ and inducting on dimension. Partitioning each side of $Q_R$ into intervals of lengths in $[\lfloor\delta R\rfloor/2,\lfloor\delta R\rfloor]$, some product box contains at least half its points with $f\le H$, hence lies inside some $Q_{\lfloor\delta R\rfloor}(y)$ ($y\in Q_R$) where $\{f\le H\}$ has density $\ge\gamma_d>0$ independent of $\delta$. Combining with \eqref{eq:th-approx} gives
\[
 \max_{Q_{\lfloor\delta R\rfloor}(y)} f\le D^m H+2(CD\delta)^m C^r R^{(d+1)/2}M \qquad(D=D_{\gamma_d}).
\]
Fix $\delta<1/4$ with $CD\delta<1/4$, choose $m=\lceil C_*(r+\log R)\rceil$ with $C_*$ large enough that substituting into \eqref{eq:th-small} makes the second term $\le M/2$, and take $c>0$ small enough to respect all degree bounds. Absorbing $M/2$ proves \eqref{eq:th-subset}.
\end{proof}

\subsection{Site-adapted polynomials and the threshold estimate}

\begin{lemma}\label{lem:th-project}
Fix $0<\delta<1$, set $N=LR$, $n=\lfloor\delta R\rfloor$, and let $E\subset Q_N$. For all sufficiently large $R$, except at most $C(d,\delta,L)\#E$ sites of $Q_N$, every site $x\in Q_N$ admits a real polynomial $F_x$ of total degree at most $n$ satisfying
\[
 F_x|_E=0,\qquad \max_{Q_N}|F_x|\le 1,\qquad F_x(x)\ge c(d,\delta,L)>0.
\]
\end{lemma}

\begin{proof}
In $\ell^2(Q_N)$, let $\Pi$ be the orthogonal projection onto restrictions of real polynomials of total degree $\le n$; its complexification has the same matrix and diagonal $\Pi(x,x)$. The columns $v_j(x)=|Q_N|^{-1/2}\exp\big(\frac{2\pi i j\cdot x}{2N+1}\big)$ ($|j|_\infty\le c_d n$, $c_d<1/4$) are orthonormal in $\ell^2(Q_N)$, with phases $\le d\pi c_d n$. Replacing each exponential by its degree-$n$ Taylor polynomial produces a matrix $B$ satisfying $\Pi B=B$ and entrywise error at most $|Q_N|^{-1/2}(d\pi c_d n)^{n+1}/(n+1)!\le|Q_N|^{-1/2}2^{-n}$ for small $c_d$. Hence $\|B-V\|_{HS}=O(n^{d/2}2^{-n})$, $\|B\|\le 2$ for large $R$, and $BB^*=\Pi BB^*\Pi\le 4\Pi$. Since every row of $B$ has squared norm $\ge c(n/N)^d$, we get $\Pi(x,x)\ge a(d,\delta,L)>0$ uniformly on $Q_N$.

Let $\Pi_E$ be the orthogonal projection onto $\{f\in\operatorname{im}\Pi:f|_E=0\}$. Because $\operatorname{rank}(\Pi-\Pi_E)\le\#E$ and $(\Pi-\Pi_E)(x,x)\ge0$, summing the trace shows that at most $2\#E/a$ sites have $(\Pi-\Pi_E)(x,x)>a/2$. Elsewhere $\Pi_E(x,x)\ge a/2$, and $F_x=\Pi_E\mathbf{1}_{\{x\}}/\sqrt{\Pi_E(x,x)}$ has $\ell^2(Q_N)$-norm $1$ (hence $\max_{Q_N}|F_x|\le1$), vanishes on $E$, and satisfies $F_x(x)=\sqrt{\Pi_E(x,x)}\ge\sqrt{a/2}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:threshold}]
Let $L=L(d)>4$ be from Lemma~\ref{lem:th-subset}, and let $m(R)$ be the maximum of $1$ and the median of $|u|$ on $Q_R$. Fix $\eta>0$ and $\delta>0$ small (with $2\delta+1/R\le c$ in Lemma~\ref{lem:th-subset}), and apply Lemma~\ref{lem:th-project} to $E_R=\{z\in Q_{LR}:u(z)<-t_R\}$ with $t_R=e^{\eta R}$. At every good site $x\in Q_{2R}$, the function $f_x=F_x^2(u+t_R)$ is non-negative on $Q_{LR}$, bounded by $m(R)+t_R$ on at least half of $Q_R$ (since $|F_x|\le1$), and polyharmonic of order at most $2n+1$, because for harmonic $v$ and any polynomial $P$,
\[
 \Delta_0(Pv)(z)=\frac{1}{2d}\sum_{|e|_1=1}(P(z+e)-P(z))v(z+e),
\]
lowering the degree of $P$ by one at each application of $\Delta_0$. Since $F_x(x)\ge c(d,\delta,L)>0$, we have $x\notin E_R$ and $u(x)\ge -t_R$, so $|u(x)|\le (u(x)+t_R)+t_R$. Dividing the estimate of Lemma~\ref{lem:th-subset} at $x$ by $F_x(x)^2$ gives
\begin{equation}\label{eq:th-median}
 |u(x)|\le K_\delta\exp\{C_d(\delta R+\log R)\}(m(R)+e^{\eta R})
\end{equation}
for all $x\in Q_{2R}$ outside at most $K_\delta\# E_R$ exceptional sites, where $K_\delta\ge1$ depends on $d,\delta$ and $C_d$ depends only on $d$.

By hypothesis at $\xi=\eta/L$, $\#E_R=o(R^d)$. Hence for fixed $\delta,\eta$ and all sufficiently large $R$, $K_\delta\# E_R<|Q_R|/2$, so \eqref{eq:th-median} bounds $m(S)$ for \emph{every} integer $R\le S\le 2R$ without assuming monotonicity of $m(R)$. Setting $g(R)=\log m(R)$ and using $m(R)+e^{\eta R}\le 2m(R)e^{\eta R}$ gives $g(S)\le g(R)+(C_d\delta+\eta)R+C_d\log R+\log(2K_\delta)$. Summing along dyadic doublings from a fixed large radius $R_0$ to $S\in[2^k R_0,2^{k+1}R_0]$ yields $\limsup_{S\to\infty}g(S)/S\le 2(C_d\delta+\eta)$, and letting $\delta,\eta\downarrow0$ proves $g(S)=o(S)$.

Finally, given $\epsilon>0$, set $\eta=\epsilon/4$ and fix $\delta=\delta(d,\epsilon)$ with $C_d\delta<\epsilon/4$. Because $m(R)=e^{o(R)}$, the right-hand side of \eqref{eq:th-median} is strictly below $e^{\epsilon R}$ for all large $R$, yielding \eqref{eq:th-transfer} with $C(d,\epsilon)=K_\delta$. The fixed-$b$, variable-$A_\xi R^s$, and $o(R^s)$ statements follow immediately by bounding the right-hand side of \eqref{eq:th-transfer} on $Q_{LR}$.
\end{proof}

\section{Gaussian windows and zero-exponential-type rigidity}\label{sec:gauss}

After filtering by $P\in\cF_M$, we must rule out any nonconstant real harmonic background $w$ of zero exponential type satisfying $\#\{x\in Q_R:w(x)<b\}=O(R^{d/2+1})$. In this section we establish that one-sided Liouville theorem at the critical exponent $d/2+1$ for all $d\ge3$. Throughout this section $|\cdot|$ denotes the Euclidean norm and $B_r(y)$ denotes the closed Euclidean ball of radius $r$ about $y$.

\begin{theorem}\label{thm:gaussian}
Let $d\ge3$ and let $u:\Z^d\to\R$ be harmonic of zero exponential type. If $\#\{x\in Q_R:u(x)<b\}=O(R^{d/2+1})$ for some $b\in\R$ and every sufficiently large radius $R$, then $u$ is constant.
\end{theorem}

Subtracting $b$, we assume $b=0$ and suppose $u$ is nonconstant. Set $k_*=d/2+1$ and $H(R)=\log\max(1,\max_{Q_R}|u|)=o(R)$. We will find arbitrarily large radii $R$ at which
\begin{equation}\label{eq:greg}
 \#\{x\in Q_{2R}:u(x)<0\}\gtrsim_d R^d H(R)^{-(d-2)/2}.
\end{equation}
Because $H(R)=o(R)$, the right-hand side of \eqref{eq:greg} satisfies $R^d H(R)^{-(d-2)/2}/R^{d/2+1}=(R/H(R))^{(d-2)/2}\to\infty$, directly contradicting the assumed $O(R^{d/2+1})$ negative count.

\subsection{Growth lower bounds and Gaussian windows in a shell}
We first note that every nonnegative harmonic function $f$ on $\Z^d$ is constant: normalizing $f(0)=1$, the Harnack bound $f(x+e)\le 2df(x)$ makes $\{f\ge0\text{ harmonic}:f(0)=1\}$ compact in the topology of pointwise convergence; any extreme point must be proportional to every unit translate $f(\cdot+e)$ (since $f(x)=\frac{1}{2d}f(x+e)+\big(f(x)-\frac{1}{2d}f(x+e)\big)$ splits into two positive harmonic summands), hence $f(x)=e^{a\cdot x}$ with $a\in\R^d$ and $\sum_{i=1}^d\cosh a_i=d$, forcing $a=0$ and constancy by the Krein--Milman theorem.

In particular, $u^-=\max(-u,0)$ is nonzero and subharmonic. Start a lazy simple random walk on $\Z^d$ with holding probability $1/2$ (step kernel $\frac{1}{2}\delta_0+\frac{1}{4d}\sum_{|e|_1=1}\delta_e$) at $x$, and stop it at $\tau=\min(\tau_{\partial Q_l(x)},\lfloor\delta l^2\rfloor)$. Because the unrestricted $n$-step transition probabilities are $O_d(n^{-d/2})$ (the Fourier multiplier $\big(\frac{1}{2}+\frac{1}{2d}\sum\cos\theta_i\big)^n$ has no periodicity at $(\pi,\dots,\pi)$) and Doob's $L^2$ maximal inequality on each coordinate bounds $\mathbb{P}_x(\tau_{\partial Q_l(x)}\le\delta l^2)\le C_d\delta$, optional stopping when $Q_l(x)\subset Q_R$ yields
\[
 u^-(x)\le \big(C_d\delta+C_d A R^{k_*}(\delta l^2)^{-d/2}\big)\max_{Q_l(x)}u^-,
\]
where $A$ bounds the negative count divided by $R^{k_*}$. Fixing $\delta$ small and then $l=\lceil C_A R^{k_*/d}\rceil$ makes the factor $\le1/2$. Since $k_*/d=\frac{1}{2}+\frac{1}{d}<1$ for $d\ge3$, iterating $\gtrsim R/l\asymp R^{1-k_*/d}$ times from a fixed negative site inside $Q_{R/2}$ gives $H(R)\gtrsim R^{1-k_*/d}$. With $1-\gamma=2^{-(1-k_*/d)/2}\in(1/4,1)$, there exist infinitely many dyadic radii $R=2^k$ satisfying both
\[
 H(R/2)\le(1-\gamma)H(R),\qquad H(2R)\le 4H(R):
\]
indeed, $H(R/2)\le(1-\gamma)H(R)$ occurs infinitely often by the lower bound on $H(R)$, and if every subsequent occurrence forced $H(2R)>4H(R)$, then $H(R)<(1-\gamma)H(2R)$ would repeat forever, violating $H(R)=o(R)$.

Fix such a large dyadic radius $R$, put $H=H(R)$, $L=R/\sqrt{BH}$, and $q=R/L=\sqrt{BH}$, where $B=B(d)\ge40$ is a large dimensional constant. Subdivide $[R/2,R]$ into $J$ intervals of length $s=R/(2J)$ ($J$ fixed large in terms of $B,d,\gamma$), and pick an interval $[r,r+s]$ with $H(r+s)-H(r)\ge\gamma H/J$. Let $x_*\in Q_{r+s}\setminus Q_r$ maximize $|u|$ on $Q_{r+s}$, clip its coordinates to $[-r+2s,r-2s]$, and let $\mathcal A\subset\R^d$ be the real cube of radius $s/2$ centred at the clipped point (Figure~\ref{fig:gauss-shell}). For $a\in\mathcal A$, define
\[
 Z(a)=\sum_{x\in Q_{2R}}u(x)^2 e^{-|x-a|^2/L^2},\qquad
 \mu_a(x)=Z(a)^{-1}u(x)^2 e^{-|x-a|^2/L^2}\mathbf{1}_{Q_{2R}}(x).
\]
Since $|x_*-a|\le 4\sqrt{d}\,s$ and $16ds^2/L^2=4dBH/J^2\le\gamma H/J$ for large $J$, we have $Z(a)\ge\exp(2H(r)+\gamma H/J)$. On $Q_r$ the values satisfy $u(x)^2\le e^{2H(r)}$, while outside $Q_{3R/2}$ one has $|x-a|\ge R/2$ (so $e^{-|x-a|^2/L^2}\le e^{-BH/4}$) and $u(x)^2\le e^{8H}$. Because $H/\log R\to\infty$, choosing $B\ge40$ ensures that uniformly in $a\in\mathcal A$, the shell $Q_{3R/2}\setminus Q_r$ carries $\mu_a$-mass $1-O(e^{-cH})$.

Let $y(a)$ and $\Sigma(a)$ be the mean and covariance matrix of $\mu_a$, and set $\Psi(a)=\log Z(a)+|a|^2/L^2$. Differentiating yields
\[
 D_a y=\frac{2}{L^2}\Sigma,\qquad D^2\Psi=\frac{4}{L^4}\Sigma.
\]
Integrating each diagonal entry $\partial_{a_i}y_i(a)$ along $a_i$ across $\mathcal A$ and using $|y|\le 2\sqrt{d}\,R$ gives $\int_{\mathcal A}\tr\Sigma\lesssim L^2|\mathcal A|$ (as $R/s=2J=O_d(1)$). Hence a Borel subset $\mathcal G\subset\mathcal A$ of volume $|\mathcal G|\ge|\mathcal A|/2\gtrsim R^d$ satisfies $\tr\Sigma\le C_0 L^2$. On $\mathcal G$, Chebyshev's inequality ensures that $B_{C_1 L}(y)$ carries $\mu_a$-mass at least $3/4$ for $C_1=2\sqrt{C_0}$, so $y$ lies within $C_1 L$ of the shell $Q_{3R/2}\setminus Q_r$. Since $a$ lies inside $Q_{r-3s/2}$ and $L=o(s)$, the tilt vector $p=(y-a)/L^2$ obeys
\[
 P:=|p|=\frac{|y-a|}{L^2}\asymp\frac{q}{L}=o(1),\qquad PL\asymp q\to\infty.
\]

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.74cm,y=.74cm,font=\footnotesize]
\draw[ink!30,fill=ink!4] (-3.2,-3.2) rectangle (3.2,3.2);
\draw[teal!50,fill=teal!8] (-2.5,-2.5) rectangle (2.5,2.5);
\draw[ink,fill=white] (-1.5,-1.5) rectangle (1.5,1.5);
\draw[ink!60,dashed] (-1.1,-1.1) rectangle (1.1,1.1);
\draw[amber,thick,fill=amber!14] (.45,.15) rectangle (.95,.65);
\fill[amber] (.7,.4) circle (1.8pt) node[below] {$a$};
\draw[rust,thick,fill=rust!10,fill opacity=.7] (1.75,.85) circle (.55);
\fill[rust] (1.75,.85) circle (1.9pt) node[above right] {$y(a)$};
\draw[->,ink,thick] (.7,.4)--(1.72,.83) node[midway,above left=-1pt] {$p$};
\node[text=teal] at (-1.5,2.05) {shell $Q_{3R/2}\setminus Q_r$};
\node[text=amber] at (.2,-.15) {$\mathcal A$};
\node[text=rust] at (2.1,.15) {$B_{C_1 L}(y)$};
\node[text=ink!80] at (-2.4,-2.85) {$Q_{2R}$};
\end{tikzpicture}
\caption{Shell and Gaussian window geometry. Clipping $x_*$ places the cube $\mathcal A$ deep inside $Q_r$, while $\mu_a$ concentrates in the shell $Q_{3R/2}\setminus Q_r$; for $a\in\mathcal G$, $B_{C_1 L}(y(a))$ traps $\ge3/4$ of the mass and produces a tilt $p=(y-a)/L^2$ of size $P\asymp q/L$.}
\label{fig:gauss-shell}
\end{figure}

\subsection{Frequency localization, sign balance, and restriction curvature}
Choose a smooth cutoff $0\le\chi\le1$ equal to $1$ on $B_1(0)$ and $0$ outside $B_2(0)$, and set
\[
 h(x)=\chi((x-y)/(C_1 L))\,u(x)e^{-|x-a|^2/(2L^2)}/\sqrt{Z(a)}.
\]
Thus $3/4\le\|h\|_2^2\le1$. (In Section~9.3 we will reuse the same calculation at a selected shell ball of radius $L$, taking $C_1=1$ and normalizing by $\sqrt{m_0}$, where only bounded normalized mass on $B_{4C_1 L}(y)\subset Q_{2R}$ is required.) Completing the square in the exponent writes $h=\psi w$ with $\psi(x)=\chi((x-y)/(C_1 L))e^{-|x-y|^2/(2L^2)}$ and $w(x)=C_{a,y}u(x)e^{-p\cdot x}$. Because $|x-y|\le 4C_1 L$ implies $w(x)^2\le e^{16C_1^2}\mu_a(x)$, we have $\|w\|_{\ell^2(B_{4C_1 L}(y))}\lesssim1$ and $L_p w=0$, where $L_p=\sum_{i=1}^d(e^{p_i}T_i+e^{-p_i}T_i^{-1})-2dI$.

Let $\phi=1$ on $B_{2C_1 L+2}(y)$ and $\phi=0$ outside $B_{3C_1 L}(y)$ with $|\nabla\phi|=O(1/L)$, and put $f=\phi w$. Pairing opposite shifts gives $\langle f,L_p f\rangle\le C P^2\|f\|_2^2-\|\nabla f\|_2^2$, while subtracting $\langle\phi^2 w,L_p w\rangle=0$ leaves edge contributions $w(x)w(x')(\phi(x')-\phi(x))(e^{p_i}\phi(x)-e^{-p_i}\phi(x'))$ summing to $O(L^{-2}+P/L)=O(P^2)$ (as $PL\to\infty$). Hence $\|\nabla f\|_2\lesssim P$ and $\|\nabla h\|_2\lesssim P$. Expanding $L_p(\psi w)=(L_p\psi-\psi L_p 1)w$ plus weighted first differences gives $\|L_p h\|_2\lesssim L^{-2}+P/L\lesssim P/L$.

Using normalized Lebesgue measure on $\mathbb{T}^d$ and $\widehat h(\theta)=\sum_x h(x)e^{-ix\cdot\theta}$, we have $\widehat{L_p h}(\theta)=\sigma_p(\theta)\widehat h(\theta)$ with symbol
\[
 \sigma_p(\theta)=2\sum_{i=1}^d(\cosh p_i\cos\theta_i-1+i\sinh p_i\sin\theta_i).
\]
For $B'\ge1$ large and fixed, define the frequency tube $E=\{|\sigma_p|\le B'P/L\}$. By Plancherel, $\|\widehat h\|_{L^2(E^c)}\le C/B'$. On $E$, $\Re\sigma_p(\theta)=P^2-2\sum\cosh p_i(1-\cos\theta_i)+O(P^4)=O(B'P/L)=o(P^2)$ forces $|\theta|\asymp P$. Rotating $p/P$ to $e_d$ and rescaling $\theta=P\xi$, $P^{-2}\sigma_p(P\xi)$ converges in every $C^j$ on compact sets to $1-|\xi|^2+2i\xi_d$; in original $\theta$-coordinates, the two real normals $\nabla\Re\sigma_p$ and $\nabla\Im\sigma_p$ on $E$ both have length $\asymp P$ and are uniformly transverse.

We claim that on $\mathcal G$, the second largest eigenvalue of $\Sigma$ is $\gtrsim L^2$. Otherwise, all unit directions in the orthogonal complement $u_1^\perp$ of a top eigenvector have variance $\le\delta^2 L^2$ for arbitrarily small $\delta$, so shifts $\eta\in u_1^\perp$ with $|\eta|\le D/L$ obey $\|\widehat h(\cdot+\eta)-e^{-i\eta\cdot y}\widehat h\|_2\le D\delta$ by Plancherel. Yet on every translated $(d-1)$-disk $\theta+\{\eta\in u_1^\perp:|\eta|\le D/L\}$, at least one of the two transverse normals at any point of $E$ projects to a vector of length $\gtrsim P$ in $u_1^\perp$ whose directional derivative stays $\gtrsim P$ across the disk (as $D/L=o(P)$), so every line in that direction meets $E$ in length $O(B'/L)$ and the disk meets $E$ in proportion $O(B'/D)$. Fixing $B'$ large, then $D$ large, and then $\delta$ small contradicts $\int_{\mathbb{T}^d}|\widehat h(\theta)|^2\mathbf{1}_E(\theta+\eta)\,d\theta\ge\frac{1}{2}\|\widehat h\|_{L^2(E)}^2-(D\delta)^2$ averaged over $|\eta|\le D/L$.

Both signs $h^\pm$ also carry mass bounded below by a dimensional constant. Let $U_n$ be the uniform probability on $Q_n$, put $K_0=U_n^{*(2d+2)}$ with $n=\lceil B_2/P\rceil$, and restrict the first $2d+1$ summands to $Q_{\lfloor n/(8d+4)\rfloor}$ to see $K_0(z)\gtrsim n^{-d}$ on $Q_{n/2}$. On $E$, $|\theta|\asymp P$ yields a coordinate $|\theta_j|\gtrsim P$, so geometric summation gives $0\le\widehat K_0\lesssim B_2^{-2d-2}$ on $E$. Meanwhile, $\|\nabla h\|_2\lesssim P$ ensures $\langle |h|,T^z|h|\rangle\ge\langle h,T^z h\rangle\ge1/2$ for $|z|_\infty\le c/P$, giving $\langle|h|,K_0*|h|\rangle\gtrsim B_2^{-d}$ and $\langle h,K_0*h\rangle\lesssim B_2^{-2d-2}+(B')^{-2}$. Choosing $B_2$ and $B'$ large depending only on $d$ forces $4\langle h^+,K_0*h^-\rangle=\langle|h|,K_0*|h|\rangle-\langle h,K_0*h\rangle\gtrsim 1$, whence $\|h^-\|_2\gtrsim 1$ by Cauchy--Schwarz.

Next we bound the spatial concentration of $\widehat h_0=\mathbf{1}_E\widehat h$ via the Stein--Tomas curvature of $E$. Put $s_*=2d/(d-2)$ and $V=L^d q^{-(d-2)/2}$. We claim that for every fixed $C_2>0$,
\begin{equation}\label{eq:gcurv}
 \|h_0\|_{\ell^{s_*}(\{|x-y|\le C_2 L\})}\lesssim_{B',C_2} V^{-1/d}.
\end{equation}
In the rotated rescaled coordinates $\xi=\theta/P$, write $P^{-2}\sigma_p(P\xi)=\alpha+i\beta$; on $E$, $|\alpha|,|\beta|=O(B'/q)$, and near $\{|\xi|=1,\xi_d=0\}$ the Jacobian of $(\alpha,\beta)$ with respect to $(\xi_{d-1},\xi_d)$ approaches $\det\begin{psmallmatrix}-2 & 0\\ 0 & 2\end{psmallmatrix}=-4\ne0$. On finitely many charts (allowing rotations in the first $d-1$ coordinates), the implicit function theorem gives $\xi=(\omega,\phi(\omega,\alpha,\beta),\psi(\omega,\alpha,\beta))$ ($\omega\in\R^{d-2}$) with uniformly bounded Jacobian and uniformly definite $\omega$-Hessian of $\phi$ (approaching the sphere in $\R^{d-1}$). After inserting a smooth cutoff, the extension operator $F\mapsto\int e^{i(X'\cdot\omega+X_{d-1}\phi)}F(\omega)\,d\omega$ composes with its adjoint to yield a spatial convolution kernel in $X'$ bounded by $C|t|^{-(d-2)/2}$ at time difference $t=X_{d-1}-Y_{d-1}$ by stationary phase; interpolating $L^2\to L^2$ with $L^1\to L^\infty$ at $\theta=2/d$ yields the $L^{s_*'}\to L^{s_*}$ bound $C|t|^{-2/s_*}$, and one-dimensional Hardy--Littlewood--Sobolev fractional integration plus $TT^*$ duality gives
\[
 \left\|\int e^{i(X'\cdot\omega+X_{d-1}\phi)}F(\omega)\,d\omega\right\|_{L^{s_*}(\R^{d-1})}\lesssim\|F\|_2
\]
uniformly in $(\alpha,\beta)$ (cf.\ \cite{Stein}). Extending $h_0$ to $\R^d$ by Fourier inversion, changing variables to $X=Px$ with $g(\xi)=P^{d/2}\widehat h(P\xi)$ ($\|g\|_{L^2}\lesssim 1$), absorbing $e^{iX_d\psi}$ at fixed $X_d$, and applying Minkowski and Cauchy--Schwarz over the $(\alpha,\beta)$-disk of area $O_{B'}(q^{-2})$ bounds the $L^{s_*}$ slice norm at fixed $X_d$ by $O_{B'}(P^{d/2}q^{-1})$. Integrating $X_d$ over an interval of length $O_{C_2}(PL)=O_{C_2}(q)$ and scaling back to $x=P^{-1}X$ gives
\[
 \|h_0\|_{L^{s_*}(B_{C_2 L}(y))}\lesssim_{B',C_2} P^{d/2-d/s_*}q^{-1+1/s_*}=P q^{-(d+2)/(2d)}\asymp V^{-1/d}.
\]
Convolving with a Schwartz function $\varphi$ whose Fourier transform equals $1$ on $[-\pi,\pi]^d$ reproduces $h_0(x)=(\varphi*h_0)(x)$ on $\Z^d$; weighted H\"older and summation over annuli $jC_2 L$ (each costing $j^{1/s_*}$ in the real norm against rapid Schwartz decay) establish \eqref{eq:gcurv}.

Take $C_2=2C_1$. Since $s_*/d=(s_*-2)/2$, \eqref{eq:gcurv} bounds the squared $\ell^2$ mass of $h_0$ on $\{|h_0|>D/\sqrt{V}\}\cap B_{2C_1 L}(y)$ by $O_{B'}(D^{2-s_*})$. Choosing $B'$ large so $4\|h-h_0\|_2^2$ is small relative to $\|h^-\|_2^2\gtrsim1$, and then $D$ large depending on $B'$, the truncated negative density
\[
 f_a(x)=|h(x)|^2\mathbf{1}_{\{h(x)<0,\ |h(x)|\le 2D/\sqrt{V}\}}
\]
is supported on $\{u<0\}\cap B_{2C_1 L}(y(a))$ and satisfies $\sum_x f_a(x)\gtrsim 1$ and $0\le f_a\le\min(\mu_a,C/V)$.

\subsection{Window overlap and counting}
To prevent the functions $f_a$ ($a\in\mathcal G$) from stacking at the same negative sites, we bound their overlap $W(a,b)=\sum_x\sqrt{\mu_a(x)\mu_b(x)}$.

\begin{lemma}\label{lem:goverlap}
Uniformly for all $a,b\in\mathcal A$,
\begin{equation}\label{eq:goverlap}
 W(a,b)\le C\exp(-c|a-b|/(L\sqrt{q})).
\end{equation}
\end{lemma}

\begin{proof}
Write $a,b=m\pm tv$ with $t>0$ and $|v|=1$, so $m=(a+b)/2\in\mathcal A$. Completing the square shows that the normalized geometric mean $\sqrt{\mu_a\mu_b}/W(a,b)$ is precisely $\mu_m$, and for a suitable $\ell\in\R$,
\[
 \sum_x\mu_m(x)e^{\pm 2t(v\cdot x-\ell)/L^2}=1/W(a,b).
\]
If $W(a,b)\ge1/2$, Markov's inequality bounds $\mu_m(\{|v\cdot x-\ell|>C_\delta L^2/t\})\le\delta$. Although $m$ need not lie in $\mathcal G$, covering the shell $Q_{3R/2}\setminus Q_r$ by balls $B_L(y_k)$ of bounded fourfold-enlargement overlap yields a ball $B_L(y_0)$ with $m_0=\mu_m(B_L(y_0))>0$, $\mu_m(B_{4L}(y_0))\le C_d m_0$, and $\mu_m(B_{4L}(y_0)\setminus\mathrm{slab})\le\sqrt{\delta}\,m_0$ (otherwise failing balls would cover $<1/4+C_d'\sqrt{\delta}<1/2$ of the shell mass). Performing frequency localization at $a=m$, $y=y_0$, $C_1=1$, and normalizing by $\sqrt{m_0}$ produces $h$ with $1\le\|h\|_2^2\le C_d$, $\sum_{\mathrm{slab}^c}h^2\le\sqrt{\delta}$, and $\|\widehat h\|_{L^2(E^c)}\le C/B'$, still with $P=|y_0-m|/L^2\asymp q/L$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.9cm,y=1.9cm,font=\footnotesize]
\begin{scope}
\node[ink] at (0,1.44) {\textbf{Two restrictions}};
\fill[teal!6,even odd rule] (0,0) circle (1.095445) (0,0) circle (.894427);
\fill[rust!6] (-1.35,-.1) rectangle (1.35,.1);
\begin{scope}
\clip (-1.35,-.1) rectangle (1.35,.1);
\fill[teal!32,even odd rule] (0,0) circle (1.095445) (0,0) circle (.894427);
\end{scope}
\draw[teal,thin] (0,0) circle (1.095445) (0,0) circle (.894427);
\draw[rust,dashed] (-1.35,.1)--(1.35,.1) (-1.35,-.1)--(1.35,-.1);
\draw[->,ink] (-1.34,0)--(1.39,0) node[below=4pt] {$\xi_1$};
\draw[->,ink] (0,-1.16)--(0,1.19) node[right] {$\xi_d$};
\draw[<->,rust] (.53,-.1)--(.53,.1);
\node[rust] at (.53,.26) {$\kappa$};
\node[text=ink] at (0,-1.4) {A normal slice};
\end{scope}
\begin{scope}[xshift=7cm]
\node[ink] at (0,1.44) {\textbf{Longest line section}};
\fill[teal!12,even odd rule] (0,0) circle (1.095445) (0,0) circle (.894427);
\draw[teal,thin] (0,0) circle (1.095445) (0,0) circle (.894427);
\draw[ink!60,dashed] (-1.3,.894427)--(1.3,.894427);
\draw[rust,line width=1.5pt] (-.632456,.894427)--(.632456,.894427);
\draw[ink!65,thin] (0,0)--(0,.894427)--(.632456,.894427)--cycle;
\draw[ink!65,thin] (0,.8)--(.094427,.8)--(.094427,.894427);
\node[fill=white,inner sep=1pt,text=rust] at (0,1.14) {$2\sqrt{2\kappa}$};
\draw[teal,line width=1.5pt] (.894427,0)--(1.095445,0);
\node[teal] at (.50,-.29) {$O(\kappa)$};
\draw[teal,->] (.70,-.25)--(.984,-.05);
\node[text=ink] at (0,-1.4) {In the plane $\xi_d=0$};
\end{scope}
\end{tikzpicture}
\caption{The limiting symbol in rescaled coordinates $\xi=\theta/P$, with $|1-|\xi|^2|\le\kappa$, $|2\xi_d|\le\kappa$, and $\kappa=1/5$ in the drawing. In $\xi_d=0$, a tangent to the inner circle cuts a chord of length $2\sqrt{2\kappa}$, corresponding to the directional bound $O_{B'}(\sqrt{P/L})$ for the actual symbol.}
\label{fig:gauss-slice}
\end{figure}

As Figure~\ref{fig:gauss-slice} suggests, any line $\theta_0+s v$ intersects $E$ in length $O_{B'}(\sqrt{P/L})$: on $\{|\theta|\lesssim P\}$, the second derivative of $\Re\sigma_p(\theta_0+sv)$ in $s$ is $\le-1$, so the middle region $\{|\partial_s\Re\sigma_p|\le\sqrt{B'P/L}\}$ and the two monotonic wings inside $\{|\Re\sigma_p|\le B'P/L\}$ each have length $O(\sqrt{B'P/L})$. On the other hand, splitting into the slab and its complement gives
\[
 \|\widehat h(\cdot+\tau v)-e^{-i\tau\ell}\widehat h\|_2\le C|\tau|C_\delta L^2/t+2\delta^{1/4}
 \qquad(|\tau|\le D_1\sqrt{q}/L).
\]
Notice $\sqrt{P/L}\asymp\sqrt{q}/L=o(1)$, so these translations stay inside one chart around the origin of $\mathbb{T}^d$. Fixing $\delta$ small, $B'$ large, and $D_1$ larger still, averaging $\int|\widehat h(\theta)|^2\mathbf{1}_E(\theta+\tau v)\,d\theta$ over $|\tau|\le D_1\sqrt{q}/L$ gives $\le C_{B'}/D_1$ by the line-section estimate, which forbids $t\ge C_* L\sqrt{q}$ with $W(a,b)\ge1/2$. Because $-\log W(m+tv,m-tv)=\frac{1}{2}(\Psi(m+tv)+\Psi(m-tv))-\Psi(m)$ is convex in $t$ (since $D^2\Psi=4L^{-4}\Sigma\succeq0$) and vanishes at $0$, comparison with the secant on $[0,C_* L\sqrt{q}]$ proves \eqref{eq:goverlap}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gaussian}]
Set $F(x)=\int_{\mathcal G} f_a(x)\,da$, which is supported on $\{x\in Q_{2R}:u(x)<0\}$ and satisfies $\sum_x F(x)\gtrsim|\mathcal G|\gtrsim R^d$. Moreover,
\[
 \sum_x f_a(x)f_b(x)\le\frac{C}{V}W(a,b)\mathbf{1}_{\{|y(a)-y(b)|\le 4C_1 L\}}.
\]
On $\mathcal G$, the two largest eigenvalues of $D_b y=2L^{-2}\Sigma(b)$ are bounded below by a positive dimensional constant, so the sum of the $2\times2$ principal minors $\sum_{|I|=2}\det(D_b y)_{I\times I}$ is bounded below by $c_0>0$ on $\mathcal G$. Fix $a\in\mathcal G$, an integer $j\ge1$, and restrict $b\in\mathcal G$ to $|a-b|\le jL\sqrt{q}$ and $|y(a)-y(b)|\le 4C_1 L$. For each coordinate pair $I$ and fixed $b_{I^c}$, the slice $\{b_I:(b_I,b_{I^c})\in\mathcal A,\ |a-b|\le jL\sqrt{q}\}$ is convex, and $b_I\mapsto y_I(b)+\epsilon b_I$ ($\epsilon>0$) has strictly positive definite symmetric derivative, hence is injective on the slice with image inside a disk of radius $O(L+\epsilon R)$. By change of variables followed by $\epsilon\downarrow0$, $\int\det(D_b y)_{I\times I}\,db_I\le CL^2$. Integrating over $b_{I^c}$ (volume $\le C(jL\sqrt{q})^{d-2}$) and summing over all pairs $I$ bounds the volume of good $b$ in the annulus by $CL^2(jL\sqrt{q})^{d-2}$. Summing \eqref{eq:goverlap} from Lemma~\ref{lem:goverlap} over $j\ge1$ yields
\[
 \sum_x F(x)^2\lesssim\frac{R^d}{V}L^2(L\sqrt{q})^{d-2}\sum_{j\ge1}j^{d-2}e^{-c(j-1)}\lesssim R^d q^{d-2},
\]
since $V=L^d q^{-(d-2)/2}$. Cauchy--Schwarz and $q^2=BH$ establish \eqref{eq:greg} and complete the proof.
\end{proof}

\section{Fixed-order filtering and proof of the inverse theorem}\label{sec:finish}

We now assemble the engines of Sections~\ref{sec:separation}--\ref{sec:gauss} to prove Theorem~\ref{thm:AE}. We treat even dimensions $d=2m\ge4$ first, transferring exact-support annihilation (Theorem~\ref{thm:power}) to filtered exponential bounds via integer linear algebra on small boxes (\textbf{Lemma~\ref{lem:detloss}}) and scale-uniform separation (Theorem~\ref{thm:packing}), and then inverting the positive filters at a single fixed order on small-exponential-type Banach spaces (\textbf{Lemma~\ref{lem:invert}}). An independent free-axis lifting and Vandermonde--pigeonhole argument in Section~\ref{sec:odd} then yields the odd-dimensional theorem.

\subsection{Integer equations, filtered bounds, and small-type inversion}

\begin{lemma}\label{lem:detloss}
Let $P$ be a fixed Laurent polynomial supported in $Q_h$ and let $E\subset Q_h$. Suppose $(Pv)(0)=0$ for every function $v:Q_h\to\C$ that is harmonic in the interior $Q_{h-1}$ and vanishes on $Q_h\setminus E$. Then for any $u:Q_h\to\C$ harmonic in $Q_{h-1}$ with $|u|\le T$ on $Q_h\setminus E$,
\begin{equation}\label{eq:detloss}
 |Pu(0)|\le C_P T\exp(C_d|E|),
\end{equation}
where $C_P$ depends only on $P$ and $C_d$ only on $d$.
\end{lemma}

\begin{proof}
Restricting the interior equations $(A-2dI)v(z)=0$ ($z\in Q_{h-1}$) to the columns indexed by $E$ gives a $|Q_{h-1}|\times|E|$ integer matrix $B$ whose rows each have Euclidean norm at most $4d$. The coefficient vector $p_E\in\C^E$ of $v\mapsto(Pv)(0)$ on $E$ annihilates $\ker B$ by hypothesis, hence lies in the row span of $B$. Pick $r=\rank B\le|E|$ linearly independent rows of $B$ and $r$ pivot columns forming an invertible $r\times r$ integer submatrix $B_0$ ($|\det B_0|\ge1$). By Cramer's rule and Hadamard's inequality, $p_E=\sum_{k=1}^r\lambda_k R_k$ with $\sum_{k=1}^r|\lambda_k|\le C_P e^{C_d|E|}$. Because $u$ is harmonic in $Q_{h-1}$, each restricted row $R_k(u|_E)$ cancels against the remaining columns on $Q_h\setminus E$, which have $\ell^1$-norm $\le 4d$ and give $|R_k(u|_E)|\le 4dT$. Adding back the off-$E$ terms of $P$ (bounded by $\|p\|_1 T$) yields \eqref{eq:detloss}; the empty and rank-zero cases are immediate.
\end{proof}

Recall that $\cF_M$ denotes the finite set of products taking $M$ generators $C_{V,B,\pm}$ from each $V\in\cV_d$.

\begin{lemma}\label{lem:smalltype}
Let $d=2m\ge4$ and let $u:\Z^d\to\C$ be harmonic and satisfy \eqref{eq:tails} (with $K=m+1$). Then for every $0<a<1$, there exists an integer $M_a\ge1$ depending only on $d,a$, and $A_{a/12}$ such that
\begin{equation}\label{eq:smalltype}
 \max_{Q_R}|Pu|\le e^{aR}\qquad(P\in\cF_{M_a},\ R\text{ sufficiently large}).
\end{equation}
\end{lemma}

\begin{proof}
Let $c,C>0$ be the constants from Theorem~\ref{thm:packing}, and pick $0<\beta<1/4$ with $C\beta<a/4$. For large integers $R$, put $N=\lfloor\beta R\rfloor$, $h=\lfloor N^{1/(2K)}\rfloor$, and $T=e^{aR/4}$. By \eqref{eq:tails} at exponent $a/12$ and radius $3R$, there are at most $B_* R^K:=3^K A_{a/12}R^K$ points $x\in Q_{3R}$ with $|u(x)|>T$. Fix $A_1>(B_*/c)(8/\beta)^K$. Theorem~\ref{thm:power} at radius $\lfloor h/30\rfloor$ with support bound $60^K A_1$ yields $M_a\ge1$ (depending only on $d$ and $A_1$) such that for large $R$ (so $h\ge\max(60,30R_0,|\cV_d|M_a)$), every $P\in\cF_{M_a}$ satisfies $(Pv)(0)=0$ for every harmonic function $v$ on $Q_h$ with $\#(\supp v\cap Q_h)\le A_1 h^K$.

If \eqref{eq:smalltype} failed at some $x_0\in Q_R$ for some $P\in\cF_{M_a}$, applying Theorem~\ref{thm:packing} to $Pu$ on $Q_N(x_0)$ with spacing $4h$ would produce at least $c(N/(4h))^K$ points $z\in Q_N(x_0)\subset Q_{2R}$ with $|Pu(z)|>e^{-CN}|Pu(x_0)|>e^{3aR/4}$. The boxes $Q_h(z)$ are pairwise disjoint inside $Q_{3R}$. Each $Q_h(z)$ must contain strictly more than $A_1 h^K$ points with $|u|>T$, because otherwise Lemma~\ref{lem:detloss} applied to $u(z+\cdot)$ would give $|Pu(z)|\le C_P T e^{C_d A_1 h^K}<e^{3aR/4}$ for large $R$ (as $h^K\le R^{1/2}=o(R)$ and $\cF_{M_a}$ is finite). Summing over all $z$ gives $>c(N/(4h))^K A_1 h^K>B_* R^K$ points with $|u|>T$ in $Q_{3R}$ for large $R$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:invert}
For $a>0$, let $X_a$ be the Banach space of harmonic functions $f:\Z^d\to\C$ with $\|f\|_a=\sup_x e^{-a|x|_\infty}|f(x)|<\infty$. There exists $a_0=a_0(d)\in(0,1)$ such that every generator $C=C_{V,B,\pm}$ has a two-sided bounded inverse on $X_a$ for all $0<a\le a_0$, given by a single convergent series compatible across all nested spaces $X_a\subset X_{a_0}$. Consequently, under the hypotheses of Lemma~\ref{lem:smalltype}, fixing $M=M_{a_0}$, every $Pu$ ($P\in\cF_M$) has zero exponential type.
\end{lemma}

\begin{proof}
Put $L=(I+A/(2d))/2$, so $L^n=I$ on harmonic functions. One step of $L$ chooses a coordinate $i\in\{1,\dots,d\}$ uniformly and shifts that coordinate by $-1,0,1$ with probabilities $1/4,1/2,1/4$. Conditional on the selection count $k_i$ of coordinate $i$ after $n$ steps, the coordinates are independent and the $i$-th coordinate has the unimodal law $\operatorname{Bin}(2k_i,1/2)-k_i$, whose $\ell^1$ first-difference norm is twice its maximum mass, $O((k_i+1)^{-1/2})$. Since $k_i\to\infty$ in probability as $n\to\infty$, the convolution kernel $p_n$ of $L^n$ satisfies $\|T^{\pm e_i}p_n-p_n\|_{\ell^1}\to0$.

For $D=C/C(1)-I$, fix $n$ large enough that the kernel of $DL^n$ has $\ell^1$-norm below $1/4$. Since this kernel is supported in $Q_{n+1}$ and $Df=DL^n f$ on harmonic functions, $\|D\|_{X_a\to X_a}\le e^{a(n+1)}/4<1/2$ uniformly for $0<a\le a_0(d)<1$. Hence $C^{-1}=C(1)^{-1}\sum_{j\ge0}(-D)^j$ converges in operator norm on every $X_a$ ($0<a\le a_0$), commutes with shifts, and agrees pointwise across nested spaces $X_a\subset X_{a_0}$.

With $M=M_{a_0}$, Lemma~\ref{lem:smalltype} gives $Pu\in X_{a_0}$ for every $P\in\cF_M$. For any $0<a<a_0$, if $M_a\le M$, write $P=Q P_0$ with $P_0\in\cF_{M_a}$, so $P_0 u\in X_a$ and hence $Pu\in X_a$. If $M_a>M$, pick $Q\in\cF_{M_a-M}$ so $QP\in\cF_{M_a}$; then $Q(Pu)\in X_a$, and applying $Q^{-1}$ (which is injective on $X_{a_0}$ and maps $X_a\to X_a$ compatibly) yields $Pu\in X_a$. Thus every $Pu$ ($P\in\cF_M$) has zero exponential type.
\end{proof}

\subsection{Even-dimensional decomposition and uniqueness}
Assume $d=2m\ge4$ and $K=m+1$. We prove all three parts of Theorem~\ref{thm:AE} in dimension $d$.

\smallskip\noindent\emph{Moving exponential thresholds (Part (3)).}
For real $u$ satisfying $\#\{x\in Q_R:u(x)<-e^{\epsilon R}\}=O_\epsilon(R^K)$ for all $\epsilon>0$, Theorem~\ref{thm:threshold} reduces to the two-sided tail bound \eqref{eq:tails} for $u$. Let $M=M_{a_0}$ be from Lemma~\ref{lem:invert}, fix one $P\in\cF_M$, and define $w=P^{-1}(Pu)$, which is a single harmonic function of zero exponential type. For every $P'\in\cF_M$, $P'(u-w)$ has zero exponential type and is annihilated by $P$; injectivity of $P$ on $X_{a_0}$ forces $P'(u-w)=0$. Because $u-w$ is harmonic, eliminating $D_V$ via \eqref{eq:DV-elim} shows that $\mathcal J^M(u-w)=0$. Moreover, $v=u-w$ satisfies \eqref{eq:tails} (comparing $|w|\le\frac{1}{2}e^{\epsilon R}$ against \eqref{eq:tails} for $u$ at exponent $\epsilon/2$), so Theorem~\ref{thm:cover} yields $v\in\cS_d$.

\smallskip\noindent\emph{Fixed one-sided and two-sided levels (Parts (1) and (2)).}
For real $u$ with $\#\{x\in Q_R:u(x)<b\}\le A_0 R^K$ for large $R$, shifting $u$ by $-b$ if needed, Theorem~\ref{thm:threshold} gives \eqref{eq:tails} with constants $A_\epsilon$ depending only on $d,A_0,\epsilon$ (so $M=M_{a_0}$ depends only on $d,A_0$). For each $P\in\cF_M$, positivity of the coefficients of $P$ implies $\#\{x\in Q_R:Pu(x)<P(1)b\}\le C_P A_0 R^K$. Since $Pu$ is real harmonic of zero exponential type and $K=d/2+1$, Theorem~\ref{thm:gaussian} forces $Pu\equiv c_P$ to be constant. By commutativity $P'(Pu)=P(P'u)$, the ratio $c=c_P/P(1)$ is independent of $P\in\cF_M$, so $P(u-c)=0$ for all $P\in\cF_M$. Eliminating $D_V$ via \eqref{eq:DV-elim} gives $\mathcal J^M(u-c)=0$, and $v=u-c$ obeys \eqref{eq:tails} with constants depending only on $d,A_0,\epsilon$. Theorem~\ref{thm:cover} shows that $v\in\cS_d$ is supported on a number of planes depending only on $d,A_0$. Since $K<d$, taking a point off this finite union in $Q_R$ for large $R$ forces $c\ge b$. For Part (2), applying Part (1) with lower level $-B$ to $\Re u$ and $\Im u$ produces $u=c+v$ with $v\in\cS_d$ supported on $O_{d,A_0}(1)$ planes and $|c|\le B$.

\smallskip\noindent\emph{Uniqueness, converse directions, and $o(R^K)$ rigidity.}
If $h$ is harmonic of zero exponential type and supported on finitely many translates of $\cV_d$, then Theorem~\ref{thm:power} on arbitrarily large boxes $Q_{30R}$ gives $\mathcal J^M h=0$ globally on $\Z^d$ for a fixed $M$, and inverting any $P\in\cF_M$ on $X_{a_0}$ forces $h\equiv0$. Subtracting any two decompositions proves uniqueness. Conversely, $O(R^K)$ counts on each plane and the definition of zero exponential type verify the reverse implications. Finally, if the count in Part (1) or (2) is $o(R^K)$, then Theorem~\ref{thm:threshold} (or directly Part (2)) gives $\#\{x\in Q_R:|u(x)|>e^{\epsilon R}\}=o_\epsilon(R^K)$ for every $\epsilon>0$. If $|u(p)|>e^{aR}$ held at some $p\in Q_R$ along a sequence $R\to\infty$ for $a>0$, applying Theorem~\ref{thm:packing} at $p$ with spacing $h=1$ and radius $\lfloor\beta R\rfloor$ ($C\beta<a/2$) would give $\gtrsim R^K$ points in $Q_{2R}$ above $e^{aR/2}$, a contradiction; thus $u$ has zero exponential type and uniqueness forces $v\equiv0$, leaving $u$ constant.

\subsection{Odd dimensions by a free axis}\label{sec:odd}
Let $d=2m-1\ge3$ ($K=m$). Extend $u$ to $\Z^{2m}$ by $\widetilde u(x,t)=u(x)$. Then $\widetilde u$ is harmonic on $\Z^{2m}$ and every box count on $Q_R^{2m}$ is multiplied by $2R+1$, turning $O(R^m)$ into $O(R^{m+1})$ (and $o(R^m)$ into $o(R^{m+1})$) with $A_0$ multiplied by at most $3$. Applying the even-dimensional theorem yields $\widetilde u=\widetilde w+\widetilde v$ with $\widetilde w$ harmonic of zero exponential type (or constant) and $\widetilde v\in\cS_{2m}$. By uniqueness in $\Z^{2m}$ applied to $T_t\widetilde u=\widetilde u$, both $\widetilde w$ and $\widetilde v$ are independent of $t$, descending to harmonic functions $w,v$ on $\Z^d$ ($A_{2m-1}w+2w=2(2m)w\implies A_{2m-1}w=2(2m-1)w$).

Every point $p\in\supp v$ generates the entire vertical line $\{(p,t):t\in\Z\}\subset\supp\widetilde v$. Because any plane of $\cV_{2m}$ whose equations involve $t$ meets that line at most once, $\supp v$ is covered by the $t$-projections of the finitely many planes in $\widetilde v$'s cover that have $t$ as a free coordinate. Let $\mathcal A$ be the projected planes coming from $(m-1)$ pairs and $2$ free coordinates (so deleting $t$ leaves $1$ free coordinate, admissible in $\cV_{2m-1}$), and let $\mathcal B$ be the projected planes coming from $(m-2)$ pairs, $1$ triple, and $1$ free coordinate equal to $t$ (so deleting $t$ leaves a triple and \emph{no} free axis, outside $\cV_{2m-1}$). We claim $\supp v\subset\bigcup_{\pi\in\mathcal A}\pi$.

Suppose for contradiction that some $p\in\supp v$ lies outside $\bigcup_{\pi\in\mathcal A}\pi$. For each $\pi\in\mathcal A$, choose an affine linear form $\ell_\pi$ vanishing on $\pi$ with $\ell_\pi(p)\ne0$, and put $g=(\prod_{\pi\in\mathcal A}\ell_\pi)v$ (taking the empty product to be $1$ if $\mathcal A=\emptyset$). Then $g(p)\ne0$, $\supp g\subset\bigcup_{W\in\mathcal B}W$, and $(A-2dI)^l g=0$ everywhere on $\Z^d$ for $l=1+\sum_{\pi\in\mathcal A}\deg\ell_\pi$ by the degree-lowering commutator identity of Lemma~\ref{lem:planepower}.

We first note that any function $f:\Z^d\to\C$ supported on a single affine subspace $S$ contained in a plane $W_0\in\mathcal B$ (having no free axis) and annihilated by $(A-2dI)^b$ ($b\ge1$) must vanish identically. Indeed, choose $\nu\in W_0^\perp$ assigning distinct positive heights to the $m-1$ groups of $W_0$, and decompose $A-2dI=\sum_{j=1}^r C_j$ by height $h_j=\nu\cdot v$. Because $W_0$ has no free axis, the unique zero-height term is $C_{j_0}=-2dI$. Since $\nu\cdot x$ is constant on $S\supset\supp f$, $f_s(x)=s^{-\nu\cdot x}f(x)$ is a constant nonzero multiple of $f$ for every $s>0$, so conjugation gives $(\sum_{j=1}^r s^{h_j}C_j)^b f=0$ for every $s>0$. Choosing $r$ distinct positive parameters $s_1,\dots,s_r$, the nonsingularity of the exponential Vandermonde matrix $(s_k^{h_j})$ expresses each $C_j$ as a linear combination of the $r$ commuting operators $S_k=\sum_{j=1}^r s_k^{h_j}C_j$. Because $S_k^b f=0$ for each $k$, the pigeonhole principle forces $C_j^{r(b-1)+1}f=0$ for every $j$. Taking $j=j_0$ gives $(-2dI)^{r(b-1)+1}f=0$, whence $f\equiv0$.

Finally, let $\mathcal F_0=\mathcal B$ and inductively define $\mathcal F_{k+1}$ from $\mathcal F_k$ as follows: discard empty elements and subspaces contained in another element of $\mathcal F_k$ so that every $S\in\mathcal F_k$ is maximal by inclusion. If $\supp g\subset\bigcup_{S\in\mathcal F_k}S$, then for each $S\in\mathcal F_k$ and any $x_0\in S\setminus\bigcup_{S'\in\mathcal F_k\setminus\{S\}}S'$, multiplying $g$ by a product $Q_S$ of affine linear forms vanishing on each $S'\in\mathcal F_k\setminus\{S\}$ and nonzero at $x_0$ yields a function $Q_S g$ supported solely on $S$ and killed by $(A-2dI)^{l+\deg Q_S}$. By the single-subspace fact just proved, $Q_S g\equiv0$, so $g(x_0)=0$. Thus $\supp g$ is contained in the union of pairwise intersections $\mathcal F_{k+1}=\{S\cap S':S\ne S'\in\mathcal F_k,\ S\cap S'\ne\emptyset\}$. Because every member of $\mathcal F_k$ is maximal by inclusion, $\max_{S\in\mathcal F_{k+1}}\dim S\le\max_{S\in\mathcal F_k}\dim S-1$. After at most $K+1$ steps $\mathcal F_k$ is empty, forcing $g\equiv0$ and contradicting $g(p)\ne0$.

Therefore $v\in\cS_d$ is covered solely by $\mathcal A$ (at most $O_{d,A_0}(1)$ planes in the fixed cases). Finally, every odd-dimensional decomposition $u=w+v$ lifts to an admissible even-dimensional decomposition $\widetilde u(x,t)=w(x)+v(x)$, so uniqueness, the converse implications, and $o(R^K)$ rigidity descend from $\Z^{2m}$ to $\Z^d$. This completes the proof of Theorem~\ref{thm:AE}. \hfill$\square$

\end{document}